\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Algebraic independence of values of weighted Mahler products}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{setting}[lemma]{Setting}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\PK}{\mathbb K}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\ct}{ct}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Norm}{N}
\newcommand{\h}{\mathrm h}
\newcommand{\haff}{\mathrm h_{\mathrm{aff}}}
\newcommand{\cl}{\ell}
\newcommand{\Fib}{\mathcal B}
\newcommand{\stirling}[2]{\genfrac{\{}{\}}{0pt}{}{#1}{#2}}
\newcommand{\Rc}{\mathcal R}

\title[Values of weighted Mahler products]{Algebraic independence of values of weighted Mahler products}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
Let $d\ge2$. A weighted Mahler product is $W(z)=\prod_{j\ge0}R(z^{d^j})^{t^j}$, where $R$ is a rational function with algebraic coefficients, $R(0)=1$, and $t\ge1$ is an integer. It satisfies $W(z)=R(z)W(z^d)^t$. For $t\ge2$ a nonrational product of this kind is not a coordinate of any solution of a finite system of linear Mahler equations in the base $d$. We prove that for any finite number of weighted products with weights $t_i<d$, together with the solutions of any finite system of inhomogeneous linear Mahler equations with constant matrix, every algebraic relation among the values at an algebraic point $0<|\alpha|<1$ comes from a rational identity among the functions. We determine the whole ideal of relations: it is generated by binomials and by linear forms. Earlier value theorems for several products needed a condition on $d$ that grows with the number of products and their weights. For the weights $2$ and $4$ it reads $d>8^{7+\sqrt{58}}$. The same description holds for the Laurent coefficients of all orders, and at any finite set of pairwise multiplicatively dependent points. For example, the six numbers $\prod_{j\ge0}(1-2^{-7^j})^{s^j}$, $1\le s\le6$, are algebraically independent. The proof uses, at depth $k$, the functions $W_i^{t_i^k}$ in place of $W_i$, a zero estimate that is uniform in the resulting moving equations, and an interpolation determinant that keeps the multiples of the relation as columns.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The results}\label{sec:intro-results}

Mahler's method proves the transcendence and the algebraic independence of values of functions that satisfy functional equations relating $f(z)$ and $f(z^d)$. Mahler proved in 1929 that $\sum_{j\ge0}\alpha^{d^j}$ is transcendental for every algebraic $\alpha$ with $0<|\alpha|<1$ \cite[Chapter~1]{Nishioka96}. In the classical setting the values along the orbit $\alpha,\alpha^d,\alpha^{d^2},\dots$ are rational functions of the values at $\alpha$, with controlled heights.

This paper studies the \emph{weighted Mahler products}
\[
W(z)=\prod_{j\ge0}R(z^{d^j})^{t^j},\qquad W(z)=R(z)\,W(z^d)^t,
\]
with $R\in\Qbar(z)$, $R(0)=1$ and an integer weight $t\ge1$. Here $d\ge2$ is fixed, and we write $\sigma g(z)=g(z^d)$ and $\delta=z\,d/dz$. The basic example is $U_s(z)=\prod_{j\ge0}(1-z^{d^j})^{s^j}$. For $t\ge2$ the equation runs in the difficult direction: $W(\alpha^{d^k})$ is only a $t^k$-th root of a rational expression in $W(\alpha)$.

\begin{setting}\label{set:functions}
We consider two finite lists, either of which may be empty.
\begin{enumerate}
\item[(P)] Products $W_1,\dots,W_p\in\Qbar[[z]]$ with $W_i=R_i\,(\sigma W_i)^{t_i}$, where $R_i\in\Qbar(z)$, $R_i(0)=W_i(0)=1$, and $t_i$ is an integer with $1\le t_i<d$.
\item[(L)] A column $F=(F_1,\dots,F_l)^{\mathsf t}\in\Qbar[[z]]^l$ with $F=f+A\,\sigma F$, where $f\in\Qbar(z)^l$, $f(0)=0$, $F(0)=0$ and $A\in M_l(\Qbar)$.
\end{enumerate}
Repeated eigenvalues and Jordan blocks of $A$ are allowed. Only the weights of the products are bounded. These are the unique solutions with the given constant terms, and they are meromorphic on $|z|<1$ (Lemma~\ref{lem:functions}). For $g$ meromorphic near $\alpha$, $\lc_\alpha g$ denotes the \emph{leading coefficient}, the first nonzero coefficient of the Laurent expansion of $g$ in $z-\alpha$, and $\ct_\alpha g$ the \emph{constant term}, its coefficient of degree $0$, taken componentwise for vectors. Where $g$ is regular and nonzero both equal $g(\alpha)$.
\end{setting}

The relations among these functions come from rational identities of two kinds.

\begin{definition}\label{def:lattice}
For a weight $t$ let $I_t=\{i:t_i=t\}$ and
\[
\Lambda_t=\Bigl\{v\in\Z^{I_t}:\ \prod_{i\in I_t}R_i^{v_i}=\frac{H_v}{(\sigma H_v)^t}\ \text{for some }H_v\in\Qbar(z)\text{ with }H_v(0)=1\Bigr\},
\]
and $\Lambda=\bigoplus_t\Lambda_t\subseteq\Z^p$, with $H_v$ multiplied across the blocks. Then $W^v=\prod_iW_i^{v_i}=H_v$ (Corollary~\ref{cor:saturation}). Let $E$ be the space of rows $b\in\Qbar^{1\times l}$ with $bF=G_b\in\Qbar(z)$. When $A$ is diagonal, $E$ is the direct sum of its parts supported on the coordinates of equal eigenvalue $c$, and in each part the condition reads
\begin{equation}\label{eq:defE}
bf=G_b-c\,\sigma G_b,\qquad G_b\in\Qbar(z),\quad G_b(0)=0.
\end{equation}
\end{definition}

The first main theorem describes all relations among the values at one point and at pairwise multiplicatively dependent points.

\begin{theorem}\label{thm:main}
Let $W$ and $F$ be as in Setting~\textup{\ref{set:functions}}, let $\alpha\in\Qbar$ with $0<|\alpha|<1$, and put $w_i=\lc_\alpha W_i$ and $u=\ct_\alpha F$.
\begin{enumerate}
\item[(i)] The lattice $\Lambda$ is saturated in $\Z^p$.
\item[(ii)] In $\Qbar[Y_1^{\pm1},\dots,Y_p^{\pm1},T_1,\dots,T_l]$ the ideal of polynomials vanishing at $(w,u)$ is generated by
\[
Y^v-\lc_\alpha H_v\quad(v\in\Lambda),\qquad bT-\ct_\alpha G_b\quad(b\in E).
\]
An integer basis of $\Lambda$ and a $\Qbar$-basis of $E$ suffice. The ideal in the polynomial ring $\Qbar[Y,T]$ is its contraction.
\item[(iii)] Over $\Qbar(z)$ the same holds for $(W,F)$, with $H_v$ and $G_b$ in place of their leading coefficients and constant terms.
\item[(iv)] $\trdeg_{\Qbar}\Qbar(w,u)=\trdeg_{\C(z)}\C(z,W,F)=p+l-\rank\Lambda-\dim_{\Qbar}E$.
\item[(v)] Let $\alpha_1,\dots,\alpha_n$ be algebraic, $0<|\alpha_\kappa|<1$, and pairwise multiplicatively dependent. Then $\alpha_\kappa=\zeta_\kappa\gamma^{m_\kappa}$ with $\gamma$ algebraic, $0<|\gamma|<1$, roots of unity $\zeta_\kappa$ and integers $m_\kappa\ge1$ \textup{(}Lemma~\textup{\ref{lem:rankone})}. Let $j_0\ge0$ be the least integer such that every $\xi_\kappa=\zeta_\kappa^{d^{j_0}}$ has order prime to $d$. Then $d$ is invertible modulo the least common multiple $M_0$ of these orders. Let $\pi$ be the order of $d$ modulo $M_0$ \textup{(}$\pi=1$ if $M_0=1$\textup{)}, $D=d^\pi$, $\theta(\kappa)=(\xi_\kappa,m_\kappa d^{j_0})$ and $\Theta=\{\theta(\kappa)\}$. For $\theta=(\xi,m)\in\Theta$,
\[
W_i(\xi z^m)=\Rc_{i,\theta}(z)\,W_i(\xi z^{mD})^{t_i^\pi},\qquad\Rc_{i,\theta}(z)=\prod_{0\le j<\pi}R_i(\xi^{d^j}z^{md^j})^{t_i^j},
\]
\[
F(\xi z^m)=\varphi_\theta(z)+A^\pi F(\xi z^{mD}),\qquad\varphi_\theta(z)=\sum_{0\le j<\pi}A^jf(\xi^{d^j}z^{md^j}),
\]
with $\Rc_{i,\theta}(0)=1$, $\varphi_\theta(0)=0$ and $1\le t_i^\pi<D$. So the functions $W_i(\xi z^m)$ and the column $(F(\xi z^m))_{\theta\in\Theta}$, with matrix $\operatorname{diag}(A^\pi,\dots,A^\pi)$, form a system as in Setting~\textup{\ref{set:functions}} in the base $D$. Let $I'\subset\Qbar[Y'^{\pm1}_{i,\theta},T'_\theta]$ be its ideal of relations at $\gamma$, described by \textup{(ii)}. Put $o_{i\kappa}=\ord_{\alpha_\kappa}W_i$,
\[
B_{i,\kappa}(z)=\prod_{0\le j<j_0}R_i(\zeta_\kappa^{d^j}z^{m_\kappa d^j})^{t_i^j},\qquad g_\kappa(z)=\sum_{0\le j<j_0}A^jf(\zeta_\kappa^{d^j}z^{m_\kappa d^j}),
\]
and let $c_\kappa=\ct_\gamma h(\zeta_\kappa z^{m_\kappa})-\ct_{\alpha_\kappa}h\in\Qbar^l$ for the rational head $h=\sum_{j<k}A^jf(z^{d^j})$, where $k$ is any integer such that $F(z^{d^k})$ is regular at $\alpha_\kappa$. Define the $\Qbar$-algebra map
\[
\phi\colon\ Y_{i,\kappa}\mapsto(\zeta_\kappa m_\kappa\gamma^{m_\kappa-1})^{-o_{i\kappa}}\lc_\gamma(B_{i,\kappa})\,Y'^{\,t_i^{j_0}}_{i,\theta(\kappa)},\qquad T_\kappa\mapsto\ct_\gamma(g_\kappa)-c_\kappa+A^{j_0}T'_{\theta(\kappa)}.
\]
Then the ideal of relations among all $\lc_{\alpha_\kappa}W_i$ and $\ct_{\alpha_\kappa}F$, $1\le\kappa\le n$, in $\Qbar[Y^{\pm1}_{i,\kappa},T_\kappa]$ is the preimage $\phi^{-1}(I')$. The map $\phi$ need not be injective. The numerical transcendence degree equals the transcendence degree of the functions $W_i(\zeta_\kappa z^{m_\kappa})$, $F(\zeta_\kappa z^{m_\kappa})$ over $\C(z)$.
\end{enumerate}
In particular, if $W_1,\dots,W_p,F_1,\dots,F_l$ are algebraically independent over $\C(z)$, then $w_1,\dots,w_p,u_1,\dots,u_l$ are algebraically independent over $\Qbar$. There is no condition on $p$ or $l$ beyond $\max_it_i<d$. Every relation among the values at pairwise multiplicatively dependent points comes from a rational identity among the one-variable functions $W_i(\xi z^m)$ and $F(\xi z^m)$, found by the finite tests of Proposition~\textup{\ref{prop:finite}} in base $D$.
\end{theorem}

The case $l=0$, $n=1$ is the theorem for products alone at one point. Functional independence of finitely many weighted products implies the algebraic independence of their values at every algebraic $0<|\alpha|<1$, and in the dependent case the functional and numerical transcendence degrees agree. At zeros and poles the values are replaced by leading coefficients.

Part (v) covers, for example, the points $\alpha$ and $\zeta\alpha$ with $\zeta^{d^j}=1$. Then $\gamma=\alpha$ and $\theta(1)=\theta(2)$, and the identity $W_i(\zeta z)B_{i,1}(z)=W_i(z)B_{i,2}(z)$ gives an explicit relation between the values at two points that are not powers of one point. It also covers $\alpha^2=\beta^3$, where $\alpha=\zeta\gamma^3$ and $\beta=\zeta'\gamma^2$, and points on one orbit. Blocks of equal weight are unchanged by the base change, since $t\mapsto t^\pi$ is injective. The proof passes to the base $d^\pi$. We make no claim that this is necessary.

Leading coefficients for the products and constant terms for the linear functions are forced. At a zero of a product its value $0$ carries no information. Adding $z/(z-\alpha)$ to a linear function changes its leading coefficient to the algebraic number $\alpha$, while its constant term keeps the information (Remark~\ref{rem:whylc}). The arithmetic half of Theorem~\ref{thm:main}, that functional independence implies numerical independence, also holds for a rational matrix $A(z)\in GL_l(\Qbar(z))$ regular at $0$, if $A$ and $f$ are regular and $A$ is invertible at every point $\alpha^{d^j}$. Then $u=F(\alpha)$ (Proposition~\ref{prop:comparison}(b)). We claim no description of the relations for variable matrices. Theorem~\ref{thm:main} makes no claim when some $t_i=d$, at multiplicatively independent points, or for additive equations such as $G(z)=z+G(z^d)^t$.

The second main theorem treats derivatives of all orders. Let $\varepsilon=z-\alpha$, $m_i=\ord_\alpha W_i$ and $W_i=\varepsilon^{m_i}\sum_{k\ge0}w_{i,k}\varepsilon^k$. So $w_{i,0}=\lc_\alpha W_i$, and $w_{i,k}=W_i^{(k)}(\alpha)/k!$ where $W_i$ is regular and nonzero. Fix $N\ge0$, put $D_{i,n}=\delta^n(\delta W_i/W_i)$, $D=(D_{i,n})_{i\le p,\,n\le N}$, and let $E(D,F)$ be the space of constant rows $(b,c)$ with $b\cdot D+c\cdot F=G_{b,c}\in\Qbar(z)$.

\begin{theorem}\label{thm:derivatives}
Let $W$ and $F$ be as in Setting~\textup{\ref{set:functions}} and $\alpha\in\Qbar$ with $0<|\alpha|<1$.
\begin{enumerate}
\item[(i)] In $\Qbar[Y^{\pm1},S,T]$ the ideal of relations at $(w_{\cdot,0},(\ct_\alpha D_{i,n}),u)$ is generated by $Y^v-\lc_\alpha H_v$ $(v\in\Lambda)$ and $b\cdot S+c\cdot T-\ct_\alpha G_{b,c}$ $((b,c)\in E(D,F))$. The ideal of relations among the $w_{i,k}$, $k\le N+1$, and $u$ is its image under the explicit triangular isomorphism $\Psi$ of Lemma~\textup{\ref{lem:changevar}}, which depends only on $\alpha$ and the $m_i$. The space $E(D,F)$ contains $(\Qbar\otimes\Lambda)^{N+1}\oplus E$, the copy at level $n$ acting by $v\cdot D_{\cdot,n}=\delta^n(\delta H_v/H_v)$. It is the direct sum of its intersections with the generalized eigenspaces of $\operatorname{diag}(t_id^{n+1})\oplus A$, with equality $E(D,F)=(\Qbar\otimes\Lambda)^{N+1}\oplus E$ when no eigenvalue of $A$ equals some $t_id^{n+1}$, $n\le N$. In general $E(D,F)$ is given by the finite test of Proposition~\textup{\ref{prop:finite}(a)}.
\item[(ii)] With $F$ absent, the ideal of the $w_{i,k}$, $k\le N+1$, is generated, for $v$ in an integer basis of $\Lambda$, by the coefficients of $\varepsilon^0,\dots,\varepsilon^{N+1}$ of
\[
\prod_i\Bigl(\sum_{k\le N+1}Y_{i,k}\varepsilon^k\Bigr)^{v_i}-\varepsilon^{-v\cdot m}H_v(\alpha+\varepsilon)\pmod{\varepsilon^{N+2}},
\]
the truncated Laurent expansions of the identities $W^v=H_v$. Under the spectral condition of \textup{(i)}, adding the generators $c\cdot T-\ct_\alpha G_c$ for $c$ in a basis of $E$ gives the ideal with $F$. Otherwise the mixed rows of $E(D,F)$ give further generators of the form in \textup{(i)}.
\item[(iii)] $\trdeg_{\Qbar}\Qbar(w_{i,k}\ (k\le N+1),u)=(N+2)p+l-\rank\Lambda-\dim E(D,F)$. With $F$ absent this is $(N+2)(p-\rank\Lambda)$. The same holds over $\C(z)$ for the functions $W_i$, $D_{i,n}$ and $F$.
\item[(iv)] If $W_1,\dots,W_p$ are algebraically independent over $\C(z)$, then all Laurent coefficients $w_{i,k}$, $1\le i\le p$, $k\ge0$, are algebraically independent over $\Qbar$. At every algebraic $0<|\alpha|<1$ where the $W_i$ are regular and nonzero, the numbers $W_i^{(n)}(\alpha)$, $1\le i\le p$, $n\ge0$, are algebraically independent. No condition relating $d$ and the $t_i$ beyond $1\le t_i<d$ is needed.
\end{enumerate}
\end{theorem}

At a zero or pole the literal leading coefficients $\lc_\alpha W_i^{(n)}$ of nonzero derivatives are explicit nonzero rational multiples of single Laurent coefficients, so their relations follow by substitution (Remark~\ref{rem:literal}). Ordinary derivatives can vanish at such points, which is why (iv) is stated at regular nonzero points. The companion paper proves the algebraic independence of all derivatives of $G(z)=z+G(z^d)^t$ at algebraic points for $d>t^{\sqrt2}$ \cite[Theorem~1.1]{Litsey07039}. Theorem~\ref{thm:derivatives} gives the analogue for weighted products for every $t<d$.

The next corollary concerns all powers of one point. Let $\eta\in\{1,-1\}$, with $\eta=-1$ allowed only for odd $d$, fixed throughout. For $1\le s<d$ put
\[
U_{s,\eta}(z)=\prod_{j\ge0}(1-\eta z^{d^j})^{s^j},\qquad f_\eta(z)=\frac{-\eta z}{1-\eta z},
\]
and let $P_{s,\eta}$ and $L_{s,\eta}$ be the solutions vanishing at $0$ of $P=f_\eta+s\,\sigma P$ and $L=f_\eta+ds\,\sigma L$, so that $L_{s,\eta}=\delta U_{s,\eta}/U_{s,\eta}$.

\begin{corollary}\label{cor:powers}
Let $\alpha\in\Qbar$ with $0<|\alpha|<1$.
\begin{enumerate}
\item[(i)] The numbers $U_{s,\eta}(\alpha^m)$, $P_{s,\eta}(\alpha^m)$, $L_{s,\eta}(\alpha^m)$, $1\le s<d$, $m\ge1$, $d\nmid m$, are algebraically independent as an indexed family.
\item[(ii)] For all $m\ge1$ together, the ideal of polynomial relations among these values, in variables $Y_{s,m},T_{s,m},S_{s,m}$, is generated by
\[
Y_{s,m}-(1-\eta\alpha^m)Y_{s,dm}^s,\qquad T_{s,m}-f_\eta(\alpha^m)-sT_{s,dm},\qquad S_{s,m}-f_\eta(\alpha^m)-ds\,S_{s,dm}.
\]
\item[(iii)] At $d=7$ the six numbers $U_s(1/2)$, $U_s=U_{s,1}$, $1\le s\le6$, are algebraically independent, and for all $m\ge1$ the relations among the numbers $U_s(2^{-m})$ are generated by $Y_{s,m}-(1-2^{-m})Y_{s,7m}^s$. For $W(z)=(1+z)W(z^7)^4$ with $W(0)=1$ and $P(z)=z/(1+z)+4P(z^7)$ with $P(0)=0$, the numbers $W(\alpha)$, $\alpha W'(\alpha)/W(\alpha)$ and $P(\alpha)$ are algebraically independent for every algebraic $0<|\alpha|<1$, simultaneously at all $\alpha^m$ with $7\nmid m$.
\item[(iv)] The numbers $U_{s,\eta}^{(k)}(\alpha^m)$, $k\ge0$, together with the $P_{s,\eta}(\alpha^m)$, $1\le s<d$, $m\ge1$, $d\nmid m$, are algebraically independent.
\end{enumerate}
\end{corollary}

The last clause of (iii) is the case $\eta=-1$, $s=4$: $W=U_{4,-1}$, $P=P_{4,-1}$ and $\alpha W'(\alpha)/W(\alpha)=L_{4,-1}(\alpha)$. In (iv) the numbers $L_{s,\eta}(\alpha^m)$ are rational in the derivatives and are left out. Both signs together are treated by substitution in Remark~\ref{rem:bothsigns}.

\begin{corollary}\label{cor:cyclo}
Let $\Phi_1(z)=1-z$ and let $\Phi_\ell$ be the $\ell$-th cyclotomic polynomial for $\ell>1$. For every algebraic $0<|\alpha|<1$, the numbers $\prod_{j\ge0}\Phi_\ell(\alpha^{md^j})^{s^j}$, $1\le s<d$, are algebraically independent for any collection of triples $(s,m,\ell)$ such that, for each fixed $s$, the products $m\ell$ are distinct and not divisible by $d$.
\end{corollary}

For $s=m=1$ this contains the theorem of Bundschuh and V\"a\"an\"anen that the numbers $\prod_j\Phi_\ell(\alpha^{d^j})$, $\gcd(\ell,d)=1$, are algebraically independent \cite[Theorem~1.5]{BV16}, and it adds the $\ell$ with $d\nmid\ell$ and $\gcd(\ell,d)>1$. Amou and V\"a\"an\"anen proved that the products $\prod_j\Phi_\ell(z^{kd^j})^{t^j}$, $k\in\mathcal K$, $\ell\in\mathcal L$, with finite sets $\mathcal K,\mathcal L$ of integers prime to $d$ and all $k\ell$ distinct, are algebraically independent over $\C(z)$ for every weight $t$ \cite[Corollary to Theorem~2 and Lemma~3.3]{AV18}. These index sets satisfy our hypotheses, so for $t<d$ Corollary~\ref{cor:cyclo} gives the algebraic independence of their values, for all weights $s<d$ at once. It also allows $m$ and $\ell$ that are not prime to $d$, as long as $d\nmid m\ell$. Both restrictions on the products $m\ell$ are needed (Section~\ref{sec:chains}).

For $d$ composite the restriction $d\nmid m\ell$ also matters for the functions themselves. Let $F_{d,\ell}(z)=\prod_j\Phi_\ell(z^{d^j})$ as in \cite{BV16}. Since $\prod_{\ell\mid d}\Phi_\ell(z)=1-z^d$, the product over $j$ telescopes and $\prod_{\ell\mid d,\,\ell>1}F_{d,\ell}(z)=1/(1-z)$; for example $F_{4,2}F_{4,4}=1/(1-z)$. Each factor is transcendental \cite[Theorem~1.1]{BV16}, so the answer to Problem~1.4 of \cite{BV16} is negative for every composite $d$. For $d=2$ the weighted analogue $\Phi_1^{t-1}\Phi_2^t\in\{h/(\sigma h)^t\}$ is the remark after Lemma~3.3 of \cite{AV18}. Which sets of indices give independent products in general remains open. Corollary~\ref{cor:cyclo} covers those with $d\nmid m\ell$.

\subsection{Earlier work}\label{sec:intro-earlier}

\emph{Linear equations.} For linear Mahler systems no condition on $d$ is needed \cite{Kubota77,Nishioka96,AF}, and every algebraic relation among the values at a regular point comes from a relation among the functions \cite{Philippon15,AF17,AF23}. Several variables and multiplicatively independent points are treated in \cite{Kubota77,NishiokaTohoku96,AF}, and Adamczewski and Faverjon recently decomposed the algebra generated by the values of linear Mahler functions at algebraic points into linearly disjoint pieces \cite{AF26disj}. Nishioka, Tanaka and Tanuma give an account of the method \cite{NTT26}. Products of weight $1$ and the systems (L) belong to this theory. A nonrational product of weight $t\ge2$ does not: the field $\Qbar(z,\sigma^kW)$ has degree $t^k$ over $\Qbar(z,W)$, so the shifts $W,\sigma W,\dots$ are linearly independent over $\C(z)$, and $W$ is a coordinate of no finite linear Mahler system (Remark~\ref{rem:nolinear}). Its logarithmic derivative $\delta W/W$ satisfies a linear equation, but it does not determine $W(\alpha)$.

\emph{One nonlinear equation.} Nishioka proved the transcendence of $f(\alpha)$ for $P(z,f(z),f(z^d))=0$ under a condition relating $d$ to the degrees of $P$ \cite{Nishioka82}. For $W=R(\sigma W)^t$ it reads $d>t^2$. The companion paper \cite[Theorem~1.2]{Litsey07039} replaces this by $d>t^{\sqrt2}$ for equations $G(z)=\varphi(z,G(z^d))$ with $\varphi$ polynomial. For a single product, Proposition~\ref{prop:one} needs only $t<d$. The zero estimates of Nishioka and T\"opfer for forward systems need $t^m<d$, with $m$ the number of functions \cite{Nishioka90acta,Topfer98}.

\emph{Several products.} Greuel proved a lower bound for the transcendence degree of values of solutions of implicit Mahler equations \cite[Theorem~1]{Greuel}. For the products $\prod_j(1-\alpha^{d^j})^{n_i^j}$ with distinct weights $n_1<\dots<n_m$ he obtained algebraic independence under
\[
\log d>\bigl(2m^2-1+\sqrt{4m^4-2m^2+m}\bigr)\log(n_1\cdots n_m)
\]
\cite[Corollary~3]{Greuel}. For the weights $2$ and $4$ this is $d>8^{7+\sqrt{58}}$. For the six weights $1,\dots,6$ it needs $\log d>937$. The functional independence of such products is known: Greuel showed that for equations of pairwise distinct degrees a dependence forces one of the functions to be rational \cite{GreuelArch}, and for one common weight $t$ Amou and V\"a\"an\"anen proved that products are algebraically independent over $\C(z)$ if and only if their multipliers are multiplicatively independent modulo $\{h/(\sigma h)^t\}$ \cite[Theorem~1]{AV18}. For their cyclotomic families they obtain the values from Greuel's theorem under a condition of the same kind, and they end by asking for a common generalization under a weaker condition \cite[Section~4]{AV18}. Amou and V\"a\"an\"anen also proved value results for products whose factors change with the level but have bounded degree \cite{AV17}. In that form a weighted product has the factors $R(z^{d^j})^{t^j}$, whose degree grows like $t^j$. The tower theorem of the companion paper \cite[Theorem~1.3]{Litsey07039} needs $\Phi(n,r,\rho)<0$ with $\rho=\log_d(t_1\cdots t_n)$. For the weights $2$ and $4$ at $d=7$ we have $\rho=\log_78>1$, and the condition fails already for $r=1$. Theorem~\ref{thm:main} needs only $d>\max_it_i$, for any finite number of products, at every algebraic point of the punctured disk, and it determines the whole ideal of relations.

Ogawara announced criteria for the algebraic independence of solutions of systems of algebraic Mahler functional equations, extending a result of Amou and V\"a\"an\"anen, with applications to special values of power series and infinite products \cite{Ogawara19,Ogawara20}. Salp classified the relations among values and derivatives of sums and products along power orbits whose factors at each level are taken from a finite set of rational functions \cite{Salp26}. The weights $t^j$ of a weighted product with $t\ge2$ do not come from a finite set.

\emph{Derivatives.} For weight $1$ the derivatives of products have been studied by several authors. Bundschuh studied the algebraic independence of infinite products $\prod_jP(z^{d^j})$ and their derivatives, with a hypertranscendence criterion for such products \cite{Bundschuh13}, and the hypertranscendence of solutions of Mahler equations was studied by Dreyfus, Hardouin and Roques \cite{DHR}. Bundschuh and V\"a\"an\"anen proved that $F(\alpha),F'(\alpha),F''(\alpha),\dots$ are algebraically independent for $F(z)=\prod_j\Phi_\ell(z^{d^j})$ when $d$ is composite or does not divide $\ell$ \cite[Theorem~1.2]{BV16}. The new content of Theorem~\ref{thm:derivatives} is the range $2\le t_i<d$ and the full ideal. For weights $t_i\ge2$, the value theorems for several functions cited above need a condition on $d$ that grows with the number of functions, so they cannot give all derivatives at once.

\emph{Several points.} For linear Mahler functions, values at multiplicatively independent points are treated in \cite{NishiokaTohoku96,AF}. For $g(z)=\prod_k(1-z^{d^k})$, Ide points out that no results on the algebraic independence of the values at multiplicatively dependent points were known \cite[p.~816]{Ide23}. For weight $1$, part (v) of Theorem~\ref{thm:main} can also be derived from the base change of Section~\ref{sec:points} and the linear theory. For weights $t_i\ge2$ it is new.

\emph{Companion papers.} The companion paper \cite{Litsey07039} proves value theorems for nonlinear Mahler equations in the root direction, and its contact induction is the model for Section~\ref{sec:zero}. The algebraic independence of functions satisfying nonlinear Mahler equations is studied in \cite{Litsey11662}.

\subsection{What is needed beyond the existing methods}\label{sec:intro-needed}

Mahler's method needs the values along the orbit to be rational in the values at $\alpha$. For a weighted product, iterating the equation gives $\lc_\alpha W=c_k\,W(\alpha^{d^k})^{t^k}$ with an algebraic $c_k$ of height of order $(td)^k$. So $W(\alpha^{d^k})$ is a $t^k$-th root of an expression in $W(\alpha)$. The methods for implicit equations treat $W(\alpha^{d^k})$ as algebraic of degree up to $t^k$ over the field of the values at $\alpha$, and they pay this degree in the construction of the auxiliary polynomial. This is the source of the size conditions above, and they grow with the number of functions. The linear theory does not apply, since $W$ lies in no finite linear system. For one product, the argument of Proposition~\ref{prop:one} assumes that $W(\alpha)$ is algebraic, which fixes the field in which the powers $W(\alpha^{d^k})^{t^k}$ lie. It says nothing about a relation among several transcendental values.

\subsection{The new ideas}\label{sec:intro-ideas}

\begin{enumerate}
\item \emph{Changing functions with the depth.} At depth $k$ we use $Z_i=W_i^{t_i^k}$. A fixed relation among the values at $\alpha$ becomes a relation of the same degree among the $Z_i(\alpha^{d^k})$, because the large factors $c_{i,k}$ only rescale the variables. Its height is $O(t^kd^k)$. The new equations $Z_i=R_i^{t_i^k}(\sigma Z_i)^{t_i}$ keep the degree $t_i$ in the state, and only their degree in $z$ grows. The idea is shown first for one product in Section~\ref{sec:one}.
\item \emph{A zero estimate uniform in moving equations.} The growing degree in $z$ is absorbed by the embedding $(z,z^2,\dots,z^h,Y)$. The embedded space has degree $h$, and every nonvertical variety that matters in the contact induction has degree at least a constant times $h$ times the expected power. So $h$ cancels, and all constants are independent of $k$ (Theorem~\ref{thm:zero}).
\item \emph{The relation as columns of an interpolation determinant.} The multiples of the relation are kept as columns. Every term of the determinant then uses $J$ of the $N$ evaluation rows on them, so only $N-J=O(k^{n-1})$ rows pay the height of $\alpha^{d^k}$. One small row at one embedding, formed after an algebraic nonzero minor is chosen, gives the saving. No height of the transcendental values is used (Section~\ref{sec:comparison}).
\item \emph{Linear systems in the same iteration.} A constant matrix of any size and with any eigenvalues gives an invertible affine change of variables of height $O(d^k)$, so linear functions cost nothing in the comparison. On the functional side, a transcendence basis of the linear functions is kept unshifted. This forces weight one in any mixed dependence, and leading coefficients then give a multiplicative relation (Sections~\ref{sec:comparison} and~\ref{sec:mixed}).
\item \emph{Finite tests and dependent points.} Following poles and divisors along chains of $d$-th roots reduces $\Lambda$ and $E$ to finite linear algebra (Proposition~\ref{prop:finite}). Passing to the base $d^\pi$ turns the functions $W_i(\xi z^m)$, with $\xi$ a root of unity of order prime to $d$, into weighted products again, so pairwise multiplicatively dependent points reduce to one point (Section~\ref{sec:points}).
\item \emph{Derivatives as linear equations, separated by pole order.} The functions $\delta^n(\delta W_i/W_i)$ satisfy linear Mahler equations of weights $t_id^{n+1}$, all distinct and distinct from the product weights. In the coordinate $u=\log(z/z_0)$ the operator $\delta$ is $d/du$ and $\sigma$ is a dilation by $d$, so the principal part of $\delta^n(\delta R/R)$ is a single term of order $n+1$. The rational rows then separate by pole order and reduce to the divisor equations for $\Lambda$ (Proposition~\ref{prop:rationalrows}). A triangular change of variables passes from these values to all Laurent coefficients, at zeros and poles too (Lemma~\ref{lem:changevar}).
\end{enumerate}

\subsection{Organization and notation}\label{sec:intro-organization}

Section~\ref{sec:setting} fixes conventions and proves the elementary properties of the functions. Section~\ref{sec:one} treats one product. Section~\ref{sec:zero} proves the uniform zero estimate, and Section~\ref{sec:comparison} the arithmetic comparison. Section~\ref{sec:relations} determines the functional relations and proves Theorem~\ref{thm:main}. Section~\ref{sec:derivatives} proves Theorem~\ref{thm:derivatives}, and Section~\ref{sec:applications} proves Corollaries~\ref{cor:powers} and~\ref{cor:cyclo}. Section~\ref{sec:questions} lists open questions.

\emph{Logical dependence.} Section~\ref{sec:one} uses only Section~\ref{sec:setting} and can be read on its own. Section~\ref{sec:zero} uses Section~\ref{sec:setting} only. Section~\ref{sec:comparison} uses Section~\ref{sec:setting} and Theorem~\ref{thm:zero}. Section~\ref{sec:relations} uses Section~\ref{sec:setting} for the functional steps and Proposition~\ref{prop:comparison} for the final step, and Section~\ref{sec:points} uses only parts (i)--(iv) of Theorem~\ref{thm:main}. Sections~\ref{sec:derivatives} and~\ref{sec:applications} use Theorem~\ref{thm:main}(i)--(iv) and the divisor equations of Proposition~\ref{prop:finite}.

\emph{Notation.} Throughout, $d\ge2$, $\sigma g(z)=g(z^d)$, $\delta=z\,d/dz$, and $\Qbar$ is the algebraic closure of $\Q$ in $\C$. Number fields are denoted $K$. Heights are absolute logarithmic heights (Section~\ref{sec:conventions}). The letter $n$ denotes the number of points in Theorem~\ref{thm:main}(v) and Section~\ref{sec:points}, the number of functions in Sections~\ref{sec:zero} and~\ref{sec:comparison}, and a derivative order in Section~\ref{sec:derivatives}. The letter $D$ denotes the base $d^\pi$ in Theorem~\ref{thm:main}(v), a degree bound in Section~\ref{sec:zero}, and the derivative column in Theorem~\ref{thm:derivatives}. These uses occur in different statements.
\section{Conventions and first properties}\label{sec:setting}

This section fixes the conventions on heights and Laurent expansions. It then proves the elementary properties of the functions of Setting~\ref{set:functions} that the later sections use: convergence and integrality of the coefficients, the iteration of the equations to a deep point of the orbit, and the behavior of algebraic relations under the substitution $z\mapsto z^D$.

\subsection{Conventions}\label{sec:conventions}

Throughout, $d\ge2$ is an integer, $\sigma g(z)=g(z^d)$ and $\delta=z\,d/dz$. We use $\sigma$ also for vectors and matrices, entry by entry. For an integer $D\ge1$ we write $g(z^D)$ when the base is not $d$.

\emph{Heights.} Let $K\subset\C$ be a number field. For a place $v$ of $K$ let $|\cdot|_v$ be the absolute value extending the usual absolute value of $\Q_v$, so that at a complex place it is the ordinary modulus, and put $n_v=[K_v:\Q_v]/[K:\Q]$. The product formula reads $\sum_vn_v\log|x|_v=0$ for $x\in K^\times$. For a finite family $x=(x_1,\dots,x_r)$ of elements of $K$ we put
\[
\haff(x)=\sum_vn_v\log\max(1,|x_1|_v,\dots,|x_r|_v),
\]
and $\h(x)=\haff(x)$ when $r=1$. These numbers do not depend on $K$ \cite[Chapter~1]{BombieriGubler}. For a polynomial or a matrix, $\haff$ is taken on the family of its coefficients or entries. If $M_1,\dots,M_k$ are square matrices of size $N$, the local inequality $\max|(M_1\cdots M_k)_{ab}|_v\le N^{(k-1)\epsilon_v}\prod_j\max|(M_j)_{ab}|_v$, with $\epsilon_v=1$ at the archimedean places and $\epsilon_v=0$ otherwise, gives
\begin{equation}\label{eq:hmatrix}
\haff(M_1\cdots M_k)\le\sum_j\haff(M_j)+(k-1)\log N.
\end{equation}
Liouville's inequality is the following consequence of the product formula: if $x\in K^\times$ and $w$ is a place of $K$, then
\begin{equation}\label{eq:liouville}
\log|x|_w\ge-[K:\Q]\,\h(x).
\end{equation}
Indeed $[K_w:\Q_w]\log|x|_w=-\sum_{v\ne w}[K_v:\Q_v]\log|x|_v\ge-[K:\Q]\h(x)$.

\emph{Laurent expansions.} Let $g$ be meromorphic and not identically zero near a point $\alpha\in\C$. We write $\ord_\alpha g$ for its order at $\alpha$, $\lc_\alpha g$ for the leading coefficient, that is the coefficient of $(z-\alpha)^{\ord_\alpha g}$ in the Laurent expansion of $g$ in $z-\alpha$, and $\ct_\alpha g$ for the constant term, the coefficient of $(z-\alpha)^0$. We put $\ct_\alpha0=0$. For vectors these are taken componentwise. The leading coefficient is multiplicative, $\lc_\alpha(g_1g_2)=\lc_\alpha g_1\cdot\lc_\alpha g_2$ and $\lc_\alpha(g^{-1})=(\lc_\alpha g)^{-1}$. The constant term is additive, and $\ct_\alpha(Ag)=A\ct_\alpha g$ for a constant matrix $A$. If $g$ is regular and nonzero at $\alpha$, then $\lc_\alpha g=\ct_\alpha g=g(\alpha)$. If $g$ is a rational function with algebraic coefficients and $\alpha$ is algebraic, then all Laurent coefficients of $g$ at $\alpha$ are algebraic. Finally, let $\varphi$ be holomorphic near a point $\gamma$ with $\varphi(\gamma)=\beta$ and $\varphi'(\gamma)\ne0$. Then $\varphi(z)-\beta=(z-\gamma)u(z)$ with $u$ holomorphic and $u(\gamma)=\varphi'(\gamma)$, so for $g$ meromorphic at $\beta$
\begin{equation}\label{eq:lcchange}
\ord_\gamma(g\circ\varphi)=\ord_\beta g,\qquad \lc_\gamma(g\circ\varphi)=\varphi'(\gamma)^{\ord_\beta g}\,\lc_\beta g.
\end{equation}
This applies to $\varphi(z)=z^D$ at every $\gamma\ne0$.

\subsection{The functions}\label{sec:functions}

Recall the data of Setting~\ref{set:functions}: multipliers $R_i\in\Qbar(z)$ with $R_i(0)=1$, weights $1\le t_i<d$, and a column $F=f+A\sigma F$ with $f\in\Qbar(z)^l$, $f(0)=0$ and $A\in M_l(\Qbar)$. For Proposition~\ref{prop:comparison}(b) we also allow a matrix $A(z)\in M_l(\Qbar(z))$ regular at $0$. The bound $t_i<d$ plays no role in this section.

\begin{lemma}\label{lem:functions}
Let $K_0$ be the number field generated by the coefficients of the $R_i$, of $f$ and of $A$.
\begin{enumerate}
\item[(a)] The equation $W_i=R_i(\sigma W_i)^{t_i}$ has exactly one solution in $1+z\C[[z]]$, namely $W_i=\prod_{j\ge0}R_i(z^{d^j})^{t_i^j}$. The equation $F=f+A\sigma F$ has exactly one solution in $z\C[[z]]^l$, namely $F=\sum_{j\ge0}A(z)A(z^d)\cdots A(z^{d^{j-1}})f(z^{d^j})$. The product and the sum converge coefficientwise, and all coefficients lie in $K_0$.
\item[(b)] Let $0<\rho<1$. If $A$ is constant, there is $j_0$ such that $\prod_{j\ge j_0}R_i(z^{d^j})^{t_i^j}$ is holomorphic and zero-free on $|z|\le\rho$ and $\sum_{j\ge j_0}A^jf(z^{d^j})$ is holomorphic there. So $W_i$ and $F$ are meromorphic on $|z|<1$, and the equations hold there. If $A(z)$ is rational, $F$ is holomorphic near $0$ and meromorphic on $|z|<1$.
\item[(c)] There is an integer $C_0\ge1$ such that $W_i(C_0z)\in\OO_{K_0}[[z]]$, $F(C_0z)\in\OO_{K_0}[[z]]^l$ and $C_0A(C_0z)\in M_l(\OO_{K_0}[[z]])$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The factor $R_i(z^{d^j})^{t_i^j}$ is congruent to $1$ modulo $z^{d^j}$, and the $j$-th term of the sum is divisible by $z^{d^j}$ since $f(0)=0$. So the coefficients of degree less than $d^k$ are fixed after $k$ factors or terms, and the limits exist with coefficients in $K_0$. Shifting the index shows that they solve the equations. If $U\in1+z\C[[z]]$ is another solution, $V=U/W_i$ satisfies $V=(\sigma V)^{t_i}$ and $V(0)=1$. If $V\ne1$, write $V=1+vz^b+O(z^{b+1})$ with $v\ne0$. The right side is $1+t_ivz^{db}+O(z^{db+1})$, which has no term of degree $b$. So $V=1$. If $\Delta\in z\C[[z]]^l$ is the difference of two solutions of the second equation, then $\Delta=A\sigma\Delta$. A nonzero $\Delta$ of least order $\mu\ge1$ among its components would give the order at least $d\mu>\mu$ on the right. So $\Delta=0$.

(b) Choose $r_1>0$ such that every $R_i$ is holomorphic on $|w|\le r_1$ with $|R_i(w)-1|\le1/2$, and such that $f$ is holomorphic there. Then $|\log R_i(w)|\le c|w|$ and $|f(w)|\le c|w|$ for $|w|\le r_1$. Choose $j_0$ with $\rho^{d^{j_0}}\le r_1$. On $|z|\le\rho$ the series $\sum_{j\ge j_0}t_i^j\log R_i(z^{d^j})$ and $\sum_{j\ge j_0}A^jf(z^{d^j})$ are dominated by $c\sum_j t_i^j\rho^{d^j}$ and by $c\sum_j\|A\|^j\rho^{d^j}$, which converge. Hence the tail of the product is $\exp$ of a holomorphic function, and the tail of the sum is holomorphic. The heads are rational. Since $\rho$ is arbitrary, $W_i$ and $F$ are meromorphic on $|z|<1$, and the functional equations hold there by uniqueness of meromorphic continuation. If $A(z)$ is rational and regular at $0$, it is bounded near $0$, so the terms of the sum are bounded by $c'^{\,j}|z|^{d^j}$ near $0$ and $F$ is holomorphic near $0$. The identities $F(z)=\sum_{j<k}A(z)\cdots A(z^{d^{j-1}})f(z^{d^j})+A(z)\cdots A(z^{d^{k-1}})F(z^{d^k})$ then continue $F$ meromorphically to every disk $|z|<r^{1/d^k}$.

(c) Write $R_i=P_i/Q_i$ and $f=g/q$ with polynomials over $K_0$ and $P_i(0)=Q_i(0)=q(0)=1$. Choose an integer $C_0\ge1$ such that $C_0$ times each coefficient of the $P_i,Q_i,g,q$ is integral and such that $C_0A(C_0z)$ has integral coefficients. For rational $A$ this is possible since $A$ is regular at $0$. A polynomial $P=1+\sum_{k\ge1}p_kz^k$ with $C_0p_k$ integral satisfies $P(C_0^ew)\in\OO_{K_0}[w]$ for every $e\ge1$, because $p_kC_0^{ek}=(C_0p_k)C_0^{ek-1}$. The inverse of a series with integral coefficients and constant term $1$ is integral. Hence $R_i(C_0^{d^j}w)\in\OO_{K_0}[[w]]$ for all $j$, and $W_i(C_0z)=\prod_jR_i(C_0^{d^j}z^{d^j})^{t_i^j}$ is integral. In the same way $C_0^{k}f_k$ is integral for the coefficients $f_k$ of $f$, so the coefficient of $w^k$ in $f(C_0^{d^j}w)$ is $(C_0^kf_k)C_0^{k(d^j-1)}$, divisible by $C_0^{d^j-1}$ for $k\ge1$. Write $A(z)=\sum_vA_vz^v$ with $C_0^{v+1}A_v$ integral. Then $A(C_0^{d^i}w)=C_0^{-1}\sum_v(C_0^{v+1}A_v)C_0^{v(d^i-1)}w^v$ has denominator at most $C_0$. The $j$-th term of $F(C_0z)$ is a product of $j$ such matrices and one vector divisible by $C_0^{d^j-1}$, and $d^j-1\ge j$. So it is integral.
\end{proof}

\subsection{Iteration to a deep point}\label{sec:iteration}

The proofs of the value theorems move a relation at $\alpha$ to the point $\alpha^{d^k}$ of its orbit, where all functions are regular and nonzero. For $k\ge0$ put
\begin{gather*}
B_{i,k}=\prod_{0\le j<k}R_i(z^{d^j})^{t_i^j},\qquad A_k=A(z)A(z^d)\cdots A(z^{d^{k-1}}),\\
h_k=\sum_{0\le j<k}A(z)\cdots A(z^{d^{j-1}})f(z^{d^j}).
\end{gather*}
For constant $A$ we have $A_k=A^k$. Iterating the equations gives, on $|z|<1$,
\begin{equation}\label{eq:iterate}
W_i=B_{i,k}\,(\sigma^kW_i)^{t_i^k},\qquad F=h_k+A_k\,\sigma^kF.
\end{equation}

\begin{lemma}\label{lem:iteration}
Let $\alpha\in\Qbar$ with $0<|\alpha|<1$, and let $K$ be a number field containing $\alpha$ and the coefficients of the data.
\begin{enumerate}
\item[(a)] Let $A$ be constant. There is $k_0$ such that for every $k\ge k_0$ the functions $\sigma^kW_i$ are holomorphic and nonzero at $\alpha$ and $\sigma^kF$ is holomorphic at $\alpha$. For such $k$,
\[
\ord_\alpha W_i=\sum_{j\ge0}t_i^j\ord_{\alpha^{d^j}}R_i,\qquad \lc_\alpha W_i=c_{i,k}\,W_i(\alpha^{d^k})^{t_i^k},\qquad \ct_\alpha F=g_k+A^kF(\alpha^{d^k}),
\]
where $c_{i,k}=\lc_\alpha B_{i,k}\in K^\times$ and $g_k=\ct_\alpha h_k\in K^l$. The sum has finitely many nonzero terms, and cancellation between them is allowed. The principal part of $F$ at $\alpha$ is that of $h_k$, so its coefficients are algebraic.
\item[(b)] There is $C$ independent of $k$ with $\h(c_{i,k})\le C(t_id)^k$ and $\haff\begin{pmatrix}A^k&g_k\\0&1\end{pmatrix}\le Cd^k$ for all $k\ge0$.
\item[(c)] Let $A(z)\in GL_l(\Qbar(z))$ be regular at $0$, and assume that $A$ and $f$ are regular and $A$ is invertible at every $\alpha^{d^j}$, $j\ge0$. Then $F$ is regular at $\alpha$, $F(\alpha)=h_k(\alpha)+A_k(\alpha)F(\alpha^{d^k})$ with $A_k(\alpha)$ invertible, and $\haff\begin{pmatrix}A_k(\alpha)&h_k(\alpha)\\0&1\end{pmatrix}\le Cd^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $r>0$ such that on $|z|<r$ the $R_i$ are holomorphic and zero-free, $f$ is holomorphic, the $W_i$ are holomorphic and zero-free and $F$ is holomorphic. This is possible by Lemma~\ref{lem:functions}. Let $k_0$ satisfy $|\alpha|^{d^{k_0}}<r$. Then $\sigma^kW_i$ and $\sigma^kF$ have the stated regularity at $\alpha$ for $k\ge k_0$. The map $z\mapsto z^{d^j}$ is a local biholomorphism at $\alpha$, so $\ord_\alpha R_i(z^{d^j})=\ord_{\alpha^{d^j}}R_i$ by \eqref{eq:lcchange}. This vanishes for $j\ge k_0$. The formulas follow from \eqref{eq:iterate}, the multiplicativity of $\lc_\alpha$ and the additivity of $\ct_\alpha$. The function $A^k\sigma^kF$ is holomorphic at $\alpha$, so $F$ and $h_k$ have the same principal part there.

(b) For $k\ge k_0$, $B_{i,k}=B_{i,k_0}\prod_{k_0\le j<k}R_i(z^{d^j})^{t_i^j}$, and the second factor is regular and nonzero at $\alpha$. So $c_{i,k}=c_{i,k_0}\prod_{k_0\le j<k}R_i(\alpha^{d^j})^{t_i^j}$. For a fixed rational function $R$ and $x\in K$ not a pole, $\h(R(x))\le c_1(1+\h(x))$, and $\h(\alpha^{d^j})=d^j\h(\alpha)$. Hence
\[
\h(c_{i,k})\le\h(c_{i,k_0})+c_1\sum_{j<k}t_i^j\bigl(1+d^j\h(\alpha)\bigr)\le C(t_id)^k,
\]
the finitely many $k<k_0$ being absorbed in $C$. For the affine data, $g_{j+1}=g_j+A^jf(\alpha^{d^j})$ for $j\ge k_0$, that is
\[
\begin{pmatrix}A^{k}&g_{k}\\0&1\end{pmatrix}=\begin{pmatrix}A^{k_0}&g_{k_0}\\0&1\end{pmatrix}\prod_{k_0\le j<k}\begin{pmatrix}A&f(\alpha^{d^j})\\0&1\end{pmatrix},
\]
with the factors in increasing order of $j$ from left to right. Each factor has $\haff\le c_2(1+d^j)$. By \eqref{eq:hmatrix} the product has $\haff\le c_3+\sum_{j<k}c_2(1+d^j)+k\log(l+1)\le Cd^k$. No assumption on the size of the eigenvalues of $A$ enters.

(c) Choose $k_0$ as in (a) for the holomorphy of $\sigma^kF$ at $\alpha$. By hypothesis $h_k$ and $A_k$ are regular at $\alpha$ and $A_k(\alpha)$ is a product of invertible matrices. The formula follows from \eqref{eq:iterate}. Here the same product formula holds from $j=0$ with the factors $\begin{pmatrix}A(\alpha^{d^j})&f(\alpha^{d^j})\\0&1\end{pmatrix}$, each of height $O(1+d^j)$ after clearing the fixed denominators at $\alpha^{d^j}$. The height bound follows as in (b).
\end{proof}

\subsection{The substitution \texorpdfstring{$z\mapsto z^D$}{z -> z\textasciicircum D}}\label{sec:residues}

The functional arguments of Sections~\ref{sec:zero}, \ref{sec:relations} and~\ref{sec:derivatives} rest on one observation: the exponents of $z^\nu g(z^D)$ lie in the residue class of $\nu$ modulo $D$.

\begin{lemma}\label{lem:residues}
Let $D\ge1$ and $y=(y_1,\dots,y_r)\in\C((z))^r$.
\begin{enumerate}
\item[(a)] The functions $1,z,\dots,z^{D-1}$ are linearly independent over $\C((z^D))$. A rational function $G\in\Qbar(z)$ whose Laurent expansion at $0$ lies in $\C((z^D))$ belongs to $\Qbar(z^D)$.
\item[(b)] The ideal of polynomials in $\Qbar(z)[Y_1,\dots,Y_r]$ vanishing at $y(z^D)$ is generated by the polynomials $P(z^D,Y)$, where $P$ runs over the ideal of $y$.
\item[(c)] If $y'$ is a subtuple of $y$ and $\Qbar(z,y)$ is algebraic over $\Qbar(z,y')$, then $[\Qbar(z,y(z^D)):\Qbar(z,y'(z^D))]=[\Qbar(z,y):\Qbar(z,y')]$.
\item[(d)] If $y\in\Qbar((z))^r$, then $y$ is algebraically independent over $\Qbar(z)$ if and only if it is algebraically independent over $\C(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A relation $\sum_{\nu<D}z^\nu c_\nu=0$ with $c_\nu\in\C((z^D))$ involves disjoint sets of exponents, so each $c_\nu$ is $0$. The field $\Qbar(z)$ has basis $1,z,\dots,z^{D-1}$ over $\Qbar(z^D)$. Write $G=\sum_\nu z^\nu G_\nu(z^D)$ with $G_\nu\in\Qbar(z)$. Comparing exponents modulo $D$ gives $G_\nu=0$ for $\nu\ne0$.

(b) The polynomials $P(z^D,Y)$ vanish at $y(z^D)$. Conversely, let $Q$ vanish at $y(z^D)$ and write $Q=\sum_{\nu<D}z^\nu Q_\nu(z^D,Y)$ with $Q_\nu\in\Qbar(z)[Y]$. Then $0=\sum_\nu z^\nu\,\bigl(Q_\nu(z,y)\bigr)(z^D)$. By (a) each $Q_\nu(z,y)$ vanishes, so each $Q_\nu$ lies in the ideal of $y$.

(c) The substitution $g\mapsto g(z^D)$ is an injective homomorphism of the field $\C((z))$. It maps $\Qbar(z,y)$ and $\Qbar(z,y')$ isomorphically onto $\Qbar(z^D,y(z^D))$ and $\Qbar(z^D,y'(z^D))$, so the degree $e$ of the first extension is also the degree of the second. Every subfield $F$ of $\C((z^D))$ containing $z^D$ satisfies $[F(z):F]=D$, since $z$ is a root of $X^D-z^D$ and $1,\dots,z^{D-1}$ are independent over $F$ by (a). Computing $[\Qbar(z,y(z^D)):\Qbar(z^D,y'(z^D))]$ through $\Qbar(z^D,y(z^D))$ and through $\Qbar(z,y'(z^D))$ gives $De=D\,[\Qbar(z,y(z^D)):\Qbar(z,y'(z^D))]$.

(d) For bounds $a,b$, a relation of degree at most $a$ in $z$ and $b$ in $Y$ is a nonzero solution of a homogeneous system of linear equations, one for each coefficient of the series, with coefficients in $\Qbar$. Its rank is attained on finitely many equations, so a nonzero solution over $\C$ gives one over $\Qbar$.
\end{proof}

The next remark records which formal solutions of a single equation exist. It is used only in Section~\ref{sec:one}.

\begin{remark}\label{rem:formal}
Let $R\in\Qbar(z)^\times$, $t\ge2$, and let $W\in\C((z))$ be nonzero with $W=R\,(\sigma W)^t$. Put $\nu=\ord_0W$ and $W=uz^\nu V$ with $V(0)=1$. Comparing the leading terms gives $\ord_0R=\nu(1-dt)$ and $\lc_0R=u^{1-t}$, so $u$ is algebraic. Moreover $V=R'(\sigma V)^t$ with $R'=u^{t-1}z^{\nu(dt-1)}R\in\Qbar(z)$ and $R'(0)=1$. By Lemma~\ref{lem:functions}(a), $V$ is the product $\prod_jR'(z^{d^j})^{t^j}$, with algebraic coefficients. For $t=1$ the scalar $u$ is arbitrary, and the remark does not apply.
\end{remark}
\section{One product}\label{sec:one}

This section treats a single weighted product. It shows the first new idea in its simplest form: at depth $k$ we work with the function $W^{t^k}$ in place of $W$. The section uses only Section~\ref{sec:setting} and can be read on its own.

\begin{proposition}\label{prop:one}
Let $R\in\Qbar(z)^\times$, let $2\le t<d$ be integers, and let $W\in\C((z))$ be transcendental over $\C(z)$ with $W=R\,(\sigma W)^t$. Then $W$ converges on a punctured disk around $0$ and extends to a meromorphic function on $|z|<1$. For every algebraic $\alpha$ with $0<|\alpha|<1$,
\[
\ord_\alpha W=\sum_{j\ge0}t^j\ord_{\alpha^{d^j}}R,
\]
a sum with finitely many nonzero terms, and $\lc_\alpha W$ is transcendental. In particular $W(\alpha)=0$ when the sum is positive, and $W(\alpha)$ is transcendental when the sum is zero.
\end{proposition}

Transcendence of a single value $W(\alpha)$, at points whose orbit avoids the zeros and poles of $R$, follows from Nishioka's theorem \cite{Nishioka82} when $d>t^2$, and for polynomial $R$ from \cite[Theorem~1.2]{Litsey07039} when $d>t^{\sqrt2}$. Proposition~\ref{prop:one} needs only $t<d$. The sum can have cancellation: a pole of $R$ at $\alpha$ and a zero of $R$ at $\alpha^d$ may give $\ord_\alpha W=0$.

\begin{proof}
\emph{Reduction.} By Remark~\ref{rem:formal}, $W=uz^\nu V$ with $u$ algebraic and $V=\prod_jR'(z^{d^j})^{t^j}$, where $R'=u^{t-1}z^{\nu(dt-1)}R$ satisfies $R'(0)=1$. Then $V$ is transcendental and meromorphic on $|z|<1$ by Lemma~\ref{lem:functions}. For $\beta\ne0$ we have $\ord_\beta R'=\ord_\beta R$, and $\lc_\alpha W=u\alpha^\nu\lc_\alpha V$. By Lemma~\ref{lem:iteration}(a), applied to $V$ alone, $\ord_\alpha V$ is the stated sum and $\lc_\alpha V=c_kV(\alpha^{d^k})^{t^k}$ with $c_k\in\Qbar^\times$ for all large $k$. So it suffices to prove the following. Choose $r_0>0$ such that $R'$ is holomorphic and zero-free on $|z|<r_0$ and the Taylor series of $V$ converges and has no zero there. Then $V(\beta)$ is transcendental for every algebraic $\beta$ with $0<|\beta|<r_0$.

From now on write $R$ for $R'$. Let $K_0$ be the number field generated by the coefficients of $R$, put $\delta_0=[K_0:\Q]$, and let $C_0$ be the integer of Lemma~\ref{lem:functions}(c). Then $Y(z)=V(C_0z)$ lies in $\OO_{K_0}[[z]]$. For every embedding $\tau$ of $K_0$ into $\C$, the series $Y^\tau$ with conjugated coefficients is the analogous product for $R^\tau$, rescaled, so it has positive radius of convergence. We fix $0<r<1$ below all these radii and below $r_0/C_0$, and $B_1\ge1$ with $|Y^\tau|\le B_1$ on $|z|=r$ for all $\tau$. This circle is fixed once and for all.

Suppose that $V(\beta)$ is algebraic, with $0<|\beta|<r_0$. Then $V(\beta)\ne0$. Put $K=K_0(\beta,V(\beta))$, $e=[K:\Q]$, $x_m=\beta^{d^m}$ and $\lambda=\log(1/|\beta|)$. All constants $c_1,c_2,\dots$ below depend only on $R$, $t$, $d$, $\beta$, $V(\beta)$ and the choice of $r$ and $B_1$.

\emph{The values along the orbit.} By \eqref{eq:iterate}, $V(\beta)=B_m(\beta)V(x_m)^{t^m}$, where $B_m(\beta)=\prod_{j<m}R(x_j)^{t^j}$ lies in $K^\times$. So $V(x_m)^{t^m}\in K$. Since $\h(R(x_j))\le c_1(1+d^j\h(\beta))$,
\begin{equation}\label{eq:one-height}
\h(V(x_m))=t^{-m}\h\bigl(V(x_m)^{t^m}\bigr)\le t^{-m}\Bigl(\h(V(\beta))+c_1\sum_{j<m}t^j\bigl(1+d^j\h(\beta)\bigr)\Bigr)\le c_2d^m.
\end{equation}
For all integers $k,m\ge0$,
\begin{equation}\label{eq:one-degree}
[K(V(x_m)^{t^k}):\Q]\le e\max(1,t^{m-k}),
\end{equation}
because $V(x_m)^{t^k}$ lies in $K$ if $m\le k$ and is a root of a binomial of degree $t^{m-k}$ over $K$ otherwise.

\emph{The auxiliary function.} Let $L\ge2$ and $k\ge1$ be integers, put $\ell=Lt^k$ and $D_0=(\ell+1)(L+1)$, and consider the functions
\[
M_{u,i}(z)=z^u\,Y(z)^{it^k},\qquad 0\le u\le\ell,\quad 0\le i\le L.
\]
They are linearly independent over $\C$, since a linear relation would be a nonzero polynomial relation between $z$ and $Y$. Their coefficients lie in $\OO_{K_0}$. By Cauchy's estimate on the fixed circle, $|\tau([z^q]M_{u,i})|\le B_1^{\ell}r^{-q}$ for every $\tau$, since $it^k\le\ell$. Fix a basis $\omega_1,\dots,\omega_{\delta_0}$ of $\OO_{K_0}$ over $\Z$. An element $a=\sum_sa_s\omega_s$ of $\OO_{K_0}$ has integer coordinates with $|a_s|\le c_3\max_\tau|\tau(a)|$. Put $N_0=\lfloor D_0/(2\delta_0)\rfloor$. For $q<N_0$ the integer coordinates of the coefficients $[z^q]M_{u,i}$ are bounded by $B=c_3B_1^\ell r^{-N_0}\le e^{c_4D_0}$. Let $H=\lceil3D_0B\rceil$. The map sending $a\in\{0,\dots,H\}^{D_0}$ to the integer coordinates of the coefficients of degree $q<N_0$ of $\sum a_{u,i}M_{u,i}$ takes at most $(2D_0HB+1)^{\delta_0N_0}\le(H^2)^{D_0/2}<(H+1)^{D_0}$ values. Two vectors have the same image. Their difference gives integers $a_{u,i}$, not all zero, with $|a_{u,i}|\le H$, such that
\[
\Phi=\sum_{u,i}a_{u,i}M_{u,i}\ne0,\qquad n:=\ord_0\Phi\ge N_0.
\]
For $k$ large we have $D_0\ge4\delta_0$, hence $n\ge D_0/(4\delta_0)\ge L\ell/(4\delta_0)$ and $\log(D_0H)\le c_5n$. The coefficients $\Phi_q=[z^q]\Phi$ lie in $\OO_{K_0}$ and satisfy $|\tau(\Phi_q)|\le D_0HB_1^\ell r^{-q}\le e^{c_6(n+q)}$ for all $\tau$ and $q$. The leading coefficient $\Phi_n$ is a nonzero algebraic integer, so its norm is at least $1$ in absolute value and
\[
|\Phi_n|\ge\prod_{\tau\ne\mathrm{id}}|\tau(\Phi_n)|^{-1}\ge e^{-c_7n}.
\]

\emph{The evaluation row.} The order $n$ is now known. Let $H_0\ge1$ be a constant, fixed below independently of $L$ and $k$, and let $m$ be the least integer with $N:=d^m\ge H_0n$. Then $|x_m/C_0|\le|\beta|^N<r$, and $Y(x_m/C_0)=V(x_m)$. Since $c_6(2n+v)\le3c_6nv$ for $n,v\ge1$,
\[
\Bigl|\Phi(x_m/C_0)-\Phi_n(x_m/C_0)^n\Bigr|\le|x_m/C_0|^n\sum_{v\ge1}e^{c_6(2n+v)-\lambda Nv}\le|x_m/C_0|^n\,2e^{-(\lambda H_0-3c_6)n}.
\]
We choose $H_0$ with $\lambda H_0>4c_6+c_7+4$. Then the right side is less than $|x_m/C_0|^n|\Phi_n|/2$. Hence $\xi:=\Phi(x_m/C_0)$ is not zero, and $|\xi|\le2|x_m/C_0|^n|\Phi_n|\le2e^{2c_6n-\lambda Nn}\le e^{-\lambda Nn/2}$.

\emph{Heights and the product formula.} Put $Z=V(x_m)^{t^k}$. Then $\xi=\sum a_{u,i}(x_m/C_0)^uZ^i$ lies in the field $F_m=K(Z)$, since $x_m\in K$. The $a_{u,i}$ are integers, so they cost nothing at the finite places. By \eqref{eq:one-height}, $\h(Z)\le c_2t^kN$, and therefore
\[
\h(\xi)\le\log(D_0H)+\ell\,\h(x_m/C_0)+L\,\h(Z)\le c_5n+\ell(N\h(\beta)+\log C_0)+c_2LNt^k\le c_8\ell N,
\]
using $n\le N$ and $Lt^k=\ell$. The field $F_m$ is smaller than $K(V(x_m))$, and the bound \eqref{eq:one-degree} gives $[F_m:\Q]\le e\max(1,t^{m-k})$. Liouville's inequality \eqref{eq:liouville} in $F_m$ gives $-\lambda Nn/2\ge\log|\xi|\ge-e\max(1,t^{m-k})\,c_8\ell N$, that is
\begin{equation}\label{eq:one-final}
n\le C_*\,e\,\ell\max(1,t^{m-k}),\qquad C_*=2c_8/\lambda.
\end{equation}

\emph{Conclusion.} The constants $C_*$ and $H_0$ do not depend on $L$ or $k$. Fix $L>4\delta_0C_*e$. If $m\le k$, \eqref{eq:one-final} gives $n\le C_*e\ell<L\ell/(4\delta_0)\le n$, which is absurd. If $m>k$, the minimality of $m$ gives $N<dH_0n$. With $\rho=\log t/\log d<1$ we have $t^{m-k}=t^{-k}N^\rho$, so \eqref{eq:one-final} gives
\[
n\le C_*eL\,N^\rho\le C_*eL(dH_0n)^\rho,\qquad\text{that is}\qquad n^{1-\rho}\le C_*eL(dH_0)^\rho.
\]
The right side does not depend on $k$, while $n\ge L^2t^k/(4\delta_0)$ tends to infinity with $k$. This contradiction proves that $V(\beta)$ is transcendental.
\end{proof}

The inequality $t<d$ is used once, in the last step, through $\rho<1$. At $t=d$ the final estimate loses its force. The proof gives no information there.

\begin{example}\label{ex:basic}
Let $t\ge1$ and $U(z)=\prod_{j\ge0}(1-z^{d^j})^{t^j}$, so that $U=(1-z)\,(\sigma U)^t$. Then $U$ is transcendental over $\C(z)$. Indeed, for real $0<r<1$ every factor lies in $(0,1)$, and $1-r^{d^j}\le d^j(1-r)$. So for every $J$,
\[
0<U(r)\le\prod_{j\le J}\bigl(d^j(1-r)\bigr)^{t^j}\ll_J(1-r)^{\sum_{j\le J}t^j},
\]
and $U(r)$ tends to $0$ faster than every power of $1-r$ as $r\to1^-$. Suppose $P(z,U)=0$ with $P\in\C[z,Y]$ nonzero. Dividing by a power of $Y$ we may assume $P(z,0)\ne0$. Then $P(r,0)=-\sum_{i\ge1}P_i(r)U(r)^i=O(U(r))$, which is impossible for a nonzero polynomial. For $2\le t<d$, Proposition~\ref{prop:one} shows that $U(\alpha)$ is transcendental for every algebraic $0<|\alpha|<1$.
\end{example}

Proposition~\ref{prop:one} is the case $p=1$, $l=0$ of Theorem~\ref{thm:main} over $\Qbar$, together with a slightly more general class of formal solutions. Its method cannot go further. It assumes that $W(\alpha)$ is algebraic, and this fixes the field $K$ in which the powers $W(x_m)^{t^k}$ lie. A polynomial relation among several transcendental values gives no such field. Sections~\ref{sec:zero} and~\ref{sec:comparison} replace the field by a relation of fixed degree, carried along the orbit by the same change of functions.
\section{A zero estimate uniform in moving equations}\label{sec:zero}

The arithmetic comparison of Section~\ref{sec:comparison} works at depth $k$ with the functions $W_i^{t_i^k}$. Their equations $W_i^{t_i^k}=R_i^{t_i^k}\,\sigma(W_i^{t_i^k})^{t_i}$ keep the degree $t_i$ in the state variable, but their degree in $z$ grows like $t_i^k$. This section proves a zero estimate, and the surjectivity of the evaluation map onto jets, with constants that depend neither on these degrees nor on the heights of the coefficients. The growing degree in $z$ is absorbed by measuring $z^u$ as a monomial of degree $\lceil u/h\rceil$, that is by the embedding $(z,z^2,\dots,z^h,Y)$. The proof follows the contact induction of \cite[Section~4]{Litsey07039}, which treats a fixed correspondence. We give it in full, because the germ and the equation now vary and the equation may be degenerate over finitely many values of $z$.

\subsection{Statement}\label{sec:zero-statement}

Let $n,d,D\ge1$ be integers with $d\ge2$, and let $h\ge1$ be an integer. Let $Z=(Z_1,\dots,Z_n)\in\Qbar[[z]]^n$ be algebraically independent over $\Qbar(z)$. The coordinates are of two kinds. For $i$ in a subset $I$ of $\{1,\dots,n\}$,
\[
Z_i=S_i(z)\,(\sigma Z_i)^{t_i},\qquad S_i\in\Qbar(z)^\times,\quad1\le t_i\le D,
\]
and the remaining coordinates form a column $Z_J$ with
\[
Z_J=f(z)+A(z)\,\sigma Z_J,\qquad f\in\Qbar(z)^J,\quad A\in GL_J(\Qbar(z)).
\]
We assume that there is $Q\in\Qbar[z]$ with $Q(0)\ne0$ such that $QS_i$ and the entries of $Qf$ and $QA$ are polynomials, and such that all these polynomials and $Q$ have degree at most $Dh$. We write $\Phi(z,Y)$ for the right sides, so that $Z(z)=\Phi(z,Z(z^d))$ and $\Phi=N/Q$ with $N\in\Qbar[z][Y]$ of degree at most $Dh$ in $z$ and at most $D$ in $Y$.

Give the monomial $z^uY^\beta$ the \emph{embedded degree} $\lceil u/h\rceil+|\beta|$, and for a field $F\subset\C$ let $\mathcal L_E(F)$ be the $F$-span of the monomials of embedded degree at most $E$. Embedded degrees are subadditive under multiplication. For a polynomial $G(z,Y)$ we write $G(\Gamma)=G(z,Z(z))$.

\begin{theorem}\label{thm:zero}
There are constants $C\ge1$ and $c>0$, depending only on $n$, $d$ and $D$, with the following properties for every $E\ge1$.
\begin{enumerate}
\item[(i)] Every nonzero $H\in\mathcal L_E(\C)$ satisfies $\ord_0H(\Gamma)\le ChE^{n+1}$.
\item[(ii)] Let $K\subset\C$ be a field containing the coefficients of $Z$. For $1\le m\le1+\lfloor chE^{n+1}\rfloor$ the map $\mathcal L_E(K)\to K[z]/(z^m)$, $H\mapsto H(\Gamma)\bmod z^m$, is surjective.
\end{enumerate}
\end{theorem}

The bound $ChE^{n+1}$ is of the right order: $\dim\mathcal L_E\asymp hE^{n+1}$, so some nonzero element of $\mathcal L_E$ has order at least $\dim\mathcal L_E-1$. No inequality between the $t_i$ and $d$ is used in this section. The constants do not depend on $h$, on the multipliers $S_i$, on $f$ and $A$, or on the coefficients of $Z$, within the stated bounds. For forward systems the zero estimates of Nishioka and T\"opfer need a condition of the form $t^m<d$ between the degree and the number $m$ of functions \cite{Nishioka90acta,Topfer98}. Zorin obtains the exponent $n+1$ for linear systems and, under a hypothesis on invariant subvarieties, for nonlinear ones \cite{ZorOrd}.

\subsection{The embedded space and standard facts}\label{sec:zero-facts}

Put $M=h+n$ and let $\iota\colon\A^{n+1}\to\A^M$ be the map $(x,Y)\mapsto(x,x^2,\dots,x^h,Y)$. Its image $V$ is a closed irreducible subvariety of dimension $n+1$, isomorphic to $\A^{n+1}$ through $\iota$. A product of at most $E$ coordinates of $\A^M$ restricts to $x^uY^\beta$ with $\lceil u/h\rceil+|\beta|\le E$, and every such monomial arises in this way. So the restrictions to $V$ of the polynomials of degree at most $E$ on $\A^M$ are exactly the elements of $\mathcal L_E$, read through $\iota$. We use this identification throughout. The germ is $\Gamma=\iota(z,Z(z))$.

A \emph{variety} is an irreducible Zariski closed subset of $\A^M$ defined over $\Qbar$, and we write $N(W)=\deg W$. All varieties below are contained in $V$. For a variety $W\ne V$ let $a(W)$ be the least degree of a polynomial on $\A^M$ that vanishes on $W$ but not on $V$. We call $W$ \emph{vertical} if the coordinate $x$ is constant on $W$. For a closed set $S$ and $E\ge0$ let $I(S)_{\le E}$ be the space of polynomials on $\A^M$ of degree at most $E$ vanishing on $S$. We use three standard facts, as in \cite[Section~4.2]{Litsey07039}, for a variety $X\subset\A^M$ of dimension $j$ over an algebraically closed field $\mathbf k$ of characteristic $0$.
\begin{itemize}
\item[(F1)] \emph{Generic projections.} There is a nonempty Zariski open set $\mathcal U_X$ of linear maps $\lambda=(\lambda_1,\dots,\lambda_M)$, defined over the field of definition of $X$, such that $(\lambda_1,\dots,\lambda_j)\colon X\to\A^j$ is finite and surjective, the projective closure of $X$ has no point at infinity on $\lambda_1=\dots=\lambda_j=0$, $[\mathbf k(X):\mathbf k(\lambda_1,\dots,\lambda_j)]=N(X)$, and $\lambda_{j+1}$ generates $\mathbf k(X)$ over $\mathbf k(\lambda_1,\dots,\lambda_j)$ \cite[Tag~00OY]{Stacks}.
\item[(F2)] \emph{Krull.} If a polynomial $H$ does not vanish on $X$, every irreducible component of $X\cap\{H=0\}$ has dimension $j-1$. Finite morphisms are closed and preserve dimension \cite[Tags~00KV, 00OK, 00GQ]{Stacks}.
\item[(F3)] \emph{Hilbert functions.} For every $E\ge0$, $\dim_{\mathbf k}\mathbf k[x]_{\le E}/I(X)_{\le E}\le N(X)\binom{E+j}{j}$ \cite[Th\'eor\`eme, p.~306]{Chardin89}.
\end{itemize}

\begin{lemma}\label{lem:embedded}
\begin{enumerate}
\item[(a)] $\dim\mathcal L_E=h\binom{E+n}{n+1}+\binom{E+n}{n}$ for $E\ge0$, and $N(V)=h$.
\item[(b)] Let $W\subset V$ be a nonvertical variety of dimension $j\le n$. Then $N(W)\ge c_nh\,a(W)^{n+1-j}$ with $c_n=1/(2^{n+1}(n+1)!)$.
\item[(c)] The germ $\Gamma$ is Zariski dense in $V$, also over $\C$. In particular $G(\Gamma)\ne0$ for every polynomial $G$ that does not vanish on $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $|\beta|=b\le E$ there are $h(E-b)+1$ admissible exponents $u$. Summing over $\beta$ and using $\sum_{b\le E}\binom{b+n-1}{n-1}(E-b)=\binom{E+n}{n+1}$ gives the dimension. The monomials are independent functions on $V$, so this is the Hilbert function of $V$. It is a polynomial in $E$ of degree $n+1$ with leading coefficient $h/(n+1)!$, so $N(V)=h$.

(b) Put $a=a(W)$. Suppose first $a\ge2$. A nonzero element of $\mathcal L_{a-1}$ is the restriction of a polynomial of degree at most $a-1$ that does not vanish on $V$. It does not vanish on $W$ either. So $\mathcal L_{a-1}$ injects into the functions on $W$, and (F3) gives $\dim\mathcal L_{a-1}\le N(W)\binom{a-1+j}{j}$. For $E\ge1$,
\[
\binom{E+n}{n+1}\Big/\binom{E+j}{j}=\frac{j!}{(n+1)!}\,E\,(E+j+1)\cdots(E+n)\ge\frac{j!}{(n+1)!}E^{n+1-j}.
\]
With $E=a-1\ge a/2$ this gives $N(W)\ge ha^{n+1-j}/(2^{n+1}(n+1)!)$. Suppose now $a=1$. Since $W$ is not vertical, $x$ is a nonconstant regular function on $W$, hence transcendental over $\Qbar$. So $1,x,x^2,\dots,x^h$ are linearly independent on $W$. They are restrictions of polynomials of degree at most $1$ on $\A^M$, and (F3) with $E=1$ gives $h+1\le N(W)(j+1)$. Hence $N(W)\ge h/(n+1)\ge c_nh$.

(c) By Lemma~\ref{lem:residues}(d), $z,Z_1,\dots,Z_n$ are algebraically independent over $\C$. So the map $\C[x,Y]\to\C[[z]]$, $x\mapsto z$, $Y\mapsto Z$, is injective.
\end{proof}

\emph{Puiseux points and closeness.} Let $\PK=\bigcup_N\C((z^{1/N}))$ be the field of Puiseux series, which is algebraically closed, with the valuation $\ord$ normalized by $\ord z=1$ and valuation ring $\OO$. For $\xi\in\OO^M$ put
\[
\cl(\xi)=\min_{1\le i\le M}\ord(\xi_i-\Gamma_i).
\]
If $\xi\in V(\PK)\cap\OO^M$, its coordinates $\xi_{x^a}$ are the powers $\xi_x^a$, and $\xi_x^a-z^a$ is divisible by $\xi_x-z$ in $\OO$. So $\cl(\xi)$ is the minimum of $\ord(\xi_x-z)$ and the $\ord(\xi_{Y_i}-Z_i)$: the powers of $x$ in the embedding do not affect it. For a closed set $S\subset V$ let $c(S)$ be the supremum of $\cl(\xi)$ over $\xi\in S(\PK)\cap\OO^M$. If $S\subset S'$ then $c(S)\le c(S')$.

\begin{lemma}\label{lem:closeness}
\begin{enumerate}
\item[(a)] For a polynomial $G$ over $\Qbar$ and $\xi\in\OO^M$ we have $\ord G(\xi)\ge\min\bigl(\ord G(\Gamma),\cl(\xi)\bigr)$.
\item[(b)] If $S\subset V$ is closed and $G$ vanishes on $S$ but not on $V$, then $c(S)\le\ord G(\Gamma)<\infty$.
\item[(c)] If $S$ is contained in a vertical variety, then $c(S)\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $G(\xi)-G(\Gamma)$ lies in the ideal of $\OO$ generated by the $\xi_i-\Gamma_i$. (b) For $\xi\in S(\PK)\cap\OO^M$ we have $G(\xi)=0$, so (a) gives $\ord G(\Gamma)\ge\cl(\xi)$. The order is finite by Lemma~\ref{lem:embedded}(c). (c) If $x=x_0\in\Qbar$ on $S$, then $\cl(\xi)\le\ord(x_0-z)\le1$.
\end{proof}

\emph{Generic coordinates.} Fix a linear map $\lambda=(\lambda_1,\dots,\lambda_M)$ whose $M^2$ coefficients are algebraically independent over $\Q$, and let $\mathbf k$ be the algebraic closure in $\C$ of the field they generate. Then $\lambda$ lies in every nonempty Zariski open set defined over $\Qbar$, so (F1) holds with this $\lambda$ for every variety, over $\mathbf k$. A variety over $\Qbar$ stays irreducible over $\mathbf k$ with the same dimension and degree. Write $y_i=\lambda_i(x)$. The map $(\lambda_1,\dots,\lambda_{n+1})\colon V\to\A^{n+1}$ is finite and surjective, so $\lambda_1,\dots,\lambda_{n+1}$ are algebraically independent functions on $V$. By Lemma~\ref{lem:embedded}(c) the series $\lambda_1(\Gamma),\dots,\lambda_{n+1}(\Gamma)$ are algebraically independent over $\C$.

Let $X\subset V$ be a variety of dimension $j$ with $1\le j\le n+1$, and put $y^*=(\lambda_1(\Gamma),\dots,\lambda_j(\Gamma))\in\OO^j$. As in \cite[Section~4.3]{Litsey07039}, the points of $X(\PK)$ above $y^*$ are $N(X)$ distinct points with coordinates in $\OO$: the discriminant of the minimal polynomial of $\lambda_{j+1}$ over $\mathbf k[y_1,\dots,y_j]$ does not vanish at $y^*$, and each coordinate function is integral over $\mathbf k[y_1,\dots,y_j]$. We denote this set by $\Fib(X)$. For $X=V$ it contains $\Gamma$. For $0\le j\le n$ let $g_X\in\mathbf k[y_1,\dots,y_{j+1}]$ be the minimal polynomial of $\lambda_{j+1}$ on $X$ over $\mathbf k[y_1,\dots,y_j]$. It is irreducible, monic of degree $N(X)$ in $y_{j+1}$, and of total degree $N(X)$. Define the \emph{contact}
\[
I(X)=\ord g_X\bigl(\lambda_1(\Gamma),\dots,\lambda_{j+1}(\Gamma)\bigr),
\]
which is finite because $j+1\le n+1$. For a point $X=\{b\}$, $g_X=y_1-\lambda_1(b)$.

\begin{lemma}\label{lem:contact}
Let $X\subset V$ be a variety of dimension $j\le n$.
\begin{enumerate}
\item[(a)] If $j\ge1$, then $I(X)=\sum_{\xi\in\Fib(X)}\cl(\xi)$, and each $\cl(\xi)$ is finite.
\item[(b)] If $j=0$, then $I(X)\le1$.
\item[(c)] If $j\ge1$, then $\max_{\xi\in\Fib(X)}\cl(\xi)\le c(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $g_X(y^*,\lambda_{j+1}(\Gamma))=\prod_{\xi\in\Fib(X)}\lambda_{j+1}(\Gamma-\xi)$. The vector $\Gamma-\xi$ is not zero, since $\Gamma\notin X(\PK)$ by Lemma~\ref{lem:embedded}(c). Let $v_\xi\ne0$ be its coefficient vector at $z^{\cl(\xi)}$. The coordinates of $\xi$ are roots of polynomials over $\mathbf k[y_1,\dots,y_j]$ evaluated at $y^*$, and $\Gamma$ has algebraic coefficients. So the coordinates of $v_\xi$ are algebraic over the field generated by the coefficients of $\lambda_1,\dots,\lambda_j$. The coefficients of $\lambda_{j+1}$ are algebraically independent over that field, so $\lambda_{j+1}(v_\xi)\ne0$ and $\ord\lambda_{j+1}(\Gamma-\xi)=\cl(\xi)$. (b) The vector $\Gamma-b$ has $x$-coordinate $z-b_x$, of order at most $1$, and $\lambda_1$ does not vanish on its leading coefficient vector. (c) $\Fib(X)\subset X(\PK)\cap\OO^M$.
\end{proof}

\begin{lemma}\label{lem:cut}
Let $X\subset V$ be a variety of dimension $j\ge1$, possibly $X=V$, and let $H$ be a polynomial over $\Qbar$ of degree at most $E$ that does not vanish on $X$. Let $X_1,\dots,X_r$ be the irreducible components of $X\cap\{H=0\}$. They are varieties of dimension $j-1$, and there are integers $\mu_i\ge1$ with
\begin{align}
&\textstyle\sum_i\mu_iN(X_i)\le N(X)\,E,\label{eq:K1}\\
&\textstyle\sum_i\mu_iI(X_i)\ge\sum_{\xi\in\Fib(X)}\min\bigl(\ord H(\Gamma),\cl(\xi)\bigr).\label{eq:K2}
\end{align}
\end{lemma}

\begin{proof}
Let $N_H\in\mathbf k(y_1,\dots,y_j)$ be the norm of $H|_X$ from $\mathbf k(X)$. Since $H|_X$ is integral over the normal ring $\mathbf k[y_{\le j}]$, $N_H$ is a nonzero polynomial. Its degree is at most $N(X)E$: the absence of points at infinity on $y_{\le j}=0$ gives $|p|\le c(1+|y_{\le j}(p)|)$ on $X(\C)$, and on the dense set where the fiber has $N(X)$ points $N_H$ is the product of the values of $H$ on the fiber. Specializing the characteristic polynomial at $y^*$ gives $N_H(y^*)=\prod_{\xi\in\Fib(X)}H(\xi)$.

The zero set of $N_H$ is the image of $X\cap\{H=0\}$. By the Cayley--Hamilton theorem $N_H$ lies in $H\cdot\mathbf k[X]$, so it vanishes on that image. Conversely, let $y^0$ be a point of $\A^j$ above which $H$ has no zero on $X$. Let $\mathcal O$ be the local ring of $\A^j$ at $y^0$ and $\mathcal A=\mathbf k[X]\otimes\mathcal O$, a finite $\mathcal O$-algebra. Every maximal ideal of $\mathcal A$ lies above the maximal ideal of $\mathcal O$, that is above $y^0$, and $H$ lies in none of them. So $H$ is a unit of $\mathcal A$. Its inverse is integral over $\mathcal O$, so the norm of $H^{-1}$ lies in the integrally closed ring $\mathcal O$, and $N_H$ is a unit of $\mathcal O$. This holds without any flatness at $y^0$.

By (F2) the image of each $X_i$ is an irreducible hypersurface of $\A^j$, and its equation is $g_{X_i}$, of degree $N(X_i)$. Distinct components have distinct images. Indeed, fix $i\ne i'$ and a point $b\in X_i\setminus X_{i'}$ over $\Qbar$. The pairs $(\lambda',p)$ with $p\in X_{i'}$ and $\lambda'_s(p-b)=0$ for $s\le j$ form a set whose projection to the space of linear maps has dimension less than that space, since the $j$ conditions on $\lambda'$ are independent and $p$ moves in dimension $j-1$. Our $\lambda$ lies outside its closure. Hence $N_H=c\prod_ig_{X_i}^{\mu_i}$ with $c\in\mathbf k^\times$ and $\mu_i\ge1$. Comparing degrees gives \eqref{eq:K1}. Evaluating at $y^*$ and using Lemma~\ref{lem:closeness}(a) gives
\[
\sum_i\mu_iI(X_i)=\ord N_H(y^*)=\sum_{\xi\in\Fib(X)}\ord H(\xi)\ge\sum_{\xi\in\Fib(X)}\min\bigl(\ord H(\Gamma),\cl(\xi)\bigr).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:components}
Let $\mathfrak L$ be a set of polynomials of degree at most $E$ and $S=V\cap\{G=0:G\in\mathfrak L\}$. The irreducible components of $S$ of codimension $q$ in $V$ have degree sum at most $hE^q$.
\end{lemma}

\begin{proof}
Build a tree of varieties with root $V$, of degree $h$. A node contained in $S$ is a leaf. For any other node $X$ choose $G\in\mathfrak L$ not vanishing on $X$, and let the children be the components of $X\cap\{G=0\}$. By (F2) and \eqref{eq:K1}, the nodes at depth $q$ have codimension $q$ and degree sum at most $hE^q$. A component of $S$ lies in a chain of nodes from the root, which ends at a leaf containing it. The leaf lies in $S$ and is irreducible, so it equals the component and sits at depth equal to its codimension. Distinct components give distinct leaves.
\end{proof}

\subsection{The splitting of an equation}\label{sec:zero-split}

The equation enters the proof only through the next lemma. Put $T=2+2D$.

\begin{lemma}\label{lem:split}
Let $G\in\mathcal L_E(\Qbar)$. Define $G_0,\dots,G_{d-1}$ by
\[
Q(x)^E\,G\bigl(x,\Phi(x,Y)\bigr)=\sum_{\nu=0}^{d-1}x^\nu G_\nu(x^d,Y).
\]
Then $G_\nu\in\mathcal L_{TE}(\Qbar)$, and if $G(\Gamma)\ne0$,
\[
\ord G(\Gamma)=\min_{G_\nu\ne0}\bigl(\nu+d\ord G_\nu(\Gamma)\bigr),
\]
the numbers on the right being distinct. In particular, if $\ord G(\Gamma)\ge\delta\ge2d$, then every nonzero $G_\nu$ satisfies $\ord G_\nu(\Gamma)\ge\delta/(2d)$.
\end{lemma}

\begin{proof}
Write $G=\sum g_{u,\beta}x^uY^\beta$ with $\lceil u/h\rceil+|\beta|\le E$, so $u\le hE$. Each term contributes $x^uQ(x)^{E-|\beta|}N(x,Y)^\beta$, a polynomial of degree at most $hE+DhE$ in $x$ and $DE$ in $Y$. So $G_\nu(x,Y)$ has degree at most $(1+D)hE/d$ in $x$ and $DE$ in $Y$, and embedded degree at most $(1+D)E+DE\le TE$. Substitute $(x,Y)=(z,Z(z^d))$. The left side becomes $Q(z)^EG(z,Z(z))$, of order $\ord G(\Gamma)$ since $Q(0)\ne0$. The right side becomes $\sum_\nu z^\nu\bigl(G_\nu(z,Z(z))\bigr)(z^d)$, whose $\nu$-th term has order $\nu+d\ord G_\nu(\Gamma)$, in the residue class of $\nu$ modulo $d$. So the order of the sum is the minimum. If $\ord G(\Gamma)\ge\delta$, each nonzero $G_\nu$ has $\ord G_\nu(\Gamma)\ge(\delta-d+1)/d\ge\delta/(2d)$.
\end{proof}

\subsection{The contact bound and the proof of Theorem~\ref{thm:zero}}\label{sec:zero-contact}

\begin{proposition}\label{prop:contact}
For $0\le j\le n$ there is a constant $C_j\ge1$, depending only on $n$, $d$ and $D$, such that every variety $X\subset V$ of dimension $j$ satisfies
\[
I(X)\le C_j\,N\,R^{j/(n+1-j)},\qquad N=N(X),\quad R=\max(1,N/h).
\]
\end{proposition}

When $h=1$ this is the bound $I(X)\le C_jN^{(n+1)/(n+1-j)}$ of \cite[Proposition~4.10]{Litsey07039}. The factor $h$ in the degree of $V$ cancels against the factor $h$ in Lemma~\ref{lem:embedded}(b), also when $a(X)=1$. This is why the constants do not depend on $h$.

\begin{proof}
We define the constants. Put $C_*=n/c_n$, $A_0=1$, $s_i=\lceil C_*A_i^n\rceil+1$ and $A_{i+1}=A_iT^{s_i}$ for $0\le i<n$, and $\mathbf A=A_n$. Put $C_0=1$ and $C_j=\max\bigl(4d+1,\,2dC_{j-1}(\mathbf A/c_n)^2\bigr)$. These depend only on $n$, $d$ and $D$.

For $j=0$ the claim is Lemma~\ref{lem:contact}(b). Let $1\le j\le n$ and assume the claim in dimension $j-1$. Let $X$ have dimension $j$. If $X$ is vertical, then $\cl(\xi)\le1$ on $\Fib(X)$ by Lemma~\ref{lem:closeness}(c), so $I(X)\le N$. Suppose $X$ is not vertical and put $a=a(X)$. By Lemma~\ref{lem:embedded}(b), $N\ge c_nha^{n+1-j}$, so
\begin{equation}\label{eq:a-bound}
a\le c_n^{-1}R^{1/(n+1-j)}.
\end{equation}
Suppose that $I(X)>C_jNR^{j/(n+1-j)}$, and put $\delta=\max_{\xi\in\Fib(X)}\cl(\xi)$. By Lemma~\ref{lem:contact}(a), $\delta\ge I(X)/N>C_j\ge4d+1$.

\emph{Step 1: a gap.} We claim that every $G\in\mathcal L_{\mathbf Aa}(\Qbar)$ with $\ord G(\Gamma)\ge\delta/(2d)$ vanishes on $X$. Suppose not, and apply Lemma~\ref{lem:cut} to $X$ and $G$, viewed as a polynomial on $\A^M$ of degree at most $\mathbf Aa$. Every $\xi\in\Fib(X)$ has $\cl(\xi)\le\delta\le2d\ord G(\Gamma)$, so by \eqref{eq:K2} and Lemma~\ref{lem:contact}(a), $\sum_i\mu_iI(X_i)\ge I(X)/(2d)$. On the other side, each $X_i$ has dimension $j-1$ and $N(X_i)\le N\mathbf Aa$ by \eqref{eq:K1}, so $\max(1,N(X_i)/h)\le R\mathbf Aa$. The induction hypothesis, \eqref{eq:K1} and \eqref{eq:a-bound} give
\[
\sum_i\mu_iI(X_i)\le C_{j-1}N\mathbf Aa\,(R\mathbf Aa)^{(j-1)/(n+2-j)}\le C_{j-1}(\mathbf A/c_n)^2\,N\,R^{j/(n+1-j)},
\]
since $\mathbf Aa\le(\mathbf A/c_n)R^{1/(n+1-j)}$ and $R\mathbf Aa\le(\mathbf A/c_n)R^{(n+2-j)/(n+1-j)}$. So
\[
I(X)\le2dC_{j-1}(\mathbf A/c_n)^2NR^{j/(n+1-j)}\le C_jNR^{j/(n+1-j)},
\]
a contradiction.

\emph{Step 2: hulls and selected components.} For $a\le E\le\mathbf Aa$ let $V_E\subset V$ be the common zero set in $V$ of $I(X)_{\le E}$. Then $X\subset V_E\ne V$, and $V_{E'}\subset V_E$ for $E'\ge E$. Call an irreducible component $C$ of $V_E$ \emph{selected} if $c(C)\ge\delta$.
\begin{itemize}
\item A component containing $X$ is selected, by Lemma~\ref{lem:contact}(c).
\item A selected $C$ is not vertical, by Lemma~\ref{lem:closeness}(c), and $a(C)\ge a$. Indeed, a polynomial $G$ of degree less than $a$ vanishing on $C$ but not on $V$ has $\ord G(\Gamma)\ge c(C)\ge\delta$ by Lemma~\ref{lem:closeness}(b), so it vanishes on $X$ by Step~1, against the definition of $a$. By Lemma~\ref{lem:embedded}(b), a selected component of codimension $q$ has degree at least $c_nha^q$. By Lemma~\ref{lem:components}, there are at most $(E/a)^q/c_n$ of them. So there are at most $C_*(E/a)^n$ selected components, all of dimension between $1$ and $n$.
\item Let $s_E$ be the largest dimension of a selected component of $V_E$ and $\mathcal S_E$ the list of selected components of that dimension. If $E\le E'$, every selected component $C'$ of $V_{E'}$ lies in a component $C$ of $V_E$ with $c(C)\ge c(C')\ge\delta$. Hence $s_{E'}\le s_E$, and if $s_{E'}=s_E$ then $\mathcal S_{E'}\subset\mathcal S_E$.
\end{itemize}

\emph{Step 3: stabilization.} For $0\le i<n$ consider the block of degrees $E=aA_iT^{l}$, $0\le l\le s_i$. These lie in $[a,\mathbf Aa]$, and consecutive blocks share their end points. The integer $s_E\in\{1,\dots,n\}$ does not increase with $E$, so it is constant on one of the $n$ blocks. On that block the lists $\mathcal S_E$ are nonempty, nested and decreasing. The first has at most $C_*A_i^n<s_i$ members, and there are $s_i+1$ lists. So two consecutive lists coincide: there is $E$ with $a\le E$, $TE\le\mathbf Aa$ and
\[
s_{TE}=s_E=:s,\qquad\mathcal S_{TE}=\mathcal S_E=:\mathcal S.
\]

\emph{Step 4: the split equations.} Let $G\in I(X)_{\le E}$, read as an element of $\mathcal L_E$, and let $G_\nu$ be as in Lemma~\ref{lem:split}. If $G$ does not vanish on $V$, then $\ord G(\Gamma)\ge c(X)\ge\delta$ by Lemmas~\ref{lem:closeness}(b) and~\ref{lem:contact}(c), so every nonzero $G_\nu$ lies in $\mathcal L_{TE}$ and has order at least $\delta/(2d)$. Since $TE\le\mathbf Aa$, Step~1 shows that $G_\nu$ vanishes on $X$. So $G_\nu$ is the restriction of an element of $I(X)_{\le TE}$, and it vanishes on $V_{TE}$, in particular on every member of $\mathcal S$. If $G$ vanishes on $V$, then $G(x,\Phi(x,Y))=0$ and all $G_\nu$ vanish.

\emph{Step 5: the transfer.} Choose $C\in\mathcal S$ with $c(C)$ largest. This is finite by Lemma~\ref{lem:closeness}(b). Use the coordinates $(u,Y)$ on $V\cong\A^{n+1}$. Let $C'\subset\A^1\times C$ be the closed set where $x^d=u$, in coordinates $(x,u,Y)$. The projection $C'\to C$ is finite, since $x$ is integral. The set $C'$ is cut out in the irreducible variety $\A^1\times C$ of dimension $s+1$ by one equation that does not vanish identically, so by (F2) every irreducible component $C''$ of $C'$ has dimension at least $s$. By finiteness it has dimension exactly $s$, and its image is closed of dimension $s$, hence equal to $C$. The map $(x,u,Y)\mapsto(x,Y)$ identifies $C'$ with a closed subset of $\A^{n+1}$, with inverse $(x,Y)\mapsto(x,x^d,Y)$. We write $C''_x$ for the image of $C''$.

Let $\Sigma\subset\Qbar$ be the finite set of zeros of $Q$, of the numerators and denominators of the $S_i$, and of $\det A$. On the open set $U=\{x\notin\Sigma\}\subset\A^{n+1}$ the map $\Psi(x,Y)=(x,\Phi(x,Y))$ is a finite morphism onto $U$. Indeed, the coordinates $Y_i$, $i\in I$, satisfy the monic equations $Y_i^{t_i}=Y'_i/S_i(x)$ over the target, and $Y_J=A(x)^{-1}(Y'_J-f(x))$. Over $\Sigma$ the map need not be finite. Let $p\in C''_x\cap U$ and $u=x^d$, so that $(u,Y)\in C$. For $G\in I(X)_{\le E}$, Step~4 and the definition of $G_\nu$ give
\[
Q(x)^EG(\Psi(p))=\sum_\nu x^\nu G_\nu(u,Y)=0.
\]
Since $Q(x)\ne0$, $\Psi(p)\in V_E$. So $\Psi(C''_x\cap U)\subset V_E$. If $C''_x\cap U$ is not empty, then $\Psi(C''_x\cap U)$ is closed in $U$ of dimension $s$ by (F2), and its Zariski closure $Z_0$ in $\A^{n+1}$ is an irreducible closed subset of $V_E$ of dimension $s$. The closure is taken after applying the finite map on $U$.

Now choose $\xi=(u(z),Y(z))\in C(\PK)\cap\OO^{n+1}$ with $\cl(\xi)>c(C)-1/4$. Let $\tau$ be the automorphism of $\PK$ over $\C$ with $\tau(z^{1/N})=z^{d/N}$. It extends $g(z)\mapsto g(z^d)$, multiplies $\ord$ by $d$ and maps $C(\PK)$ to itself, since $C$ is defined over $\Qbar$. Put $\epsilon=(\tau u-z^d)/z^d$. Then $\ord\epsilon\ge d\cl(\xi)-d>0$. Put $x=z(1+\epsilon)^{1/d}$, with the binomial series. Then $x^d=\tau u$ and
\[
\ord(x-z)\ge d\cl(\xi)-(d-1).
\]
The point $p=(x,\tau Y)$ lies in $C'_x(\PK)$, hence in some $C''_x(\PK)$. It lies in $U(\PK)$, because $x$ is not algebraic over $\Qbar$ and a nonzero polynomial over $\Qbar$ has its roots in $\Qbar$. This holds even if $\det A(0)=0$. So $C''_x\cap U\ne\emptyset$ and $\Psi(p)\in Z_0(\PK)$. We compare $\Psi(p)=(x,\Phi(x,\tau Y))$ with $(z,Z(z))=(z,\Phi(z,Z(z^d)))$. All coordinates lie in $\OO$, the polynomial $N$ has coefficients in $\Qbar[z]$, and $Q(x)$, $Q(z)$ are units of $\OO$. We have $\ord(\tau Y-Z(z^d))=d\ord(Y-Z)\ge d\cl(\xi)$. So every coordinate of $\Psi(p)-(z,Z(z))$ has order at least $d\cl(\xi)-(d-1)$, and
\[
c(Z_0)\ge\cl(\Psi(p))\ge d\cl(\xi)-(d-1)>c(C)+(d-1)c(C)-\tfrac{5d}4+1>c(C),
\]
since $c(C)\ge\delta>4d$. The set $Z_0$ lies in a component $\hat C$ of $V_E$ with $c(\hat C)\ge c(Z_0)>c(C)\ge\delta$. So $\hat C$ is selected and $\dim\hat C\ge s=s_E$. Hence $\dim\hat C=s$, $\hat C\in\mathcal S_E=\mathcal S$, and $c(\hat C)>c(C)$. This contradicts the choice of $C$ and proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:zero}}]
(i) For fixed $E$ and $m$, the elements of $\mathcal L_E(\C)$ of order at least $m$ along $\Gamma$ form the solution space of a linear system with coefficients in $\Qbar$. So it suffices to treat $H$ with algebraic coefficients. Such an $H\ne0$ does not vanish on $V$. Apply Lemma~\ref{lem:cut} to $X=V$, of dimension $n+1$ and degree $h$, and to $H$. The fiber $\Fib(V)$ contains $\Gamma$, with $\cl(\Gamma)=\infty$, so \eqref{eq:K2} gives $\ord H(\Gamma)\le\sum_i\mu_iI(V_i)$. By \eqref{eq:K1}, $N(V_i)\le hE$, so $\max(1,N(V_i)/h)\le E$. Proposition~\ref{prop:contact} with $j=n$ gives
\[
\ord H(\Gamma)\le C_n\sum_i\mu_iN(V_i)E^n\le C_nhE^{n+1}.
\]
Put $C=C_n$.

(ii) We show that every integer $v_0$ with $0\le v_0\le chE^{n+1}$ is the exact order $\ord G(\Gamma)$ of some $G\in\mathcal L_E(\Qbar)$, for a suitable $c$. Then $G_0,\dots,G_{m-1}$ with exact orders $0,\dots,m-1$ give a triangular basis of $\Qbar[z]/(z^m)$. The evaluation map is given by a matrix with entries in $K$, so its rank over $K$ equals its rank over $\Qbar$, which is $m$.

Put $\eta=1/(2^{n+1}C(n+1)!)$. Start with $v=v_0$. While $v\ge Ch$, let $a=\lfloor(v/(Ch))^{1/(n+1)}\rfloor\ge1$. By Lemma~\ref{lem:embedded}(a), $\dim\mathcal L_a\ge ha^{n+1}/(n+1)!+1$, so linear algebra gives a nonzero $G\in\mathcal L_a(\Qbar)$ with $u:=\ord G(\Gamma)\ge ha^{n+1}/(n+1)!$. By (i), $u\le Cha^{n+1}\le v$. Since $a\ge(v/(Ch))^{1/(n+1)}/2$, we get $u\ge\eta v$. Record $G$ and replace $v$ by $v-u\le(1-\eta)v$. After finitely many steps $v<Ch$, and the monomial $x^v$ has order $v$ and embedded degree at most $\lceil C\rceil$. The product of the recorded polynomials and $x^v$ has order exactly $v_0$. The degrees of the recorded polynomials are at most $(v_0(1-\eta)^r/(Ch))^{1/(n+1)}$ at the $r$-th step, so their sum is at most
\[
\frac{(c/C)^{1/(n+1)}E}{1-(1-\eta)^{1/(n+1)}}\le\frac E2
\]
if $c$ is small enough. If $E\ge2\lceil C\rceil$ the total embedded degree is at most $E$. If $E<2\lceil C\rceil$, we also require $c(2\lceil C\rceil)^{n+1}\le1$. Then $v_0\le h$, and $x^{v_0}$ alone has embedded degree at most $1\le E$. The resulting $c$ depends only on $n$, $d$ and $D$.
\end{proof}
\section{The arithmetic comparison}\label{sec:comparison}

This section proves that algebraic independence of the functions passes to their leading coefficients and constant terms at every algebraic point. It is the only place where the inequality $t_i<d$ is used. The proof is an interpolation determinant in the sense of Laurent, as presented in \cite{Waldschmidt00}, with two features. The putative relation, carried to depth $k$ by the change of functions, keeps its degree, and its multiples are columns of the determinant. Then only a small proportion of the evaluation rows pays the height of the point $\alpha^{d^k}$. No height of the transcendental values is used.

\begin{proposition}\label{prop:comparison}
Let $W_1,\dots,W_p$ and $F$ be as in Setting~\ref{set:functions}, with $n=p+l\ge1$, and let $\alpha\in\Qbar$ with $0<|\alpha|<1$.
\begin{enumerate}
\item[(a)] Assume that $A$ is invertible and that $W_1,\dots,W_p,F_1,\dots,F_l$ are algebraically independent over $\Qbar(z)$. Then $\lc_\alpha W_1,\dots,\lc_\alpha W_p,\ct_\alpha F_1,\dots,\ct_\alpha F_l$ are algebraically independent over $\Qbar$.
\item[(b)] The same holds if $A$ is replaced by a matrix $A(z)\in GL_l(\Qbar(z))$ regular at $0$, provided that $A$ and $f$ are regular and $A$ is invertible at every point $\alpha^{d^j}$, $j\ge0$. Then $F$ is regular at $\alpha$ and $\ct_\alpha F=F(\alpha)$.
\end{enumerate}
\end{proposition}

We prove (a) and (b) together. Write $w_i=\lc_\alpha W_i$ and $u=\ct_\alpha F$, and suppose that $P(w,u)=0$ for a nonzero $P\in\Qbar[Y_1,\dots,Y_p,T_1,\dots,T_l]$. Its degree $s$ is at least $1$. Let $K\subset\C$ be a number field containing $\alpha$ and the coefficients of $P$, of the $R_i$, of $f$ and of $A$. The place of $K$ given by the inclusion $K\subset\C$ is denoted $\iota$, and $\lambda=\log(1/|\alpha|)$. All constants $c_1,c_2,\dots$ depend on these data but not on the depth $k$.

\subsection{The relation at depth \texorpdfstring{$k$}{k}}\label{sec:comparison-transport}

For an integer $k$ put
\[
L=d^k,\quad y=\alpha^L,\quad q_i=t_i^k,\quad h=\max(1,q_1,\dots,q_p),\quad Z=(W_1^{q_1},\dots,W_p^{q_p},F_1,\dots,F_l).
\]
The functions $Z$ change with $k$. They are algebraically independent over $\Qbar(z)$: a relation $G(z,Z)=0$ gives the relation $G(z,Y_1^{q_1},\dots,Y_p^{q_p},T)=0$ for $(W,F)$, and this polynomial is not zero because the substitution $Y_i\mapsto Y_i^{q_i}$ maps distinct monomials to distinct monomials. They satisfy
\begin{equation}\label{eq:powered}
W_i^{q_i}=R_i^{q_i}\,\sigma\bigl(W_i^{q_i}\bigr)^{t_i},\qquad F=f+A\,\sigma F.
\end{equation}
So the large multipliers $R_i^{q_i}$ appear only in the degree in $z$, while the degree in the state stays $t_i$.

By Lemma~\ref{lem:iteration}, for $k\ge k_0$ we have $w_i=c_{i,k}W_i(y)^{q_i}$ with $c_{i,k}\in K^\times$, and $u=g_k+M_kF(y)$, where $M_k=A^k$ and $g_k=\ct_\alpha h_k$ in case (a), and $M_k=A_k(\alpha)$ and $g_k=h_k(\alpha)$ in case (b). The matrix $M_k$ is invertible. Put
\[
P_k(Y,T)=P\bigl((c_{i,k}Y_i)_i,\ g_k+M_kT\bigr).
\]
This is the image of $P$ under an invertible affine change of variables over $K$. So $P_k$ is nonzero of degree exactly $s$, and $P_k(Z(y))=0$. We stress that the relation does not change degree: the expensive factors $c_{i,k}$ only rescale the variables.

\begin{lemma}\label{lem:Pk}
$\haff(P_k)\le c_1hL$ for $k\ge k_0$.
\end{lemma}

\begin{proof}
Let $\mathcal N_k$ be the augmented matrix $\begin{pmatrix}M_k&g_k\\0&1\end{pmatrix}$. Expanding the monomials of $P$ after the substitution, every coefficient of $P_k$ is a sum of at most $c_2$ products of one coefficient of $P$, at most $s$ factors $c_{i,k}$ and at most $s$ entries of $\mathcal N_k$, where $c_2$ depends only on $s$ and $n$. Hence $\haff(P_k)\le\haff(P)+\log c_2+s\sum_i\h(c_{i,k})+s\,\haff(\mathcal N_k)$. By Lemma~\ref{lem:iteration}, $\h(c_{i,k})\le C(t_id)^k\le ChL$ and $\haff(\mathcal N_k)\le CL$.
\end{proof}

\subsection{The interpolation matrix}\label{sec:comparison-matrix}

We apply Theorem~\ref{thm:zero} to $Z$, with $n=p+l$. Write $R_i=P_i/Q_i$ with $P_i(0)=Q_i(0)=1$, and let $Q_f\in\Qbar[z]$, $Q_f(0)\ne0$, be a common denominator of $f$, and of $A$ in case (b). The polynomial $Q=Q_f\prod_iQ_i^{q_i}$ satisfies $Q(0)\ne0$ and clears all denominators in \eqref{eq:powered}, and $Q$, $QR_i^{q_i}$, $Qf$ and $QA$ have degree at most $Dh$ for a suitable $D$ independent of $k$, with $D\ge\max_it_i$. The matrix $A$ is invertible over $\Qbar(z)$. So Theorem~\ref{thm:zero} applies, and its constants $C$ and $c$ do not depend on $k$.

Let $b=k$, and put
\[
p_0=2hb,\qquad N=\binom{b+n}{n},\qquad J=\binom{b-s+n}{n},\qquad e=N-J,\qquad m=\lfloor chb^{n+1}\rfloor.
\]
For large $k$ we have $1\le N\le m$ and $hb\le m$. We write $\mathbf Y=(Y,T)$ for all $n$ variables and $\beta,\gamma\in\N^n$ for exponents. Consider the matrix $\mathfrak M$ over $K$ with $m+N$ rows: $m$ \emph{Taylor rows} indexed by $0\le j<m$, and $N$ \emph{evaluation rows} indexed by $|\gamma|\le b$. It has two kinds of columns.
\begin{itemize}
\item For $0\le u\le p_0$ and $|\beta|\le b$, the column $(u,\beta)$ has entry $[z^j](z^uZ^\beta)$ in the Taylor row $j$ and entry $\mathbf 1_{\gamma=\beta}\,y^u$ in the evaluation row $\gamma$.
\item For $|\gamma'|\le b-s$, the \emph{relation column} $\gamma'$ has entry $0$ in every Taylor row and, in the evaluation row $\gamma$, the coefficient of $\mathbf Y^\gamma$ in $\mathbf Y^{\gamma'}P_k(\mathbf Y)$.
\end{itemize}
The evaluation rows read the coefficients in $\mathbf Y$ of a polynomial in $(z,\mathbf Y)$ at $z=y$. There are $J$ relation columns. They are linearly independent, since multiplication by $P_k$ is injective on polynomials of degree at most $b-s$.

\begin{lemma}\label{lem:rowrank}
For large $k$ the columns of the first kind already span $K^{m+N}$.
\end{lemma}

\begin{proof}
Let $(\rho_j)_{j<m}$, $(\rho'_\gamma)_{|\gamma|\le b}$ in $K$ annihilate all columns of the first kind. For a polynomial $G=\sum g_{u,\beta}z^u\mathbf Y^\beta$ with $u\le p_0$ and $|\beta|\le b$ put
\[
\omega(G)=\sum_{j<m}\rho_j\,[z^j]G(z,Z(z))+\sum_{\gamma}\rho'_\gamma\,[\mathbf Y^\gamma]G(y,\mathbf Y).
\]
Then $\omega$ vanishes on every monomial, hence on every such $G$. Take $G=(z-y)G'$ with $G'\in\mathcal L_b(K)$. The monomials of $G'$ satisfy $u\le hb$, so $G$ is admissible because $hb+1\le p_0$, and $G(y,\mathbf Y)=0$. So $\sum_j\rho_j[z^j]\bigl((z-y)G'(z,Z)\bigr)=0$ for all $G'\in\mathcal L_b(K)$. By Theorem~\ref{thm:zero}(ii) with $E=b$, the jets of $G'(z,Z)$ modulo $z^m$ fill $K[z]/(z^m)$, and multiplication by $z-y$ is bijective on $K[z]/(z^m)$ since $y\ne0$. So all $\rho_j$ vanish. Taking $G=\mathbf Y^\gamma$ then gives $\rho'_\gamma=0$.
\end{proof}

By Lemma~\ref{lem:rowrank} the $J$ relation columns can be completed by $m+e$ columns of the first kind to a basis of $K^{m+N}$. Let $\mathfrak D$ be the resulting square submatrix of $\mathfrak M$ and $\Delta=\det\mathfrak D\in K^\times$. The matrix $\mathfrak D$ uses every row of $\mathfrak M$ and all relation columns.

\subsection{Heights of the rows}\label{sec:comparison-heights}

Let $C_0$ be the integer of Lemma~\ref{lem:functions}(c). Then $(z^uZ^\beta)(C_0z)$ has coefficients in $\OO_K$, so $C_0^j[z^j](z^uZ^\beta)$ is integral. At the archimedean places, the conjugates of the $W_i$ and of $F$ under the embeddings of $K$ are the analogous functions for the conjugate data, and they are holomorphic near $0$. Fix $0<\rho<1$ and $B_1\ge1$ such that all of them are holomorphic and bounded by $B_1$ on $|z|\le\rho$. The function $z^uZ^\beta$ is a product of at most $\sum_iq_i\beta_i+\sum_{\nu>p}\beta_\nu\le hb$ such functions times $z^u$. Cauchy's estimate gives $|\tau([z^j](z^uZ^\beta))|\le B_1^{hb}\rho^{-j}$ for every embedding $\tau$. Hence for the Taylor row $j$
\begin{equation}\label{eq:taylorrow}
\sum_vn_v\log^+\max_{u,\beta}\bigl|[z^j](z^uZ^\beta)\bigr|_v\le hb\log B_1+j\log(C_0/\rho)\le c_3(hb+j).
\end{equation}
The entries of the evaluation rows are $0$, powers $y^u$ with $u\le p_0$, and coefficients of $P_k$. We have $\h(y)=L\h(\alpha)$.

\subsection{The determinant}\label{sec:comparison-det}

\emph{An upper bound at every place.} In each nonzero term of the expansion of $\Delta$, the $J$ relation columns meet $J$ distinct evaluation rows, since they vanish in the Taylor rows. The remaining $e$ evaluation rows meet columns of the first kind, and the $m$ Taylor rows meet columns of the first kind. So at every place $v$,
\[
\log|\Delta|_v\le\epsilon_v\log((m+N)!)+\sum_{j<m}\log^+\max_{u,\beta}\bigl|[z^j](z^uZ^\beta)\bigr|_v+J\log^+\max|P_k|_v+ep_0\log^+|y|_v,
\]
where $\epsilon_v=1$ at the archimedean places and $0$ otherwise, and $\max|P_k|_v$ is the largest coefficient. Summing with the weights $n_v$ and using \eqref{eq:taylorrow}, Lemma~\ref{lem:Pk}, $(m+N)!\le(2m)^{2m}$ and $hb\le m$, we get
\begin{equation}\label{eq:detupper}
\sum_vn_v\log|\Delta|_v\le c_4\bigl(m^2+JhL+ep_0L\bigr).
\end{equation}
Only $e$ evaluation rows pay the height $p_0L\h(\alpha)$. Charging all $N$ of them would destroy the argument.

\emph{The saving at $\iota$.} At the place $\iota$ we compute $\Delta$ as a complex number and change it by row operations. These are made after $\mathfrak D$ has been chosen, and they do not change its determinant. First replace the evaluation row $\gamma=0$ by $\sum_\gamma Z(y)^\gamma$ times the evaluation row $\gamma$, where $Z(y)\in\C^n$ is the vector of values. The coefficient of the old row is $Z(y)^0=1$, so the determinant is unchanged. In the relation column $\gamma'$ the new entry is $Z(y)^{\gamma'}P_k(Z(y))=0$. In the column $(u,\beta)$ it is $y^uZ(y)^\beta$. Next subtract $y^j$ times the Taylor row $j$ for every $j<m$. The relation entries stay $0$. The entry in the column $(u,\beta)$ becomes the tail of the Taylor series of $z^uZ(z)^\beta$ at $z=y$, which converges since $|y|<\rho$ for large $k$:
\[
\Bigl|\sum_{j\ge m}y^j[z^j](z^uZ^\beta)\Bigr|\le B_1^{hb}\sum_{j\ge m}(|y|/\rho)^j\le2B_1^{hb}(|y|/\rho)^m\le e^{-mL\lambda/2}
\]
for large $k$, because $hb\le m$ and $L\to\infty$. Every nonzero term of the new expansion contains one entry of this row from a column of the first kind. All other rows are unchanged, and $|y|<1$. So at $\iota$ the bound above improves by $mL\lambda/2$:
\[
\log|\Delta|_\iota\le\log((m+N)!)+\sum_{j<m}\log^+\max_{u,\beta}\bigl|[z^j](z^uZ^\beta)\bigr|_\iota+J\log^+\max|P_k|_\iota-\frac{mL\lambda}2.
\]
The values $Z(y)$ are transcendental, but they enter only this local computation. No height of them is used.

\emph{Conclusion.} By the product formula and $n_\iota\ge1/[K:\Q]$, the two bounds give $mL\le c_5(m^2+JhL+ep_0L)$, that is
\[
1\le c_5\Bigl(\frac mL+\frac{Jh}m+\frac{ep_0}m\Bigr).
\]
We have $m/L\le ck^{n+1}\bigl(\max(1,t_1,\dots,t_p)/d\bigr)^k$, and $Jh/m\le Nh/m=O(1/k)$. Finally $e=\sum_{0\le i<s}\binom{b-i+n-1}{n-1}=O(b^{n-1})$, so $ep_0/m=O(1/k)$. All three terms tend to $0$ as $k\to\infty$, because $\max_it_i<d$. This contradiction proves Proposition~\ref{prop:comparison}.

\begin{remark}\label{rem:boundary}
The inequality $t_i<d$ enters only through $m/L\to0$, that is $hk^{n+1}=o(d^k)$. Theorem~\ref{thm:zero} and the construction of $\mathfrak D$ use no relation between the $t_i$ and $d$, and the eigenvalues of $A$ are arbitrary. At $\max_it_i=d$ the ratio $m/L$ is of order $k^{n+1}$, and the inequality gives no contradiction. The method says nothing at $t_i=d$.
\end{remark}

\begin{remark}\label{rem:orbit}
The orbit condition in Proposition~\ref{prop:comparison}(b) cannot be dropped. Let $F_1=f_1+c\,\sigma F_1$ be a transcendental scalar example with constant $c$, regular at $\alpha$, and put $G=(1-z/\alpha)F_1$. Then $G=(1-z/\alpha)f_1+c\,\frac{1-z/\alpha}{1-z^d/\alpha}\,\sigma G$, a normalized equation with rational matrix regular at $0$. The function $G$ is transcendental, but $G(\alpha)=0$. The new slope vanishes at $\alpha$, since $1-\alpha^{d-1}\ne0$, so it is not invertible on the orbit.
\end{remark}
\section{Functional relations and the proof of Theorem~\ref{thm:main}}\label{sec:relations}

This section determines all algebraic relations among the functions of Setting~\ref{set:functions} over $\Qbar(z)$, and then deduces Theorem~\ref{thm:main} from Proposition~\ref{prop:comparison}. Sections~\ref{sec:rational-products}--\ref{sec:mixed} are functional and use only Section~\ref{sec:setting}. Functional criteria of this kind are known in part. For one common weight $t$, Amou and V\"a\"an\"anen proved that products are algebraically independent over $\C(z)$ if and only if their multipliers are multiplicatively independent modulo $\{h/(\sigma h)^t\}$ \cite[Theorem~1]{AV18}. For $t=1$ this is contained in \cite[Corollary~8]{Kubota77}. Lemmas~\ref{lem:oneweight} and~\ref{lem:monomial} recover this within one weight. Greuel showed that for equations $f_i(z)=P_i(z,f_i(z^d))$ of pairwise distinct degrees a dependence forces one of the functions to be rational \cite{GreuelArch}. Our proof of Lemma~\ref{lem:oneweight} follows the field-degree argument of \cite[Section~5]{Greuel}. We include complete proofs, since the linear functions and the mixed case need them in this form.

\subsection{Rational products and saturation}\label{sec:rational-products}

\begin{lemma}\label{lem:algrational}
Let $t\ge1$, $S\in\Qbar(z)$, and let $U\in1+z\C[[z]]$ satisfy $U=S\,(\sigma U)^t$. If $U$ is algebraic over $\C(z)$, then $U\in\Qbar(z)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:functions}(a), $U$ has algebraic coefficients, and by Lemma~\ref{lem:residues}(d) it is algebraic over $\Qbar(z)$, of some degree $D$. Let $\mu(z,Y)$ be its minimal polynomial. By Lemma~\ref{lem:residues}(b), the ideal of $\sigma U$ over $\Qbar(z)$ is generated by $\mu(z^d,Y)$, which is therefore the minimal polynomial of $\sigma U$. In particular $[\Qbar(z,\sigma U):\Qbar(z)]=D$. Since $U=S(\sigma U)^t$ lies in $\Qbar(z,\sigma U)$, the two fields $\Qbar(z,U)\subset\Qbar(z,\sigma U)$ coincide. Let $\Norm$ denote the norm from this field to $\Qbar(z)$. Then $\Norm(\sigma U)=\sigma\Norm(U)$, and taking norms in $U=S(\sigma U)^t$ gives
\[
\Norm(U)=S^D\,\sigma\bigl(\Norm(U)\bigr)^t.
\]
So $V=U^D/\Norm(U)$ is a nonzero Laurent series with $V=(\sigma V)^t$. Its order $\omega$ satisfies $\omega=dt\omega$, so $\omega=0$. If $V$ had a first nonconstant term $v_bz^b$, $b\ge1$, the right side would have no term of degree $b$. So $V$ is constant, and $H:=U^D$ is a rational function with $H(0)=1$ and $H=S^D(\sigma H)^t$.

For $\zeta\in\Qbar^\times$ put $m_\zeta=\ord_\zeta H$. Since $z\mapsto z^d$ is unramified at $\zeta$, $m_\zeta=D\ord_\zeta S+t\,m_{\zeta^d}$, so $m_\zeta\equiv t\,m_{\zeta^d}\pmod D$. We claim that $D$ divides every $m_\zeta$. Let $p^e$ be a prime power exactly dividing $D$. If $p\mid t$, choose $j$ with $p^e\mid t^j$. Then $m_\zeta\equiv t^jm_{\zeta^{d^j}}\equiv0\pmod{p^e}$. If $p\nmid t$, choose $j$ with $d^j$ larger than the number of zeros and poles of $H$. Some $d^j$-th root $\zeta'$ of $\zeta$ has $m_{\zeta'}=0$, and $0=m_{\zeta'}\equiv t^jm_\zeta\pmod{p^e}$ gives $p^e\mid m_\zeta$. Now $H=\prod_\zeta(1-z/\zeta)^{m_\zeta}$, because both sides have the same zeros and poles in $\C$ and the value $1$ at $0$. So $G=\prod_\zeta(1-z/\zeta)^{m_\zeta/D}$ is rational with $G^D=U^D$ and $G(0)=U(0)=1$. Then $U/G$ is a $D$-th root of unity with constant term $1$, and $U=G$.
\end{proof}

\begin{corollary}\label{cor:saturation}
Let $t$ be a weight and $v\in\Z^{I_t}$. Then $v\in\Lambda_t$ if and only if $W^v\in\Qbar(z)$, and in that case $H_v=W^v$. The function $H_v$ is unique, $H_{v+v'}=H_vH_{v'}$, and $\Lambda_t$ is a subgroup of $\Z^{I_t}$. The lattices $\Lambda_t$ and $\Lambda$ are saturated.
\end{corollary}

\begin{proof}
The product $W^v=\prod_{i\in I_t}W_i^{v_i}$ is the solution in $1+z\C[[z]]$ of $U=R^v(\sigma U)^t$. If $v\in\Lambda_t$, then $H_v$ is a solution of the same equation in $1+z\C[[z]]$, so $H_v=W^v$ by Lemma~\ref{lem:functions}(a). Conversely, if $W^v$ is rational, $H=W^v$ satisfies the defining identity. Uniqueness and the group law follow. If $rv\in\Lambda_t$ for some $r\ge1$, then $(W^v)^r$ is rational, so $W^v$ is algebraic and hence rational by Lemma~\ref{lem:algrational}. So $\Lambda_t$ is saturated, and so is the direct sum $\Lambda$.
\end{proof}

The next remark makes precise why weighted products of weight at least $2$ fall outside the linear theory. It is not used later.

\begin{remark}\label{rem:nolinear}
A normalized rational function $H$ is a weighted product of every weight $t$, with multiplier $H/(\sigma H)^t$. Let now $W=R(\sigma W)^t$ be a normalized product with $t\ge2$ that is not rational. By Lemma~\ref{lem:algrational} it is transcendental, and so is every $\sigma^kW$, by Lemma~\ref{lem:residues}(b). By \eqref{eq:iterate}, $\Qbar(z,W)=\Qbar(z,(\sigma^kW)^{t^k})$, so
\[
[\Qbar(z,\sigma^kW):\Qbar(z,W)]=t^k.
\]
Moreover $\sigma^jW$ is a nonzero rational multiple of $(\sigma^kW)^{t^{k-j}}$ for $j\le k$. These are distinct powers of a transcendental function, so $W,\sigma W,\dots,\sigma^kW$ are linearly independent over $\C(z)$. By a finite linear Mahler system we mean a first-order system $F=f+A(z)\sigma F$ with $f\in\Qbar(z)^N$ and $A\in M_N(\Qbar(z))$, possibly singular. A linear equation $\sum_{k\le r}a_k(z)\,g(z^{d^k})=b(z)$ with $a_0\ne0$ reduces to such a system through its companion matrix. Suppose that $W$ is a coordinate of a solution $F$ of such a system. Let $\mathcal V_j$ be the $\Qbar(z)$-span of $1,\sigma^jF_1,\dots,\sigma^jF_N$, and $\mathcal A_j\subset\Qbar(z)^{N+1}$ the space of affine relations $c_0+\sum_ic_i\sigma^jF_i=0$. The system gives $\mathcal V_j\subset\mathcal V_{j+1}$, and $\dim\mathcal V_j=N+1-\dim\mathcal A_j$. Let $(c_i)\in\mathcal A_{j+1}$ and split $c_i=\sum_{\nu<d}z^\nu c_{i,\nu}(z^d)$ with $c_{i,\nu}\in\Qbar(z)$. Then $\sum_\nu z^\nu\,\sigma\bigl(c_{0,\nu}+\sum_ic_{i,\nu}\sigma^jF_i\bigr)=0$, and Lemma~\ref{lem:residues}(a) shows that each $(c_{i,\nu})_i$ lies in $\mathcal A_j$. So $\mathcal A_{j+1}$ is the $\Qbar(z)$-span of $\sigma(\mathcal A_j)$. Vectors with entries in $\Qbar(z^d)$ that are independent over $\Qbar(z^d)$ stay independent over $\Qbar(z)$, again by Lemma~\ref{lem:residues}(a), so $\dim\mathcal A_{j+1}=\dim\mathcal A_j$. Hence $\mathcal V_j=\mathcal V_{j+1}$. Then all $\sigma^kW$ lie in $\mathcal V_0$, of dimension at most $N+1$, a contradiction for $k\ge N+1$. So $W$ is a coordinate of no finite linear Mahler system in the base $d$. Its logarithmic derivative is one, by Lemma~\ref{lem:derivcolumn}.
\end{remark}

\subsection{Minimal dependence among products}\label{sec:minimal}

In this subsection $W_1,\dots,W_r$ are products as in Setting~\ref{set:functions}, numbered so that they are algebraically dependent over $\Qbar(z)$ while every proper subfamily is independent.

\begin{lemma}\label{lem:oneweight}
If $r\ge2$, then $t_1=\dots=t_r$.
\end{lemma}

\begin{proof}
For $j\ge0$ let $L_j=\Qbar(z,\sigma^jW_1,\dots,\sigma^jW_r)$, and let $E_{i,j}$ be the same field without $\sigma^jW_i$. The field $L_0$ has transcendence degree $r-1$, like $E_{i,0}$, so $[L_0:E_{i,0}]$ is finite. By Lemma~\ref{lem:residues}(c), $[L_j:E_{i,j}]=[L_0:E_{i,0}]$. By \eqref{eq:iterate}, $L_0\subset L_j$ and $E_{i,0}\subset E_{i,j}$. The functions $\sigma^jW_\nu$, $\nu\ne i$, are algebraically independent, and $E_{i,0}$ is generated over $\Qbar(z)$ by their powers $(\sigma^jW_\nu)^{t_\nu^j}$, since the factors $B_{\nu,j}$ are rational. So $[E_{i,j}:E_{i,0}]=\prod_{\nu\ne i}t_\nu^j$. Computing $[L_j:E_{i,0}]$ through $L_0$ and through $E_{i,j}$ gives
\[
[L_j:L_0]=[E_{i,j}:E_{i,0}]=\prod_{\nu\ne i}t_\nu^j.
\]
The left side does not depend on $i$. So $t_i^j$ does not depend on $i$, and all weights are equal.
\end{proof}

\begin{lemma}\label{lem:monomial}
Let $t$ be the common weight of $W_1,\dots,W_r$. Then $\Lambda_t$ contains a nonzero vector supported in $\{1,\dots,r\}$.
\end{lemma}

\begin{proof}
If $r=1$, $W_1$ is algebraic, hence rational by Lemma~\ref{lem:algrational}, and $(1)\in\Lambda_t$. Let $r\ge2$. The prime ideal of relations of $W=(W_1,\dots,W_r)$ in $\Qbar(z)[Y_1,\dots,Y_r]$ has height one, so it is generated by an irreducible polynomial $P=\sum_\alpha P_\alpha(z)Y^\alpha$. Its support contains at least two exponents, since the $W_i$ are not zero. By Lemma~\ref{lem:residues}(b), for every $j$ the ideal of $\sigma^jW$ is generated by $P^{(j)}=P(z^{d^j},Y)$.

\emph{The case $t=1$.} The polynomial $P(z,(R_iY_i)_i)$ vanishes at $\sigma W$, so it is a multiple of $P(z^d,Y)$. Both have the same support, so the multiplier $\mu$ lies in $\Qbar(z)^\times$. For two exponents $\alpha\ne\beta$ in the support, comparing coefficients gives $R^\alpha P_\alpha=\mu\,\sigma P_\alpha$ and $R^\beta P_\beta=\mu\,\sigma P_\beta$. So $R^{\alpha-\beta}=\sigma g/g$ with $g=P_\alpha/P_\beta$. The $R_i$ are units at $0$, so $(d-1)\ord_0g=0$. Then $H=g(0)/g$ satisfies $H(0)=1$ and $R^{\alpha-\beta}=H/\sigma H$, and $\alpha-\beta$ is a nonzero vector of $\Lambda_1$.

\emph{The case $t\ge2$.} Fix $j\ge1$ and put $q=t^j$. By \eqref{eq:iterate}, $(\sigma^jW_i)^q=W_i/B_{i,j}\in L_0$, and $L_0$ contains all roots of unity. So $L_j/L_0$ is a Kummer extension. Its Galois group $G$ acts by $g(\sigma^jW_i)=\zeta_{g,i}\sigma^jW_i$ with $\zeta_g\in\mu_q^r$, faithfully, and $|G|=[L_j:L_0]=q^{r-1}$ by the proof of Lemma~\ref{lem:oneweight}. Each $g$ fixes $\Qbar(z)$, so $P^{(j)}(z,\zeta_gY)$ vanishes at $\sigma^jW$. It has the same support as $P^{(j)}$, so it is a scalar multiple of $P^{(j)}$, and comparing two coefficients gives $\zeta_g^{\alpha-\beta}=1$ for all $\alpha,\beta$ in the support.

Let $\mathcal D\subset\Z^r$ be the group generated by the differences of exponents in the support. Suppose $\mathcal D$ contains two independent vectors $v_1,v_2$, and let $b_1,b_2$ be the elementary divisors of the $2\times r$ matrix with rows $v_1,v_2$. The elements $\zeta\in\mu_q^r$ with $\zeta^{v_1}=\zeta^{v_2}=1$ form a group of order $q^{r-2}\gcd(q,b_1)\gcd(q,b_2)\le q^{r-2}|b_1b_2|$. This group contains the image of $G$, so $q^{r-1}\le q^{r-2}|b_1b_2|$, which fails for large $j$. Hence $\mathcal D=\Z v$ for some $v\ne0$. Choose $\alpha_0$ in the support such that every exponent is $\alpha_0+k_\alpha v$ with $k_\alpha\ge0$. Then $P=Y^{\alpha_0}\widetilde P(z,Y^v)$ in the Laurent ring, with $\widetilde P(z,X)=\sum_\alpha P_\alpha X^{k_\alpha}$ nonconstant in $X$. Since $W^{\alpha_0}\ne0$, $\widetilde P(z,W^v)=0$, so $W^v$ is algebraic. It is the normalized solution of $U=R^v(\sigma U)^t$, so it is rational by Lemma~\ref{lem:algrational}, and $v\in\Lambda_t$ by Corollary~\ref{cor:saturation}.
\end{proof}

\subsection{Linear functions}\label{sec:linear}

Let $F=f+A\sigma F$ be as in Setting~\ref{set:functions}. The matrix $A$ acts on rows by $b\mapsto bA$.

\begin{lemma}\label{lem:linearrows}
\begin{enumerate}
\item[(a)] $EA\subseteq E$. So $E$ is the direct sum of its intersections with the generalized eigenspaces of $A$ on rows, and $E$ contains the generalized eigenspace for the eigenvalue $0$.
\item[(b)] If $A$ is diagonal and $b$ is supported on the coordinates with eigenvalue $c$, then $b\in E$ if and only if $bf=G-c\,\sigma G$ for some $G\in\Qbar(z)$ with $G(0)=0$. In that case $G=G_b=bF$.
\item[(c)] Let the rows of $B_E$ be a basis of $E$, and complete them by the rows of $B'$ to a basis of $\Qbar^{1\times l}$. Then $F'=B'F$ satisfies $F'=f'+A'\sigma F'$ with $f'$ rational, $f'(0)=0$, $F'(0)=0$ and $A'$ constant and invertible, and no nonzero constant row $c$ has $cF'\in\Qbar(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $b\in E$. Then $\sigma(bAF)=bA\sigma F=bF-bf$ is rational. A rational function whose expansion lies in $\C((z^d))$ is of the form $H(z^d)$ with $H$ rational, by Lemma~\ref{lem:residues}(a). So $bAF=H$ is rational. Projections onto generalized eigenspaces are polynomials in $A$, which gives the decomposition. If $bA^l=0$, then $bF=\sum_{j<l}bA^jf(z^{d^j})$ by \eqref{eq:iterate}, which is rational.

(b) If $bF=G$ is rational, then $bF=bf+c\,\sigma(bF)$, so $bf=G-c\sigma G$, and $G(0)=0$ since $F(0)=0$. Conversely, $G$ and $bF$ are two solutions in $z\C[[z]]$ of $X=bf+c\,\sigma X$, and they coincide by the uniqueness in Lemma~\ref{lem:functions}(a).

(c) Write $B'A=XB_E+A'B'$, which is possible since the rows of $B_E$ and $B'$ form a basis. With $G=B_EF$ rational, $F'=B'f+B'A\sigma F=B'f+X\sigma G+A'\sigma F'$. So $f'=B'f+X\sigma G$ is rational and vanishes at $0$. The matrix $A'$ represents $b\mapsto bA$ on the quotient $\Qbar^{1\times l}/E$. Write $\Qbar^{1\times l}=V_0\oplus V_1$ with $V_0$ the generalized eigenspace for $0$ and $V_1$ the sum of the others. By (a), $E=V_0\oplus(E\cap V_1)$, so the quotient is $V_1/(E\cap V_1)$, on which $A$ acts invertibly. So $A'$ is invertible. If $cF'$ is rational, then $cB'\in E$, and $c=0$.
\end{proof}

\begin{lemma}\label{lem:linearindep}
Let $F=f+A\sigma F$ with $A\in GL_l(\Qbar)$, $f\in\Qbar(z)^l$, $f(0)=0$ and $F(0)=0$, and assume that no nonzero constant row $c$ has $cF\in\Qbar(z)$. Then $F_1,\dots,F_l$ are algebraically independent over $\Qbar(z)$.
\end{lemma}

\begin{proof}
A constant change of coordinates preserves the hypotheses, so we may assume that $A$ is lower triangular. Order the monomials $T^\beta$ in $T_1,\dots,T_l$ by total degree and then lexicographically, with $T_l>T_{l-1}>\dots>T_1$. Under $T\mapsto f+AT$ the monomial $T^\beta$ goes to $\lambda_\beta T^\beta$ plus smaller monomials, where $\lambda_\beta=\prod_iA_{ii}^{\beta_i}\ne0$. Indeed each $T_i$ goes to $A_{ii}T_i$ plus a combination of $T_k$, $k<i$, and a rational function, and each replacement of a variable by a smaller one or by a constant lowers the monomial.

Suppose that $F$ is dependent, and choose a nonzero $P\in\Qbar(z)[T]$ with $P(z,F)=0$ whose leading monomial $T^\beta$ is smallest, normalized to leading coefficient $1$. The polynomial
\[
\widetilde P(z,T)=P(z,f+AT)-\lambda_\beta P(z^d,T)
\]
vanishes at $T=\sigma F$, because $P(z,f+A\sigma F)=P(z,F)=0$ and $P(z^d,\sigma F)=\sigma(P(z,F))=0$. Its leading monomial is smaller than $T^\beta$. Write $\widetilde P=\sum_{\nu<d}z^\nu\widetilde P_\nu(z^d,T)$. By Lemma~\ref{lem:residues}(a) each $\widetilde P_\nu$ vanishes at $F$, and its leading monomial is at most that of $\widetilde P$. By minimality all $\widetilde P_\nu$ vanish, so
\begin{equation}\label{eq:Pinvariant}
P(z,f+AT)=\lambda_\beta P(z^d,T).
\end{equation}
Differentiate \eqref{eq:Pinvariant} in $T$ and put $T=\sigma F$. The column $g=(\nabla_TP)(z,F)\in\Qbar((z))^l$ satisfies $A^{\mathsf t}g=\lambda_\beta\sigma g$. Every Laurent solution of this equation is constant. Indeed, if $g\ne0$ has least order $\omega$ among its components, the invertible matrix $A^{\mathsf t}$ preserves this least order, while $\sigma g$ has least order $d\omega$. So $\omega=0$. The constant term $g_0$ satisfies $A^{\mathsf t}g_0=\lambda_\beta g_0$, so $g-g_0$ is another solution of least order at least $1$, hence zero. Therefore $\partial P/\partial T_i-(g_0)_i$ vanishes at $F$. Its leading monomial is smaller than $T^\beta$ when $|\beta|\ge1$, so it is identically zero. In characteristic $0$ this gives $P=\sum_i(g_0)_iT_i+P_0(z)$ with $g_0\ne0$, since $P$ is not constant in $T$. Then $g_0^{\mathsf t}F=-P_0$ is rational, against the hypothesis.
\end{proof}

\subsection{Mixed dependence and the proof of Theorem~\ref{thm:main}(i)--(iv)}\label{sec:mixed}

\begin{lemma}\label{lem:mixed}
Let $W_1,\dots,W_p$ be products as in Setting~\ref{set:functions} with $\Lambda=0$, and let $F=f+A\sigma F$ satisfy the hypotheses of Lemma~\ref{lem:linearindep}. Then $W_1,\dots,W_p,F_1,\dots,F_l$ are algebraically independent over $\Qbar(z)$.
\end{lemma}

\begin{proof}
The products alone are independent: a minimal dependent subfamily would have one weight $t$ by Lemma~\ref{lem:oneweight} and would give a nonzero vector of $\Lambda_t$ by Lemma~\ref{lem:monomial}. The column $F$ is independent by Lemma~\ref{lem:linearindep}. Suppose the whole family is dependent, and choose a minimal set $I$ of products such that $(W_I,F)$ is dependent. Then $I\ne\emptyset$, $(W_{I\setminus\{i\}},F)$ is independent for every $i\in I$, and $L_0=\Qbar(z,W_I,F)$ has transcendence degree $|I|+l-1$.

\emph{All weights in $I$ equal $1$.} For $j\ge0$ put $L_j=\Qbar(z,\sigma^jW_I,\sigma^jF)$. Since $F=h_j+A^j\sigma^jF$ with $A^j$ invertible, $L_j=\Qbar(z,\sigma^jW_I,F)$. For $i\in I$ let $E_{i,j}$ be the same field without $\sigma^jW_i$. As in Lemma~\ref{lem:oneweight}, Lemma~\ref{lem:residues}(c) gives $[L_j:E_{i,j}]=[L_0:E_{i,0}]<\infty$. The functions $\sigma^jW_\nu$, $\nu\in I\setminus\{i\}$, and $F$ are algebraically independent, and $E_{i,0}$ is generated by their powers $(\sigma^jW_\nu)^{t_\nu^j}$ and $F$. Hence $[E_{i,j}:E_{i,0}]=\prod_{\nu\in I\setminus\{i\}}t_\nu^j$ and, as before,
\[
[L_j:L_0]=\prod_{\nu\in I\setminus\{i\}}t_\nu^j.
\]
Now extend the independent family $W_I$ to a transcendence basis of $L_0$ by members of $F$. This uses $l-1$ coordinates, which we call $F_*$. Put $B_j=\Qbar(z,\sigma^jW_I,F_*)$, keeping $F_*$ unshifted. Then $B_0\subset B_j\subset L_j$, and $[L_0:B_0]$ is finite. The $|I|+l-1$ generators of $B_j$ are independent, since $B_j$ contains $B_0$. So $[B_j:B_0]=\prod_{\nu\in I}t_\nu^j$. Computing $[L_j:B_0]$ through $B_j$ and through $L_0$ gives
\[
[L_0:B_0]=[L_j:B_j]\,t_i^j\ge t_i^j
\]
for every $j$. So $t_i=1$ for every $i\in I$. Keeping $F_*$ unshifted matters: the field generated by a subset of the shifted linear coordinates need not contain the corresponding unshifted ones when $A$ has Jordan blocks.

\emph{Degree one.} The prime ideal of relations of $(W_I,F)$ in $\Qbar(z)[Y_I,T]$ has height one. Let $P=\sum_\alpha Y^\alpha P_\alpha(z,T)$ be an irreducible generator. At least two exponents $\alpha$ have $P_\alpha\ne0$. Otherwise $P$ would be an associate of some $Y_i$, which is impossible as $W_i\ne0$, or a polynomial in $T$ alone, which is impossible as $F$ is independent. After a constant change of coordinates in $F$ we may assume that $A$ is lower triangular. This changes neither the hypotheses nor the minimality of $I$. The polynomial $P(z,(R_iY_i)_i,f+AT)$ vanishes at $(\sigma W_I,\sigma F)$, whose ideal is generated by $P(z^d,Y,T)$ by Lemma~\ref{lem:residues}(b). The substitution is an invertible affine change of variables, so it preserves total degree, and
\[
P\bigl(z,(R_iY_i)_i,f+AT\bigr)=\mu\,P(z^d,Y,T),\qquad\mu\in\Qbar(z)^\times.
\]
The substitution respects the decomposition by exponents in $Y$. For each $\alpha$ with $P_\alpha\ne0$ let $p_\alpha(z)T^{\beta_\alpha}$ be the leading term of $P_\alpha$ in the order of Lemma~\ref{lem:linearindep}, and $\lambda_\alpha=\prod_iA_{ii}^{(\beta_\alpha)_i}$. Comparing the leading terms of the $Y^\alpha$-components gives $R^\alpha\lambda_\alpha p_\alpha=\mu\,\sigma p_\alpha$. For two such exponents $\alpha\ne\alpha'$,
\[
R^{\alpha-\alpha'}\frac{\lambda_\alpha}{\lambda_{\alpha'}}=\frac{\sigma g}g,\qquad g=\frac{p_\alpha}{p_{\alpha'}}.
\]
The left side has order $0$ at $0$, so $\ord_0g=0$. Evaluating at $0$ gives $\lambda_\alpha=\lambda_{\alpha'}$. With $H=g(0)/g$ we get $R^{\alpha-\alpha'}=H/\sigma H$, a nonzero vector of $\Lambda_1$. This contradicts $\Lambda=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(i)--(iv)}]
Part (i) is Corollary~\ref{cor:saturation}.

\emph{Change of coordinates.} For each weight $t$ choose a basis $v^{(1)},\dots,v^{(r_t)}$ of $\Lambda_t$. Since $\Lambda_t$ is saturated, it can be completed by vectors $u^{(1)},\dots,u^{(p_t-r_t)}$ to a basis of $\Z^{I_t}$. The products $W^{u^{(k)}}$ are normalized products of weight $t$ with multipliers $R^{u^{(k)}}$, so they satisfy Setting~\ref{set:functions}. Their lattice is zero: a monomial $\prod_k(W^{u^{(k)}})^{w_k}$ is rational only if $\sum_kw_ku^{(k)}\in\Lambda_t$, which forces $w=0$. On the linear side let $B_E$, $B'$ and $F'=B'F$ be as in Lemma~\ref{lem:linearrows}(c), with the rows $b_1,\dots,b_e$ of $B_E$ forming a basis of $E$. By Lemma~\ref{lem:mixed}, the products $W^{u^{(k)}}$, over all weights, together with $F'$ are algebraically independent over $\Qbar(z)$. By Proposition~\ref{prop:comparison}(a), applied to them at $\alpha$, the numbers $\lc_\alpha W^{u^{(k)}}$ and $\ct_\alpha F'$ are algebraically independent over $\Qbar$. If there are no such functions, there is nothing to prove at this step.

\emph{The ideal.} Let $\Theta$ be the $\Qbar$-algebra isomorphism from $\Qbar[Y'^{\pm1},Y''^{\pm1},T',T'']$ to $\Qbar[Y^{\pm1},T]$ given by $Y'_k\mapsto Y^{v^{(k)}}$, $Y''_k\mapsto Y^{u^{(k)}}$, $T'\mapsto B_ET$ and $T''\mapsto B'T$. It is an isomorphism because the exponent matrix is unimodular and $\binom{B_E}{B'}$ is invertible. The leading coefficient is multiplicative and the constant term is linear, so evaluation at $(w,u)$ composed with $\Theta$ sends
\[
Y'_k\mapsto\lc_\alpha H_{v^{(k)}},\qquad Y''_k\mapsto\lc_\alpha W^{u^{(k)}},\qquad T'_k\mapsto\ct_\alpha G_{b_k},\qquad T''\mapsto\ct_\alpha F'.
\]
The first and third values are algebraic, and the second and fourth are algebraically independent. Modulo the elements $Y'_k-\lc_\alpha H_{v^{(k)}}$ and $T'_k-\ct_\alpha G_{b_k}$ the ring becomes $\Qbar[Y''^{\pm1},T'']$, on which evaluation is injective: a Laurent polynomial vanishing at independent values is zero after multiplication by a monomial. So the kernel is generated by these elements. Applying $\Theta$ shows that the ideal of $(w,u)$ in $\Qbar[Y^{\pm1},T]$ is generated by $Y^{v^{(k)}}-\lc_\alpha H_{v^{(k)}}$ and $b_kT-\ct_\alpha G_{b_k}$. Every $Y^v-\lc_\alpha H_v$, $v\in\Lambda$, and every $bT-\ct_\alpha G_b$, $b\in E$, lies in the ideal, since the identities $W^v=H_v$ and $bF=G_b$ hold as meromorphic functions on $|z|<1$. This proves (ii) in the Laurent ring. A polynomial vanishes at $(w,u)$ if and only if it lies in this ideal, so the ideal in $\Qbar[Y,T]$ is the contraction.

The contraction is in general not generated by the binomials cleared of denominators. For $(U,U^2,U^3)$ with a transcendental product $U$, a basis of $\Lambda$ is $(1,-2,1),(1,1,-1)$. The cleared binomials $Y_1Y_3-Y_2^2$ and $Y_1Y_2-Y_3$ vanish at $(1,0,0)$, where $Y_2-Y_1^2$ does not.

(iii) The same change of coordinates works over $\Qbar(z)$, with the functions $H_v$ and $G_b$ in place of their leading coefficients and constant terms, since $W^{u^{(k)}}$ and $F'$ are algebraically independent over $\Qbar(z)$.

(iv) In the new coordinates there are $p-\rank\Lambda$ free products and $l-\dim E$ free linear functions. Their values are algebraically independent over $\Qbar$ and the functions over $\Qbar(z)$, and the other coordinates are algebraic. The transcendence degree over $\C(z)$ equals that over $\Qbar(z)$ by Lemma~\ref{lem:residues}(d).
\end{proof}

\subsection{Pairwise multiplicatively dependent points}\label{sec:points}

\begin{lemma}\label{lem:rankone}
Let $\alpha_1,\dots,\alpha_n$ be algebraic numbers with $0<|\alpha_\kappa|<1$ that are pairwise multiplicatively dependent. Then there are an algebraic $\gamma$ with $0<|\gamma|<1$, roots of unity $\zeta_\kappa$ and integers $m_\kappa\ge1$ with $\alpha_\kappa=\zeta_\kappa\gamma^{m_\kappa}$.
\end{lemma}

\begin{proof}
Let $\Gamma_0\subset\Qbar^\times$ be the group generated by the $\alpha_\kappa$. It is finitely generated. In $\Gamma_0\otimes\Q$ the images of the $\alpha_\kappa$ are nonzero, since $|\alpha_\kappa|\ne1$, and any two of them are proportional, since the points are pairwise dependent. So $\Gamma_0\otimes\Q$ has dimension $1$, and $\Gamma_0=\mu\times g^\Z$ with $\mu$ a finite group of roots of unity. Write $\alpha_\kappa=\zeta_\kappa g^{e_\kappa}$. Then $|g|\ne1$, and after replacing $g$ by $g^{-1}$ we may assume $|g|<1$. Then $|\alpha_\kappa|=|g|^{e_\kappa}<1$ forces $e_\kappa\ge1$. Put $\gamma=g$ and $m_\kappa=e_\kappa$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(v)}]
\emph{The integers $j_0$ and $\pi$.} Let $\zeta_\kappa$ have order $o_\kappa$, and let $o''_\kappa$ be the largest divisor of $o_\kappa$ composed of primes dividing $d$. The order of $\zeta_\kappa^{d^j}$ is $o_\kappa/\gcd(o_\kappa,d^j)$, which is prime to $d$ as soon as $o''_\kappa\mid d^j$. So the least $j_0$ such that every $\xi_\kappa=\zeta_\kappa^{d^{j_0}}$ has order prime to $d$ exists. Then $M_0$ is prime to $d$, $d$ is invertible modulo $M_0$, and $\pi$ exists. Since $D=d^\pi\equiv1\pmod{M_0}$, we have $\xi^{d^{\pi l+j}}=\xi^{d^j}$ for every $\xi$ with $\xi^{M_0}=1$.

\emph{The base change.} Let $\theta=(\xi,m)\in\Theta$ and $x=\xi z^m$. The iterated equations \eqref{eq:iterate} with $k=\pi$ give
\[
W_i(x)=\prod_{0\le j<\pi}R_i(x^{d^j})^{t_i^j}\,W_i(x^D)^{t_i^\pi},\qquad F(x)=\sum_{0\le j<\pi}A^jf(x^{d^j})+A^\pi F(x^D).
\]
Here $x^{d^j}=\xi^{d^j}z^{md^j}$ and $x^D=\xi z^{mD}$. This is the pair of identities in Theorem~\ref{thm:main}(v). The functions $W_i(\xi z^m)$ are power series in $z$ with constant term $1$, the $F(\xi z^m)$ vanish at $0$, $\Rc_{i,\theta}(0)=1$, $\varphi_\theta(0)=0$, and $1\le t_i^\pi<d^\pi=D$. So the products $W_i(\xi z^m)$ and the column $(F(\xi z^m))_{\theta\in\Theta}$, with matrix $\operatorname{diag}(A^\pi,\dots,A^\pi)$, are the normalized solutions of a system as in Setting~\ref{set:functions} in the base $D$. Distinct pairs $(i,\theta)$ may give equal functions, which only produces lattice vectors. Parts (i)--(iv) in base $D$, at the point $\gamma$, describe the ideal $I'$ of the numbers $\lc_\gamma W_i(\xi z^m)$ and $\ct_\gamma F(\xi z^m)$.

\emph{The first $j_0$ steps.} With $k=j_0$ and $x=\zeta_\kappa z^{m_\kappa}$, \eqref{eq:iterate} gives
\[
W_i(\zeta_\kappa z^{m_\kappa})=B_{i,\kappa}(z)\,W_i(\xi_\kappa z^{m_\kappa d^{j_0}})^{t_i^{j_0}},\qquad F(\zeta_\kappa z^{m_\kappa})=g_\kappa(z)+A^{j_0}F(\xi_\kappa z^{m_\kappa d^{j_0}}),
\]
with $B_{i,\kappa}$ and $g_\kappa$ as in the statement. These are rational functions with algebraic coefficients, and $B_{i,\kappa}\ne0$. Hence $\lc_\gamma W_i(\zeta_\kappa z^{m_\kappa})=\lc_\gamma(B_{i,\kappa})\,\bigl(\lc_\gamma W_i(\xi_\kappa z^{m_\kappa d^{j_0}})\bigr)^{t_i^{j_0}}$ and $\ct_\gamma F(\zeta_\kappa z^{m_\kappa})=\ct_\gamma(g_\kappa)+A^{j_0}\ct_\gamma F(\xi_\kappa z^{m_\kappa d^{j_0}})$.

\emph{Back to the points $\alpha_\kappa$.} Put $\varphi_\kappa(z)=\zeta_\kappa z^{m_\kappa}$. Then $\varphi_\kappa(\gamma)=\alpha_\kappa$ and $\varphi'_\kappa(\gamma)=\zeta_\kappa m_\kappa\gamma^{m_\kappa-1}\ne0$. By \eqref{eq:lcchange},
\[
\lc_{\alpha_\kappa}W_i=(\zeta_\kappa m_\kappa\gamma^{m_\kappa-1})^{-o_{i\kappa}}\,\lc_\gamma(W_i\circ\varphi_\kappa),\qquad o_{i\kappa}=\ord_{\alpha_\kappa}W_i.
\]
For $F$, choose $k$ such that $\sigma^kF$ is regular at $\alpha_\kappa$, and let $h=\sum_{j<k}A^jf(z^{d^j})$ be the rational head. Then $F=h+A^k\sigma^kF$, and $(\sigma^kF)\circ\varphi_\kappa$ is regular at $\gamma$ with the value $(\sigma^kF)(\alpha_\kappa)$. So
\[
\ct_{\alpha_\kappa}F=\ct_\gamma(F\circ\varphi_\kappa)-c_\kappa,\qquad c_\kappa=\ct_\gamma(h\circ\varphi_\kappa)-\ct_{\alpha_\kappa}h.
\]
The vector $c_\kappa$ is algebraic, being built from Laurent coefficients of rational functions with algebraic coefficients at algebraic points, and it does not depend on $k$.

\emph{The ideal.} Combining the last two steps, the $\Qbar$-algebra map $\phi$ of the statement satisfies $Q(\lc_{\alpha_\kappa}W_i,\ct_{\alpha_\kappa}F)=(\phi Q)(\lc_\gamma W_i(\xi z^m),\ct_\gamma F(\xi z^m))$ for every Laurent polynomial $Q$. Hence $Q$ vanishes at the numbers at the points $\alpha_\kappa$ if and only if $\phi Q\in I'$, and the ideal is $\phi^{-1}(I')$. The map $\phi$ need not be injective: $A^{j_0}$ may be singular, and several $\kappa$ may share the same $\theta$. The preimage is the whole ideal in any case. The same argument, without the last conversion, gives the ideal of the functions $W_i(\zeta_\kappa z^{m_\kappa})$, $F(\zeta_\kappa z^{m_\kappa})$ over $\Qbar(z)$ as a preimage under the same map with $B_{i,\kappa}$, $g_\kappa$ in place of their leading coefficients and constant terms.

\emph{Transcendence degrees.} The transcendence degree of the numbers is the dimension of the zero set of their ideal $\phi^{-1}(I')$, which is the closure of the image of the zero set $X'$ of $I'$ under the morphism $\Phi$ dual to $\phi$. By (ii) in base $D$, $X'$ is a coset of the algebraic group $G'=\{Y'^v=1\ (v\in\Lambda'),\ bT'=0\ (b\in E')\}$, where $\Lambda'$ and $E'$ are the lattice and the space of rational rows of the system in base $D$. The coset is not empty, since $v\mapsto\lc_\gamma H_v$ is a character of $\Lambda'$ and $b\mapsto\ct_\gamma G_b$ is linear. The morphism $\Phi$ is a homomorphism $\psi$, $(y',T')\mapsto(y'^{t_i^{j_0}},A^{j_0}T')$ coordinatewise, followed by a translation. So $\Phi(cG')$ is a translate of $\psi(G')$, and its dimension is $\dim\psi(G')$, whatever the coset. The functional coset over $\Qbar(z)$, defined by $H_v$ and $G_b$, has the same group. So the numerical and functional transcendence degrees agree.

The last assertion of (v) follows: the rational identities among the functions $W_i(\xi z^m)$ and $F(\xi z^m)$ are found by the finite tests of Section~\ref{sec:finite} in base $D$.
\end{proof}

\subsection{Finite tests}\label{sec:finite}

The lattice $\Lambda$ and the space $E$ are determined by finite linear algebra. For a rational column $H$ let $M(H)$ be the sum over the points of $\mathbb P^1$ of the largest pole order of the entries of $H$ there, with $0$ where there is no pole.

\pagebreak
\begin{proposition}\label{prop:finite}
\begin{enumerate}
\item[(a)] Assume that $A$ is invertible, and put $M_0=\lfloor M(f)/(d-1)\rfloor$. Choose $n\ge1$ with $d^n>M_0$, and let $\mathcal V$ be the finite-dimensional space of rational functions vanishing at $0$ whose poles lie in $\{\infty\}\cup\{\xi^{d^j}:\xi\text{ a finite nonzero pole of }f,\ 1\le j\le n\}$, with orders at most $M_0$. Let $A^l=\sum_{i<l}a_iA^i$ by the Cayley--Hamilton theorem. Then $E$ is the set of rows $b$ for which there are $G_0,\dots,G_{l-1}\in\mathcal V$ with
\[
G_i=bA^if+\sigma G_{i+1}\quad(0\le i<l),\qquad G_l=\sum_{i<l}a_iG_i,
\]
and then $G_0=G_b$. If $A$ is not invertible, $E$ is the sum of the generalized eigenspace for $0$ and the part found by this test on the invertible summand.
\item[(b)] Let $t$ be a weight, $S$ the set of finite nonzero zeros and poles of the $R_i$, $i\in I_t$, and $n\ge1$ with $d^n>d|S|/(d-1)$. Let $U_0=\{s^{d^j}:s\in S,\ 1\le j\le n\}$. Then $v\in\Lambda_t$ if and only if there are integers $m_\zeta$, $\zeta\in U_0$, such that, with $m_\zeta=0$ for $\zeta\notin U_0$,
\begin{equation}\label{eq:divisor}
m_\zeta-t\,m_{\zeta^d}=\sum_{i\in I_t}v_i\ord_\zeta R_i
\end{equation}
for every $\zeta$ in $U_0\cup S$ and in the first inverse image $\{\zeta:\zeta^d\in U_0\}$. Then $H_v=\prod_{\zeta\in U_0}(1-z/\zeta)^{m_\zeta}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let the rows of $B$ form a basis of $E$ and $H=BF$. By Lemma~\ref{lem:linearrows}(a), $BA=CB$ for a constant matrix $C$, invertible since $A$ is. Then $H=Bf+C\sigma H$. Pulling back by $z\mapsto z^d$ multiplies $M$ by $d$, counting the ramification at $0$ and $\infty$, and an invertible constant matrix preserves the largest pole order at each point. So $dM(H)=M(C\sigma H)\le M(H)+M(f)$, and $M(H)\le M_0$. Let $\zeta\ne0$ be a finite pole of $H$. The number of finite nonzero poles of $H$ is at most $M_0<d^n$, so one of the $d^n$ distinct $d^n$-th roots of $\zeta$, say $\zeta'$, is not a pole of $H$. If no point $\zeta'^{d^r}$, $0\le r<n$, were a pole of $f$, then a pole of $H$ at $\zeta'^{d^{r+1}}$ would give a pole of $C\sigma H$, hence of $H$, at $\zeta'^{d^r}$. Descending from $r+1=n$ would give a pole at $\zeta'$. So $\zeta=\xi^{d^j}$ for a pole $\xi$ of $f$ and some $1\le j\le n$. Since $H(0)=0$, every row of $E$ gives an element of $\mathcal V$. If $b\in E$, all $bA^i\in E$, and $G_i=bA^iF$ solve the system. Conversely, given a solution, the differences $\Delta_i=G_i-bA^iF$ lie in $z\C[[z]]$ and satisfy $\Delta_i=\sigma\Delta_{i+1}$ and $\Delta_l=\sum_ia_i\Delta_i$. So $(\Delta_0,\dots,\Delta_{l-1})$ solves a homogeneous equation $\Delta=N\sigma\Delta$ with a constant matrix, and $\Delta=0$ by the order argument of Lemma~\ref{lem:functions}(a). Hence $bF=G_0$ is rational. The last sentence follows from Lemma~\ref{lem:linearrows}(a).

(b) Let $v\in\Lambda_t$, $H=H_v$, $m_\zeta=\ord_\zeta H$, and let $U$ be the set of finite nonzero zeros and poles of $H$. The identity $R^v=H/(\sigma H)^t$ gives \eqref{eq:divisor} at every $\zeta\in\Qbar^\times$. If $\zeta'^d\in U$ and $\zeta'\notin S\cup U$, then \eqref{eq:divisor} at $\zeta'$ gives $m_{\zeta'^d}=0$, which is absurd. So the $d|U|$ points $\zeta'$ with $\zeta'^d\in U$ lie in $S\cup U$, and $(d-1)|U|\le|S|$. Let $\zeta\in U$. Since $d^n>|S|+|U|$, some $\zeta'$ with $\zeta'^{d^n}=\zeta$ lies outside $S\cup U$. If no $\zeta'^{d^r}$, $0\le r<n$, lay in $S$, then \eqref{eq:divisor} would give $m_{\zeta'^{d^r}}=t\,m_{\zeta'^{d^{r+1}}}\ne0$ by descent from $r+1=n$, and $m_{\zeta'}\ne0$. So $U\subset U_0$, and the $m_\zeta$ solve the stated equations. Conversely, let integers $m_\zeta$ solve them. At every other $\zeta\in\Qbar^\times$ both sides of \eqref{eq:divisor} vanish. So $H=\prod_{\zeta\in U_0}(1-z/\zeta)^{m_\zeta}$ and $R^v$ have the same divisor on $\Qbar^\times$ as $H/(\sigma H)^t$, and both have the value $1$ at $0$. Hence $R^v=H/(\sigma H)^t$.
\end{proof}

The system in (b) is a finite homogeneous linear system with integer coefficients in the unknowns $m_\zeta$ and $v$. Its solutions over $\Qbar$ are $\Qbar$-linear combinations of its integer solutions, since it is defined over $\Q$. This is used in Section~\ref{sec:derivatives}.
\section{Derivatives of all orders}\label{sec:derivatives}

This section proves Theorem~\ref{thm:derivatives}. The logarithmic derivatives of the products and their iterated derivatives $\delta^n$ satisfy linear Mahler equations, so Theorem~\ref{thm:main}(i)--(iv) applies to the products together with them. Two further steps are needed. The first determines which constant rows on these new linear functions are rational. It is a functional statement, and its proof separates the rows by the order of their poles in the coordinate $\log(z/z_0)$. The second passes from the constant terms of the logarithmic derivatives to the Laurent coefficients of the products by a triangular change of variables.

\subsection{The derivative column}\label{sec:derivcolumn}

\begin{lemma}\label{lem:derivcolumn}
We have $\delta\sigma=d\,\sigma\delta$. For $n\ge0$ the function $D_{i,n}=\delta^n(\delta W_i/W_i)$ is the solution in $z\Qbar[[z]]$ of
\[
D_{i,n}=\delta^n\Bigl(\frac{\delta R_i}{R_i}\Bigr)+t_id^{n+1}\,\sigma D_{i,n},
\]
and $\delta^n(\delta R_i/R_i)$ is rational and vanishes at $0$. The weight $t_id^{n+1}$ determines the pair $(t_i,n)$. So the products $W_i$ and the column $(D,F)$, $D=(D_{i,n})_{i\le p,\,n\le N}$, form a system as in Setting~\ref{set:functions} with the constant matrix $A'=\operatorname{diag}(t_id^{n+1})\oplus A$.
\end{lemma}

\begin{proof}
For a series $g$, $\delta(g(z^d))=z\cdot dz^{d-1}g'(z^d)=d\,(\delta g)(z^d)$. Taking the logarithmic derivative of $W_i=R_i(\sigma W_i)^{t_i}$ gives $\delta W_i/W_i=\delta R_i/R_i+t_id\,\sigma(\delta W_i/W_i)$, and applying $\delta^n$ with $\delta^n\sigma=d^n\sigma\delta^n$ gives the equation. Since $R_i(0)=1$, $\delta R_i/R_i=zR_i'/R_i$ is rational and vanishes at $0$, and $\delta$ preserves both properties. The same holds for $\delta W_i/W_i$, since $W_i$ is a unit at $0$. If $td^{n+1}=t'd^{n'+1}$ with $n<n'$, then $t=t'd^{n'-n}\ge d$, which is impossible.
\end{proof}

The weights $t_id^{n+1}$ are at least $d$, so they are distinct from the weights $t_i$ of the products. Theorem~\ref{thm:main} allows arbitrary weights in the linear column, so this causes no difficulty.

\subsection{Rational rows of the derivative column}\label{sec:rationalrows}

Let $E(D)$ be the space of constant rows $b=(b_{i,n})$ with $b\cdot D\in\Qbar(z)$, and write $\Qbar\Lambda_t$ for the $\Qbar$-span of $\Lambda_t$ in $\Qbar^{I_t}$.

\begin{proposition}\label{prop:rationalrows}
A constant row $b$ lies in $E(D)$ if and only if, for every $n\le N$ and every weight $t$, the subrow $(b_{i,n})_{i\in I_t}$ lies in $\Qbar\Lambda_t$. For $v\in\Lambda_t$ we have $v\cdot D_{\cdot,n}=\delta^n(\delta H_v/H_v)$. So
\[
E(D)=\bigoplus_{n\le N}\bigoplus_t\Qbar\Lambda_t,
\]
the copy at level $n$ acting on $(D_{i,n})_{i\in I_t}$.
\end{proposition}

\begin{proof}
\emph{Sufficiency.} For $v\in\Lambda_t$, $W^v=H_v$ by Corollary~\ref{cor:saturation}, so $\sum_{i\in I_t}v_i\,\delta W_i/W_i=\delta H_v/H_v$. Apply $\delta^n$ and take $\Qbar$-linear combinations.

\emph{Necessity.} By Lemma~\ref{lem:linearrows}(a), applied to the diagonal matrix $\operatorname{diag}(t_id^{n+1})$, $E(D)$ is the direct sum of its intersections with the eigenspaces. So we may assume that $b$ is supported on the coordinates of one eigenvalue $c$. By Lemma~\ref{lem:derivcolumn} these are the $(i,n)$ with $t_i=t$ for one pair $(t,n)$, $c=td^{n+1}$. The argument below does not use that only one $n$ occurs. Let $G=b\cdot D\in\Qbar(z)$. Then $G(0)=0$ and
\begin{equation}\label{eq:Grow}
G=\sum_{(i,n):\,t_id^{n+1}=c}b_{i,n}\,\delta^n\Bigl(\frac{\delta R_i}{R_i}\Bigr)+c\,\sigma G.
\end{equation}

Let $z_0\in\Qbar^\times$ and let $u_{z_0}=\log(z/z_0)$, the branch vanishing at $z_0$. It is a local coordinate at $z_0$, and $\delta=d/du_{z_0}$. For $g$ meromorphic at $z_0^d$ we have $(\sigma g)(z)=g(z^d)$ and $u_{z_0^d}(z^d)=d\,u_{z_0}(z)$ near $z_0$. For $g$ meromorphic at $z_0$ let $q_{z_0,k}(g)$, $k\ge1$, be the coefficient of $u_{z_0}^{-k}$ in its Laurent expansion in $u_{z_0}$. Then
\[
q_{z_0,k}(\sigma g)=d^{-k}q_{z_0^d,k}(g).
\]
If $R\in\Qbar(z)^\times$ has order $\mu$ at $z_0$, then $R=u_{z_0}^\mu$ times a unit, so $\delta R/R=\mu/u_{z_0}+(\text{holomorphic})$ and
\[
\delta^n\Bigl(\frac{\delta R}{R}\Bigr)=(-1)^nn!\,\mu\,u_{z_0}^{-(n+1)}+(\text{holomorphic}).
\]
The principal part is one term, of order exactly $n+1$. Taking the coefficient of $u_{z_0}^{-k}$ in \eqref{eq:Grow} gives, for all $z_0\in\Qbar^\times$ and $k\ge1$,
\[
q_{z_0,k}(G)-c\,d^{-k}q_{z_0^d,k}(G)=(-1)^{k-1}(k-1)!\sum_{i:\,t_id^k=c}b_{i,k-1}\ord_{z_0}R_i.
\]
So the pole order $k$ isolates the level $n=k-1$. Fix $n$ with $c=td^{n+1}$, put $k=n+1$ and $x_{z_0}=(-1)^nq_{z_0,n+1}(G)/n!$. Then
\begin{equation}\label{eq:residue-divisor}
x_{z_0}-t\,x_{z_0^d}=\sum_{i\in I_t}b_{i,n}\ord_{z_0}R_i\qquad(z_0\in\Qbar^\times).
\end{equation}
The function $z_0\mapsto x_{z_0}$ has finite support $X_0$, contained in the poles of $G$. Consider the finite homogeneous linear system with integer coefficients, in unknowns $(\tilde x_{z_0})_{z_0\in X_0}$ and $(\tilde v_i)_{i\in I_t}$, consisting of the equations $\tilde x_{z_0}-t\tilde x_{z_0^d}=\sum_i\tilde v_i\ord_{z_0}R_i$, with $\tilde x=0$ outside $X_0$, for all $z_0$ in $X_0$, in its full first inverse image $\{z_0:z_0^d\in X_0\}$ and in the set $S$ of zeros and poles of the $R_i$, $i\in I_t$. At every other $z_0\in\Qbar^\times$ the equation reads $0=0$. The pair $(x,(b_{i,n})_i)$ is a solution over $\Qbar$. The system is defined over $\Q$, so its solutions over $\Qbar$ are $\Qbar$-linear combinations of integer solutions. For an integer solution $(\tilde x,\tilde v)$ put $H(z)=\prod_{z_0\in X_0}(1-z/z_0)^{\tilde x_{z_0}}$. Then $R^{\tilde v}$ and $H/(\sigma H)^t$ have the same divisor on $\Qbar^\times$ and the value $1$ at $0$, so they are equal and $\tilde v\in\Lambda_t$. Hence $(b_{i,n})_{i\in I_t}\in\Qbar\Lambda_t$.
\end{proof}

For the levels $k$ that do not occur on the right side, the same computation gives $q_{z_0,k}=c\,d^{-k}q_{z_0^d,k}$. A nonzero value at $z_0^d$ would then give nonzero values at all $d^j$-th roots of it, against the finiteness of the poles of $G$. So those coefficients vanish, and $G$ has poles of order exactly $n+1$ in $u_{z_0}$, as $\delta^n(\delta H_v/H_v)$ does. This is not needed for the proof.

\subsection{Laurent coefficients and the proof of Theorem~\ref{thm:derivatives}}\label{sec:changevar}

Let $\alpha\in\Qbar^\times$, $\varepsilon=z-\alpha$, and let $\stirling nj$ denote the Stirling numbers of the second kind, so that $\delta^n=\sum_{j=0}^n\stirling njz^j\frac{d^j}{dz^j}$. The braces notation avoids a clash with the variables $S_{i,n}$ below.

\begin{lemma}\label{lem:changevar}
Let $W$ be meromorphic at $\alpha$ with order $m$ and Laurent expansion $W=\varepsilon^m\sum_{k\ge0}w_k\varepsilon^k$, $w_0\ne0$, and put $s_n=\ct_\alpha\delta^n(\delta W/W)$. There are polynomials $\Psi_n\in\Q(\alpha)[X_1,\dots,X_{n+1}]$, depending only on $\alpha$ and $m$, with
\[
s_n=\Psi_n(w_1/w_0,\dots,w_{n+1}/w_0),\qquad\Psi_n=(n+1)!\,\alpha^{n+1}X_{n+1}+(\text{a polynomial in }X_1,\dots,X_n).
\]
Consequently, for each $i$ the $\Qbar$-algebra map
\begin{gather*}
\Psi_i\colon\Qbar[Y_i^{\pm1},S_{i,0},\dots,S_{i,N}]\to\Qbar[Y_{i,0}^{\pm1},Y_{i,1},\dots,Y_{i,N+1}],\\
Y_i\mapsto Y_{i,0},\qquad S_{i,n}\mapsto\Psi_n(Y_{i,1}/Y_{i,0},\dots,Y_{i,n+1}/Y_{i,0}),
\end{gather*}
built with $m=m_i$, is an isomorphism. Evaluation at the Laurent coefficients $(w_{i,k})_{k\le N+1}$ composed with $\Psi_i$ is evaluation at $(w_{i,0},s_{i,0},\dots,s_{i,N})$. This holds at zeros and poles of $W_i$ and at singular factors $R_i(z^{d^j})$, and uses only $\alpha\ne0$.
\end{lemma}

\begin{proof}
Write $W=\varepsilon^mw_0U$ with $U=1+\sum_{k\ge1}\gamma_k\varepsilon^k$, $\gamma_k=w_k/w_0$. With $'=d/dz=d/d\varepsilon$ we have $W'/W=m/\varepsilon+U'/U$. Write $U'/U=\sum_{j\ge0}u_j\varepsilon^j$. From $U'=U\cdot(U'/U)$, $(j+1)\gamma_{j+1}=\sum_{a=0}^j\gamma_au_{j-a}$ with $\gamma_0=1$, so by induction $u_j=(j+1)\gamma_{j+1}+Q_j(\gamma_1,\dots,\gamma_j)$ with $Q_j\in\Z[\gamma_1,\dots,\gamma_j]$. Since $z=\alpha+\varepsilon$,
\[
\frac{\delta W}W=\frac{\alpha m}\varepsilon+\sum_{j\ge0}\ell_j\varepsilon^j,\qquad\ell_j=m\,\mathbf 1_{j=0}+\alpha u_j+u_{j-1},\quad u_{-1}=0.
\]
Apply $\delta^n=\sum_j\stirling njz^j\frac{d^j}{dz^j}$. The polar part contributes
\[
z^j\frac{d^j}{dz^j}\bigl(\alpha m\varepsilon^{-1}\bigr)=(\alpha+\varepsilon)^j\alpha m(-1)^jj!\,\varepsilon^{-j-1},
\]
whose exponents lie between $-j-1$ and $-1$. So it contributes no constant term. The holomorphic part contributes the constant term $\alpha^jj!\,\ell_j$. Hence
\[
s_n=\sum_{j=0}^n\stirling njj!\,\alpha^j\ell_j.
\]
The term $j=n$ is $n!\,\alpha^n(\alpha u_n+u_{n-1})=(n+1)!\,\alpha^{n+1}\gamma_{n+1}+(\text{terms in }\gamma_1,\dots,\gamma_n)$, and the terms $j<n$ involve only $\gamma_1,\dots,\gamma_n$. This gives $\Psi_n$. Since $\alpha\ne0$, the map $(\gamma_1,\dots,\gamma_{N+1})\mapsto(s_0,\dots,s_N)$ is a triangular polynomial automorphism of affine space over $\Qbar$, with nonzero diagonal coefficients $(n+1)!\,\alpha^{n+1}$. Its inverse is triangular too, so $\Psi_i$ is an isomorphism, with inverse $Y_{i,0}\mapsto Y_i$ and $Y_{i,k}\mapsto Y_i\cdot(\text{a polynomial in }S_{i,0},\dots,S_{i,k-1})$. The compatibility with evaluation holds by construction.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:derivatives}}]
By Lemma~\ref{lem:derivcolumn}, the products $W_i$ and the column $(D,F)$ satisfy Setting~\ref{set:functions} with the constant matrix $A'$. The lattice is the same $\Lambda$, and the space of rational rows is $E(D,F)$. Their leading coefficients and constant terms at $\alpha$ are $w_{i,0}$, $s_{i,n}=\ct_\alpha D_{i,n}$ and $u$. Theorem~\ref{thm:main}(ii) gives the first assertion of (i). Let $\Psi=\bigotimes_i\Psi_i\otimes\mathrm{id}_T$. By Lemma~\ref{lem:changevar}, $\Psi$ is an isomorphism, and evaluation at $(w_{i,k},u)$ composed with $\Psi$ is evaluation at $(w_{\cdot,0},s,u)$. So the ideal of the Laurent coefficients is the image under $\Psi$ of the ideal of $(w_{\cdot,0},s,u)$.

\emph{The space $E(D,F)$.} It contains $E(D)\oplus E$, and $E(D)=(\Qbar\otimes\Lambda)^{N+1}$ by Proposition~\ref{prop:rationalrows}. By Lemma~\ref{lem:linearrows}(a), $E(D,F)A'\subseteq E(D,F)$, so $E(D,F)$ is the direct sum of its intersections with the generalized eigenspaces of $A'$ on rows. The eigenvalues of $A'$ on the $D$-rows are the $t_id^{n+1}$, and on the $F$-rows those of $A$. If no eigenvalue of $A$ equals some $t_id^{n+1}$ with $n\le N$, every generalized eigenspace lies in the $D$-rows or in the $F$-rows, and $E(D,F)=E(D)\oplus E$. In general Proposition~\ref{prop:finite}(a), applied to $(D,F)$, computes $E(D,F)$. Mixing does occur. For example, if $H\in\Qbar(z)$ with $H(0)=0$ and $F=f+t_1d\,\sigma F$ with $f=\delta R_1/R_1+H-t_1d\,\sigma H$, then $F=D_{1,0}+H$, and the row with $-1$ at $D_{1,0}$ and $1$ at $F$ lies in $E(D,F)$. If $W_1$ is transcendental, $D_{1,0}$ is not rational by Proposition~\ref{prop:rationalrows} and Corollary~\ref{cor:saturation}, and this row does not lie in $E(D)\oplus E$.

(ii) Let $F$ be absent. By (i) and Proposition~\ref{prop:rationalrows}, the ideal of $(w_{\cdot,0},s)$ is generated, for $v$ in an integer basis of $\Lambda$ and $n\le N$, by $Y^v-\lc_\alpha H_v$ and $v\cdot S_{\cdot,n}-\ct_\alpha\delta^n(\delta H_v/H_v)$. A basis suffices because $H_{v+v'}=H_vH_{v'}$. Fix such a $v$, put $m_v=v\cdot m=\ord_\alpha H_v$, and let $\Psi_v$ be the isomorphism of Lemma~\ref{lem:changevar} for the order $m_v$, in variables $X_0^{\pm1},X_1,\dots,X_{N+1}$. Let
\[
\mathcal P_v=\prod_i\Bigl(\sum_{k\le N+1}Y_{i,k}\varepsilon^k\Bigr)^{v_i}=\sum_{k\ge0}\mathcal P_{v,k}\varepsilon^k\in\Qbar[Y_{i,0}^{\pm1},Y_{i,k}][[\varepsilon]],
\]
so that $\mathcal P_{v,0}=\prod_iY_{i,0}^{v_i}$. The logarithmic derivative of a product of formal Laurent series in $\varepsilon$ is the sum of the logarithmic derivatives, and the formulas of Lemma~\ref{lem:changevar} are affine in the pair (order, $U'/U$), with linear part independent of the order. Hence, applying them to the jet $\varepsilon^{m_v}\mathcal P_v$,
\[
\Psi\bigl(v\cdot S_{\cdot,n}\bigr)=\Psi_v(S_n)\big|_{X_k=\mathcal P_{v,k}},\qquad\Psi(Y^v)=\mathcal P_{v,0}.
\]
Applied to the true jet of $H_v$ at $\alpha$, with Laurent coefficients $h_{v,0},\dots,h_{v,N+1}$, the same formulas give $\lc_\alpha H_v$ and $\ct_\alpha\delta^n(\delta H_v/H_v)$. Since $\Psi_v$ is an isomorphism, it carries the ideal of the point $(\lc_\alpha H_v,\ct_\alpha\delta^n(\delta H_v/H_v))_{n\le N}$ onto the ideal of the point $(h_{v,k})_{k\le N+1}$. Substituting $X_k=\mathcal P_{v,k}$, the elements $\Psi(Y^v-\lc_\alpha H_v)$ and $\Psi(v\cdot S_{\cdot,n}-\ct_\alpha\delta^n(\delta H_v/H_v))$, $n\le N$, generate the same ideal as the elements $\mathcal P_{v,k}-h_{v,k}$, $0\le k\le N+1$. These are the coefficients of $\varepsilon^0,\dots,\varepsilon^{N+1}$ in $\mathcal P_v-\varepsilon^{-m_v}H_v(\alpha+\varepsilon)$. Under the spectral condition, $E(D,F)=E(D)\oplus E$, and the ideal with $F$ is obtained by adding the generators $c\cdot T-\ct_\alpha G_c$ for $c$ in a basis of $E$. Otherwise the mixed rows of $E(D,F)$ give further generators $\Psi(b\cdot S+c\cdot T-\ct_\alpha G_{b,c})$, which are among the generators of (i).

(iii) Theorem~\ref{thm:main}(iv) for $p$ products and $(N+1)p+l$ linear functions gives $(N+2)p+l-\rank\Lambda-\dim E(D,F)$ for the numbers $w_{\cdot,0},s,u$, and $\Psi$ preserves the generated field. With $F$ absent, $\dim E(D)=(N+1)\rank\Lambda$. The functional statement is Theorem~\ref{thm:main}(iv) over $\C(z)$.

(iv) If $W_1,\dots,W_p$ are algebraically independent over $\C(z)$, then $\Lambda=0$ by Theorem~\ref{thm:main}(iv), so $E(D)=0$ and the ideal in (ii) is zero for every $N$. Every finite set of Laurent coefficients is contained in the set for some $N$. At a point where all $W_i$ are regular and nonzero, $w_{i,k}=W_i^{(k)}(\alpha)/k!$.
\end{proof}

\begin{remark}\label{rem:literal}
At a zero or a pole of $W_i$ one may also ask for the leading coefficients $\lc_\alpha W_i^{(n)}$ of the derivatives themselves. Assume that $W_i^{(n)}$ is not identically zero. This can fail: for the rational product $H=1-2z$, at $\alpha=1/2$ and $n=2$, the second derivative vanishes identically. Since $W_i^{(n)}=\sum_k(m_i+k)^{\underline n}w_{i,k}\varepsilon^{m_i+k-n}$ with the falling factorial $x^{\underline n}=x(x-1)\cdots(x-n+1)$, we get $\lc_\alpha W_i^{(n)}=(m_i+k_0)^{\underline n}w_{i,k_0}$, where $k_0$ is the least $k$ with $(m_i+k)^{\underline n}w_{i,k}\ne0$. If $m_i<0$ or $m_i\ge n$, then $k_0=0$. If $0\le m_i<n$, then $k_0$ is the least $k\ge n-m_i$ with $w_{i,k}\ne0$. Whether $w_{i,k}=0$ is decided by the ideal of Theorem~\ref{thm:derivatives} once $N+1\ge k_0$, since $w_{i,k}=0$ exactly when $Y_{i,k}$ lies in it. So every literal leading coefficient is an explicit nonzero rational multiple of one Laurent coefficient, and its relations follow from Theorem~\ref{thm:derivatives} by substitution. For $m_i<0$ all of them are rational multiples of $w_{i,0}$. For the same reason the independence of ordinary derivatives in Theorem~\ref{thm:derivatives}(iv) is stated at regular units only. Multiplying a nonrational product by $(1-2z)^2$ gives another nonrational weighted product whose first derivative vanishes at $1/2$.
\end{remark}
\section{Powers of one point and cyclotomic products}\label{sec:applications}

This section proves Corollaries~\ref{cor:powers} and~\ref{cor:cyclo}. In both, the rational identities of Definition~\ref{def:lattice} are excluded by following zeros and poles along chains of $d$-th roots, as in Proposition~\ref{prop:finite}. The section ends with remarks on the two signs, on linear functions as parameter derivatives, and on the choice of leading coefficients and constant terms.

\subsection{Chains of roots and the proofs of the corollaries}\label{sec:chains}

\begin{lemma}\label{lem:chains}
\begin{enumerate}
\item[(a)] Let $\zeta\in\Qbar^\times$. There are pairwise distinct $\zeta_0=\zeta,\zeta_1,\zeta_2,\dots$ with $\zeta_{j+1}^d=\zeta_j$ such that every $\zeta_j$ has infinite order if $\zeta$ has, and $\zeta_j$ has order $d^jM$ if $\zeta$ has finite order $M$.
\item[(b)] Let $R\in\Qbar(z)$ with $R(0)=1$, whose finite nonzero zeros and poles are roots of unity of orders not divisible by $d$, and let $s\ge1$. If $R=H/(\sigma H)^s$ with $H\in\Qbar(z)$ and $H(0)=1$, then $H=R=1$.
\item[(c)] Let $f_0\in\Qbar(z)$, whose finite nonzero poles are roots of unity of orders not divisible by $d$, and $c\in\Qbar^\times$. If $f_0=G-c\,\sigma G$ with $G\in\Qbar(z)$ and $G(0)=0$, then $G$ is a polynomial.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\zeta$ has infinite order, every $d$-th root of an element of infinite order has infinite order. Choose any chain. A repetition $\zeta_j=\zeta_{j'}$ with $j<j'$ would give $\zeta_{j'}^{d^{j'-j}-1}=1$. Let $\zeta=e^{2\pi ia/M}$ with $\gcd(a,M)=1$. By the Chinese remainder theorem there is $b\equiv a\pmod M$ with $b\equiv1\pmod p$ for every prime $p$ dividing $d$ but not $M$. Then $\gcd(b,dM)=1$, so $\zeta_1=e^{2\pi ib/(dM)}$ has order $dM$ and $\zeta_1^d=\zeta$. Iterating gives orders $d^jM$, which are distinct.

(b) Suppose $H$ has a zero or pole at $\zeta\in\Qbar^\times$, and take the chain of (a). For $j\ge1$ the point $\zeta_j$ is not a zero or pole of $R$: it is not a root of unity, or its order is divisible by $d$. Since $z\mapsto z^d$ is unramified at $\zeta_j$, $\ord_{\zeta_j}R=\ord_{\zeta_j}H-s\ord_{\zeta_{j-1}}H$, so $\ord_{\zeta_j}H=s^j\ord_\zeta H\ne0$ for all $j$. This gives infinitely many zeros or poles. So $H$ has none in $\C^\times$, and none at $0$. Hence $H=1$ and $R=1$.

(c) Suppose $G$ has a pole at $\zeta\in\Qbar^\times$, and take the chain of (a). For $j\ge1$, $f_0$ is regular at $\zeta_j$, and $\sigma G$ has a pole at $\zeta_j$ if and only if $G$ has a pole at $\zeta_{j-1}$. From $G=f_0+c\,\sigma G$ we get poles at all $\zeta_j$, which is impossible. So $G$ has no pole in $\C^\times$, nor at $0$, and it is a polynomial.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:powers}}]
Fix the sign $\eta$. Recall $f_\eta(z)=-\eta z/(1-\eta z)$ and $\delta(1-\eta z)/(1-\eta z)=f_\eta$, so $L_{s,\eta}=\delta U_{s,\eta}/U_{s,\eta}$ satisfies $L_{s,\eta}=f_\eta+ds\,\sigma L_{s,\eta}$ by Lemma~\ref{lem:derivcolumn}.

(i) It suffices to treat a finite set of pairs $(s,m)$ with $d\nmid m$. As functions of $z$,
\begin{gather*}
U_{s,\eta}(z^m)=(1-\eta z^m)\,\sigma\bigl(U_{s,\eta}(z^m)\bigr)^s,\\
P_{s,\eta}(z^m)=f_\eta(z^m)+s\,\sigma P_{s,\eta}(z^m),\qquad L_{s,\eta}(z^m)=f_\eta(z^m)+ds\,\sigma L_{s,\eta}(z^m).
\end{gather*}
So the products $U_{s,\eta}(z^m)$, of weight $s$ and multiplier $1-\eta z^m$, and the column of the $P_{s,\eta}(z^m)$ and $L_{s,\eta}(z^m)$, with the diagonal matrix of entries $s$ and $ds$, form a system as in Setting~\ref{set:functions}. At $\alpha$ all these functions are regular and the products are nonzero, so the numbers of (i) are their values. By Theorem~\ref{thm:main}(iv) it suffices to show $\Lambda=0$ and $E=0$.

The finite nonzero zeros of $1-\eta z^m$, which are the poles of $f_\eta(z^m)$, are roots of unity of orders dividing $m$ if $\eta=1$ and dividing $2m$ if $\eta=-1$. None of these orders is divisible by $d$, since $d\nmid m$ and $d$ is odd when $\eta=-1$. For each $m$ let $\omega_m$ be a primitive $m$-th root of unity if $\eta=1$, and a primitive $2m$-th root of unity if $\eta=-1$. Then $\omega_m$ is a simple zero of $1-\eta z^m$ and is not a zero of $1-\eta z^{m'}$ for $m'<m$. Indeed $\omega_m^{m'}=\eta$ would give $m\mid m'$.

Let $v\in\Lambda_s$, so that $R=\prod_m(1-\eta z^m)^{v_m}=H/(\sigma H)^s$ with $H$ rational and $H(0)=1$. By Lemma~\ref{lem:chains}(b), $R=1$. If $v\ne0$, let $m$ be largest with $v_m\ne0$. Then $\ord_{\omega_m}R=v_m\ne0$, a contradiction. So $\Lambda=0$. The eigenvalues $s$ and $ds'$ of the matrix are pairwise distinct for distinct pairs, since $s<d\le ds'$. By Lemma~\ref{lem:linearrows}(a),(b) a rational row may be taken supported on one eigenvalue $c$, on the coordinates with forcings $f_\eta(z^m)$, $m$ in our set, and then $\sum_mb_mf_\eta(z^m)=G-c\,\sigma G$ with $G$ rational and $G(0)=0$. By Lemma~\ref{lem:chains}(c), $G$ is a polynomial, so $\sum_mb_mf_\eta(z^m)$ is a polynomial. If $b\ne0$, the largest $m$ with $b_m\ne0$ gives a pole at $\omega_m$. So $E=0$.

(ii) The three identities hold at $\alpha^m$ for every $m\ge1$. Conversely, let $Q$ be a polynomial vanishing at the values. It involves finitely many variables. Write each index as $m=d^jm_0$ with $d\nmid m_0$, and group the variables by their type $Y$, $T$ or $S$, by $s$ and by $m_0$. In each group let $J$ be the largest level $j$ that occurs. Modulo the generators, each variable of the group is congruent to a polynomial in the terminal variable of level $J$ with algebraic coefficients:
\[
Y_{s,d^jm_0}\equiv\prod_{j\le i<J}(1-\eta\alpha^{d^im_0})^{s^{i-j}}\,Y_{s,d^Jm_0}^{s^{J-j}},
\]
and $T_{s,d^jm_0}$, $S_{s,d^jm_0}$ are congruent to an algebraic constant plus $s^{J-j}T_{s,d^Jm_0}$, respectively $(ds)^{J-j}S_{s,d^Jm_0}$. This uses only the recurrences, inserting intermediate levels where needed, and no division. So $Q$ is congruent to a polynomial $\widetilde Q$ in the terminal variables, one for each group, and $\widetilde Q$ vanishes at their values. These values generate a field that contains the values at the levels $j=0$ of the same groups, by forward substitution. By (i) those are algebraically independent, and there are as many of them as terminal values. So the terminal values are algebraically independent, $\widetilde Q=0$, and $Q$ lies in the ideal generated by the recurrences.

(iii) For $d=7$, $\eta=1$, $\alpha=1/2$ and $m=1$, part (i) gives the six numbers $U_s(1/2)$. The argument of (ii), restricted to the variables of type $Y$, gives the ideal of the numbers $U_s(2^{-m})$. For $\eta=-1$ and $s=4$ we have $U_{4,-1}=W$, $P_{4,-1}=P$ since $f_{-1}(z)=z/(1+z)$, and $L_{4,-1}(\alpha)=\alpha W'(\alpha)/W(\alpha)$. Part (i) gives the last assertion.

(iv) Take a finite set of pairs $(s,m)$ with $d\nmid m$, and apply Theorem~\ref{thm:derivatives} to the products $U_{s,\eta}(z^m)$ with the column of the $P_{s,\eta}(z^m)$. By the proof of (i), $\Lambda=0$ and this column has no rational row. The eigenvalues $s$ of the column differ from all $s'd^{n+1}\ge d$, so the spectral condition of Theorem~\ref{thm:derivatives}(i) holds and $E(D,F)=E(D)\oplus E=0$. So all derivatives in $z$ of the functions $U_{s,\eta}(z^m)$ at $\alpha$, together with the $P_{s,\eta}(\alpha^m)$, are algebraically independent. By the chain rule the $k$-th derivative of $U_{s,\eta}(z^m)$ at $\alpha$ is $(m\alpha^{m-1})^kU_{s,\eta}^{(k)}(\alpha^m)$ plus a combination of the $U_{s,\eta}^{(j)}(\alpha^m)$, $j<k$, with coefficients in $\Q(\alpha)$. This triangular change has nonzero diagonal since $\alpha\ne0$, so the two families generate the same field and have the same number of elements in each degree.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:cyclo}}]
It suffices to treat a finite collection. For a triple $(s,m,\ell)$ the function $V(z)=\prod_{j\ge0}\Phi_\ell(z^{md^j})^{s^j}$ satisfies $V=\Phi_\ell(z^m)\,(\sigma V)^s$ with $\Phi_\ell(0)=1$. It is a product of weight $s$ with multiplier $\Phi_\ell(z^m)$, regular and nonzero at $\alpha$, since the zeros of $\Phi_\ell$ lie on the unit circle. By Theorem~\ref{thm:main}(iv) it suffices to show that each lattice $\Lambda_s$ is zero. The zeros of $\Phi_\ell(z^m)$ are roots of unity of orders dividing $m\ell$, hence not divisible by $d$. A primitive $(m\ell)$-th root of unity $\omega$ is a simple zero of $\Phi_\ell(z^m)$: $\omega^m$ is a primitive $\ell$-th root of unity, and the derivative $mz^{m-1}\Phi_\ell'(z^m)$ does not vanish at $\omega$. It is not a zero of $\Phi_{\ell'}(z^{m'})$ when $m'\ell'<m\ell$. Let $v\in\Lambda_s$. By Lemma~\ref{lem:chains}(b) the multiplier $\prod\Phi_\ell(z^m)^{v_{m,\ell}}$ equals $1$. If $v\ne0$, the triple with $v_{m,\ell}\ne0$ and largest product $m\ell$, which is unique in its block by hypothesis, gives a zero or pole at $\omega$. So $\Lambda_s=0$.
\end{proof}

Both restrictions in Corollary~\ref{cor:cyclo} are needed. Write $V_{m,\ell}$ for the function above with a fixed $s$. A repeated product is excluded by $\Phi_1(z)\Phi_2(z)=\Phi_1(z^2)$, which gives $V_{1,1}V_{1,2}=V_{2,1}$ for $d>2$. A product divisible by $d$ is excluded by $\prod_{\ell\mid d}\Phi_\ell(z)=1-z^d$, which gives $\prod_{\ell\mid d}V_{1,\ell}=V_{d,1}$ and hence $V_{1,1}=(1-z)\bigl(\prod_{\ell\mid d}V_{1,\ell}\bigr)^s$.

\subsection{Remarks}\label{sec:app-remarks}

\begin{remark}\label{rem:bothsigns}
For every $d\ge2$ both signs can be treated together at all powers, by substitution. From $1+z=(1-z^2)/(1-z)$,
\[
U_{s,-1}(z)=\frac{U_{s,1}(z^2)}{U_{s,1}(z)}.
\]
A direct computation gives $2f_1(z^2)-f_1(z)=z/(1+z)=f_{-1}(z)$. If $C$ is $P_{s,1}$ or $L_{s,1}$, of weight $c$, then $2C(z^2)-C(z)$ satisfies the equation of the same weight with forcing $f_{-1}$, so by uniqueness
\[
P_{s,-1}(z)=2P_{s,1}(z^2)-P_{s,1}(z),\qquad L_{s,-1}(z)=2L_{s,1}(z^2)-L_{s,1}(z).
\]
At $z=\alpha^m$ these express the values for $\eta=-1$ through the values for $\eta=1$ at $\alpha^m$ and $\alpha^{2m}$. Eliminating the variables of the second sign by these substitutions shows that the ideal of all values for both signs and all $m\ge1$, in the Laurent ring in the product variables, is generated by the generators of Corollary~\ref{cor:powers}(ii) for $\eta=1$, localized at the product variables, and the substitutions $Y^-_{s,m}Y_{s,m}-Y_{s,2m}$, $T^-_{s,m}-2T_{s,2m}+T_{s,m}$, $S^-_{s,m}-2S_{s,2m}+S_{s,m}$. The ideal in the polynomial ring is its contraction. Part (i) of Corollary~\ref{cor:powers} fails if both signs are allowed: $U_{s,1}(z)U_{s,-1}(z)=U_{s,1}(z^2)$ gives a relation at $\alpha^m$ and $\alpha^{2m}$ for odd $d$, and $U_{1,-1}(z)=\prod_j(1+z^{2^j})=1/(1-z)$ at $d=2$.
\end{remark}

\begin{remark}\label{rem:parameter}
The linear functions of Setting~\ref{set:functions} with weights below $d$ arise as derivatives of products with respect to a parameter. Let $R_i(z,\epsilon)$ be rational, regular near $(0,0)$, with algebraic coefficients, $R_i(0,\epsilon)=1$ and $R_i(z,0)=R_i(z)$. The product $W_i(z,\epsilon)=\prod_jR_i(z^{d^j},\epsilon)^{t_i^j}$ converges coefficientwise in $\Qbar[[\epsilon]][[z]]$ and satisfies $W_i(z,\epsilon)=R_i(z,\epsilon)W_i(z^d,\epsilon)^{t_i}$. Differentiating the logarithm at $\epsilon=0$ gives
\[
P_i=\frac{\partial_\epsilon W_i(z,0)}{W_i(z)}=\frac{\partial_\epsilon R_i(z,0)}{R_i(z)}+t_i\,\sigma P_i,\qquad P_i(0)=0.
\]
Every rational forcing $f_i$ with $f_i(0)=0$ arises in this way, from $R_i(z,\epsilon)=R_i(z)(1+\epsilon f_i(z))$. A nonzero forcing need not give an independent function: for $R_i(z,\epsilon)=R_i(z)(1+\epsilon H)/(1+\epsilon\,\sigma H)^{t_i}$ with $H$ rational and $H(0)=0$, the forcing is $H-t_i\sigma H$, and $P_i=H$ is rational. Equation \eqref{eq:defE} detects this.
\end{remark}

\begin{remark}\label{rem:whylc}
Theorem~\ref{thm:main} uses leading coefficients for the products and constant terms for the linear functions, and both choices are forced. Let $W_1$ be a product that is regular and nonzero at $\alpha$, and let $W_2=(1-z/\alpha)W_1$. Then $W_2$ is a product of the same weight with multiplier $R_1H/(\sigma H)^t$, $H=1-z/\alpha$. The value $W_2(\alpha)=0$ carries no information, while Theorem~\ref{thm:main} gives the relation $\lc_\alpha W_2=-\alpha^{-1}\lc_\alpha W_1$. In the same way $W_2=\sigma W_1$ is a product of weight $t$ with multiplier $\sigma R_1$, and the lattice contains $(1,-t)$, since $W_1/(\sigma W_1)^t=R_1$. On the linear side, let $F_1$ be regular at $\alpha$, of weight $c$, and $F_2=F_1+z/(z-\alpha)$. This is the normalized solution for the forcing $f_1+H-c\,\sigma H$ with $H=z/(z-\alpha)$. Since $z/(z-\alpha)=1+\alpha/(z-\alpha)$, the leading coefficient of $F_2$ at $\alpha$ is the algebraic number $\alpha$, while $\ct_\alpha F_2=F_1(\alpha)+1$ keeps the information. At a zero of order $n$ of a product, $W_i=(z-\alpha)^nw_i(1+\gamma(z-\alpha)+\cdots)$, the constant term of $\delta W_i/W_i$ is $n+\alpha\gamma$.
\end{remark}
\section{Open questions}\label{sec:questions}

We list the questions left open by the method, with the reason in each case.

\emph{(a) The boundary $t_i=d$.} At $\max_it_i=d$ the ratio $m/L$ in Section~\ref{sec:comparison} is of order $k^{n+1}$, a polynomial loss, and Remark~\ref{rem:boundary} gives no conclusion. Does Theorem~\ref{thm:main} hold when some weights equal $d$?

\emph{(b) Weights above the base.} For $\max_it_i>d$ the relation at depth $k$ still has fixed degree, but the ratio $m/L$ grows exponentially with $k$. Does Theorem~\ref{thm:main} extend to some weights above $d$?

\emph{(c) Multiplicatively independent points.} Theorem~\ref{thm:main}(v) covers pairwise multiplicatively dependent points. The simplest open case is $W=(1-z)W(z^d)^t$ with $2\le t<d$ at two multiplicatively independent algebraic points $\alpha_1,\alpha_2$ of the punctured disk. Are $W(\alpha_1)$ and $W(\alpha_2)$ algebraically independent? Is $W(\alpha_1)^aW(\alpha_2)^b$ transcendental for every $(a,b)\ne(0,0)$? At several multiplicatively independent points the interpolation determinant of Section~\ref{sec:comparison} does not give a contradiction when some $t_i\ge2$, and we do not know how to avoid this.

\emph{(d) Two bases.} For products in two multiplicatively independent bases $d_1,d_2$, the linear theory gives algebraic independence results \cite{AF}. Is there an analogue for weighted products with $t_i<d_i$?

\emph{(e) Additive equations.} For $G(z)=z+G(z^d)^t$ the companion paper proves the algebraic independence of all derivatives at algebraic points when $d>t^{\sqrt2}$ \cite[Theorem~1.1]{Litsey07039}. In the range $t<d\le t^{\sqrt2}$, for instance $(d,t)=(7,4)$, that theorem does not apply, and the change of functions of this paper does not turn the addition into a rescaling of the variables. Under addition, $G(\alpha)$ is a polynomial of degree $t^k$ in $G(\alpha^{d^k})$, and not a polynomial of bounded degree in any power of it. Are the values $G(\alpha)$, $G'(\alpha),\dots$ algebraically independent in this range?

\emph{(f) Variable matrices.} Proposition~\ref{prop:comparison}(b) transfers independence for linear systems $F=f+A(z)\sigma F$ with a rational matrix, under the orbit condition. What is the full ideal of relations among the values in that case?

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}